\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,mathtools}
\usepackage[left=26.5mm,right=26.5mm,top=26.5mm,bottom=25mm,
            headheight=15pt,headsep=12pt,footskip=27pt]{geometry}
\usepackage{microtype,fancyhdr,xcolor,booktabs,tabularx,array}
\usepackage{titlesec,needspace,enumitem,etoolbox}
\definecolor{ink}{HTML}{162F47}
\definecolor{accent}{HTML}{006459}
\usepackage[unicode,pdfencoding=auto,psdextra,bookmarksnumbered=true,
  bookmarksopen=true,bookmarksopenlevel=1,colorlinks=true,
  linkcolor=accent,citecolor=accent,urlcolor=accent,
  pdftitle={Equal divisor counts at an integer and a quadratic polynomial value},
  pdfauthor={Qi-Yang Zheng},pdfkeywords={divisor function, quadratic polynomials, sieve, Liouville function}]{hyperref}
\usepackage{bookmark}
\titleformat{\section}{\large\bfseries\color{ink}}{\thesection.}{.55em}{}
\titleformat{\subsection}{\normalsize\bfseries\color{ink}}{\thesubsection.}{.5em}{}
\titleformat{\subsubsection}[runin]{\normalsize\bfseries\color{ink}}{}{0pt}{}[.]
\titlespacing*{\section}{0pt}{15pt plus 2pt minus 2pt}{8pt}
\titlespacing*{\subsection}{0pt}{12pt plus 2pt minus 1pt}{5pt}
\titlespacing*{\subsubsection}{0pt}{8pt plus 1pt minus 1pt}{.5em}
\newcommand{\running}[1]{\gdef\secthead{#1}}
\running{Introduction}
\fancypagestyle{plain}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\allowdisplaybreaks[1]
\setlist[enumerate]{leftmargin=2.0em,label=\textup{(\roman*)},itemsep=2pt,parsep=0pt,topsep=4pt}
\newcommand{\proofpart}[2]{\par\Needspace{8\baselineskip}\addvspace{9pt}\phantomsection
  \pdfbookmark[3]{#1}{#2}\noindent{\color{ink}\bfseries #1}\par\nobreak\smallskip}
\newcommand{\lead}[1]{\par\addvspace{6pt}\noindent{\bfseries\color{ink}#1.}\enspace}
\newcommand{\N}{\mathbb N}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\V}{\mathcal V}
\newcommand{\E}{\mathcal E}
\newcommand{\A}{\mathcal A}
\newcommand{\Sset}{\mathcal S}
\newcommand{\PP}{\mathbb P}
\newcommand{\EE}{\mathbb E}
\newcommand{\one}{\mathbf 1}
\newcommand{\vp}{\nu_p}

\newcommand{\llog}{\log\log}
\newcommand{\Liouv}{\lambda_{\rm L}}
\newcommand{\tcount}{\mathcal N}
\newcommand{\posrat}{\mathbb Q_{>0}}
\newcommand{\tabletitle}[2]{\refstepcounter{table}\label{#1}\par\noindent
  {\small\bfseries\color{ink}Table \thetable.\enspace #2}\par\nobreak\vspace{3pt}\nobreak}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\renewcommand{\arraystretch}{1.14}
\newtheoremstyle{paper}{7pt plus 2pt}{6pt plus 2pt}{\itshape}{}{\bfseries\color{ink}}{.}{.5em}{}
\theoremstyle{paper}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheoremstyle{worked}{7pt}{6pt}{\normalfont}{}{\bfseries\color{ink}}{.}{.5em}{}
\theoremstyle{worked}
\newtheorem{example}[theorem]{Example}
\theoremstyle{paper}
\numberwithin{equation}{section}
\AtBeginEnvironment{theorem}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{lemma}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{proposition}{\Needspace{4\baselineskip}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink} Equal divisor counts at an integer\\[4pt] and a quadratic polynomial value\par}
\vspace{10pt}
{\large Qi-Yang Zheng\par}
\vspace{6pt}
\end{center}
\begin{abstract}
We prove that $\tau(n)=\tau(n^2+1)$ has infinitely many solutions with a fixed common value. More generally, let $f$ be an integral quadratic with positive leading coefficient and $f(0)\ne0$. If $f$ has a rational root or has no linear term, we prove the same assertion for $n$ and $f(n)$ and classify all recurring ratios $\tau(n)/\tau(f(n))$. Only a double root can restrict the denominator of a ratio. We construct many inputs sharing the same factors and use a finite covering to turn bounds for prime counts into an exact equality. For irreducible quadratics with a linear term we obtain all positive rational ratios for infinite families of fixed dilations. For $F(X)=X^2+X+1$ we obtain both parities of $\omega(n)-\omega(F(n))$ on squarefree products and a finite criterion sufficient for infinitely many equalities with bounded common value. Unconditional infinitude for this $F$ remains open. Under Schinzel's Hypothesis H we settle the conjecture for all quadratics.
\end{abstract}
\begingroup\small\noindent
\par\endgroup

\section{The problem and the proposed criterion}\label{sec:intro}
Write $\tau(n)=\sum_{d\mid n}1$ for the number of positive divisors. For an integral polynomial $f$, define
\[
 \tcount_f(X)=\#\{n\in\N:n\le X,\ f(n)>0,\ \tau(n)=\tau(f(n))\}.
\]
The condition $f(0)=0$ has an immediate effect. In that case $n$ divides $f(n)$, so every divisor of $n$ survives and $f(n)$ itself is a new divisor as soon as $f(n)>n$. We ask whether this is the only obstruction in degree two.

\begin{conjecture}\label{conj}
Let $f(X)=aX^2+bX+c\in\Z[X]$ with $a>0$. Then
\[
                 \lim_{X\to\infty}\tcount_f(X)=\infty
                 \quad\Longleftrightarrow\quad c\ne0.
\]
\end{conjecture}

\lead{What we prove}
If $c=0$, equality holds at most once. For $c\ne0$ we prove the conjecture whenever $b=0$ or $b^2-4ac$ is a square. In particular, $\tau(n)=\tau(n^2+1)$ has infinitely many solutions. For each such $f$ with $c\ne0$ we obtain a fixed recurring common value and classify all recurring ratios $\tau(n)/\tau(f(n))$ (Theorems~\ref{main}, \ref{quantitative} and \ref{rr:more}).

\lead{What remains open}
When $bc\ne0$ and $b^2-4ac$ is nonsquare, we settle infinite families (Theorems~\ref{thm:special} and \ref{thm:scaled}). The question is whether \emph{every fixed} quadratic in this class admits infinitely many equalities. For example, $\tau(n)=\tau(n^2+An+A^2)$ has infinitely many solutions when $A$ is the product of the first $k$ primes for any sufficiently large fixed $k$. For $A=1$ we find infinitely many $n$ with $\tau(n)=8$ and $\tau(n^2+n+1)\in\{2,4,8,16\}$ (Proposition~\ref{prop:near}). Infinitude of solutions to $\tau(n)=\tau(n^2+n+1)$ remains open here.

\lead{Under Schinzel's Hypothesis H}
We prove Conjecture~\ref{conj} in full (Proposition~\ref{prop:conditional}). For $n^2+n+1$ every positive even common value then recurs infinitely often (Corollary~\ref{cor:smallH}).

\newpage
\subsection{From linear forms to fixed divisor counts}
Erd\H{o}s and Mirsky \cite[p.~259]{em} asked about runs of equal divisor counts. Heath-Brown \cite{pair} proved $\tau(n)=\tau(n+1)$ infinitely often. Goldston, Graham, Pintz and Y{\i}ld{\i}r{\i}m \cite{ggpy} obtained infinitely many such pairs with common count $24$ and four distinct prime factors on each side. Eberhard \cite{eb} proved that every positive rational ratio recurs for consecutive arguments. For linear forms of positive slopes and distinct roots, Zheng \cite[Theorem~2]{zheng} gives all positive rational successive ratios, including for $n,n+h$ ($h\ne0$), $n,2n+1$, $n,an+b$ ($a>0$, $b\ne0$) and any fixed run. For $n,an$ with $a\in\N$, equality holds exactly when $a=1$.

\lead{What changes in degree two}
We retain two ideas from the linear construction of \cite{zheng}. Several candidates share factors, and labels fixed before the last sieve allow us to select a candidate afterwards. Already for $n^2-1$ one must compare a single count with the contribution of \emph{two} factors, $n-1$ and $n+1$. If these factors are coprime, the target is $\tau(n)=\tau(n-1)\tau(n+1)$. Prescribing fixed successive ratios among the three counts leaves their common scale undetermined by the ratios. For an irreducible quadratic we must first find a substitution that supplies factors which different inputs can share.

\lead{Three notions of recurrence}
For $\lambda\in\posrat$ and an upper bound $B\ge1$ write
\begin{equation}\label{countdef}
 \tcount_f(X;\lambda,B)=
 \#\left\{n\le X:
 \begin{array}{l}
 n\in\N,\ f(n)>0,\ \tau(n)=\lambda\tau(f(n)),\\
 \max\{\tau(n),\tau(f(n))\}\le B
 \end{array}\right\}.
\end{equation}
If \eqref{countdef} tends to infinity for fixed $B$, some pair of counts recurs infinitely often. A lower bound for the union need not hold for that pair for all large $X$. To distinguish recurring ratios from recurring common values, put
\[
 \begin{aligned}
 \mathcal R_f&=\{\lambda\in\posrat:\ \tau(n)=\lambda\tau(f(n))\text{ for infinitely many }n\},\\
 \mathcal D_f&=\{d\in\N:\ \tau(n)=\tau(f(n))=d\text{ for infinitely many }n\}.
 \end{aligned}
\]
\subsection{Three polynomials at the same input}
At $n=598=2\cdot13\cdot23$ all three polynomials below give the same count as $n$.
\begin{center}\small
\begin{tabular*}{.94\linewidth}{@{\extracolsep{\fill}}l l c l@{}}
\toprule
$f(X)$ & $f(598)$ & $\tau(f(598))$ & Recurrence of equality\\
\midrule
$X^2-1$ & $3\cdot199\cdot599$ & $8$ & Theorem~\ref{main}, case II\\
$X^2+1$ & $5\cdot37\cdot1933$ & $8$ & Theorem~\ref{main}, case IV\\
$X^2+X+1$ & $3\cdot139\cdot859$ & $8$ & Conditional, Proposition~\ref{prop:conditional}\\
\bottomrule
\end{tabular*}
\end{center}
At $42=2\cdot3\cdot7$ the outputs are $41\cdot43$, $5\cdot353$ and $13\cdot139$, giving ratio $2$ in all three rows. Theorem~\ref{quantitative} gives both ratios infinitely often in the first two rows.

The numerical agreement conceals three different factorizations. The first polynomial splits at once. The second splits into three quadratic factors after a cubic substitution. For the third we use an identity with rational shifts and must impose integrality at many inputs simultaneously. Proposition~\ref{prop:obstruction} explains the limitation of substitutions using a fixed list of factors.

\lead{Notation}
Write $\N=\{1,2,\ldots\}$ and $\Delta_f=b^2-4ac$. Squares include zero. For $n>0$, $\omega(n)$ counts distinct prime factors, $\Omega(n)$ counts them with multiplicity and $\operatorname{rad}(n)$ is the product of the distinct factors. We normalize $\nu_p$ on $\Q$ by $\nu_p(p)=1$ and set $\nu_p(0)=+\infty$. We use $\Liouv(n)=(-1)^{\Omega(|n|)}$ for $n\ne0$ and $\Liouv(0)=0$. Logarithms are natural. Constants in $\ll,\gg$ may depend on fixed data unless declared absolute.

\newpage
\subsection{How a finite covering gives an exact equality}\label{sec:method}
Suppose a sieve leaves three pairwise coprime squarefree factors with $c_0,c_1,c_2$ distinct prime divisors, respectively. Each contributes $2^{c_i}$ to the corresponding divisor count. Knowing that all three $c_i$ lie in short intervals gives little reason to expect $c_0=c_1+c_2$. We gain a choice by constructing many inputs at the same time.

\lead{Sharing factors}
In the split case, each candidate $n_e$ uses three factors. One belongs to $n_e$ and the other two to $f(n_e)$. Call a factor a \emph{vertex} and the ordered triple an \emph{edge} $e=(e(0),e(1),e(2))$. The same vertex may belong to many edges, always carrying the same count $c_\sigma$. At a finite set of primes we arrange a multiplier $\lambda 2^{b_e}$ for each edge. The ratio condition becomes
\[
 \frac{\tau(n_e)}{\tau(f(n_e))}
   =\lambda\,2^{b_e+c_{e(0)}-c_{e(1)}-c_{e(2)}}=\lambda
 \quad\Longleftrightarrow\quad
 b_e+c_{e(0)}=c_{e(1)}+c_{e(2)}.
\]
We choose the labels $b_e$ \emph{before} knowing the counts. Only the choice of the successful edge may depend on the counts.

\lead{Two choices for a shared count}
In the array below read a row from left to right and a column from top to bottom. The two highlighted triples share the middle value $x$. Suppose $x$ can be either $4$ or $5$.
\begin{center}
\begin{minipage}[c]{.32\linewidth}\centering
\setlength{\tabcolsep}{9pt}\renewcommand{\arraystretch}{1.32}
\begin{tabular}{ccc}
$\cdot$ & $\color{accent}\mathbf 4$ & $\cdot$\\
$\color{accent}\mathbf 4$ & $\boxed{x}$ & $\color{accent}\mathbf 5$\\
$\cdot$ & $\color{accent}\mathbf 6$ & $\cdot$
\end{tabular}
\end{minipage}\hfill
\begin{minipage}[c]{.66\linewidth}\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llll@{}}
\toprule
Edge & Label & Equation & Success\\
\midrule
Middle row    & $5$ & $5+4=x+5$ & $x=4$\\
Middle column & $7$ & $7+4=x+6$ & $x=5$\\
\bottomrule
\end{tabular*}
\end{minipage}
\end{center}
These two labels cover both possibilities with the four outer counts fixed. In the proof all the counts can vary, and a small proportion may even be missing.

\lead{Why a large grid suffices}
Take the $N=3^m$ words of length $m$ on three letters. Varying one coordinate gives an edge. There are $mN/3$ edges, and discarding at most $N/8$ vertices destroys at most $mN/8$ of them. If the remaining counts lie within $H$ of $\mu$, each intact edge has one successful label within $3H$ of $\mu$. Independent labels chosen uniformly among the integers in this interval miss a fixed assignment with probability at most $\exp(-c mN/H)$ for an absolute $c>0$. There are at most $(C H)^N$ assignments, including blanks. Thus one list of labels covers them all when $m/H$ grows faster than $\log H$. Independence is used only for the labels.
\[
 \underbrace{(CH)^N}_{\text{assignments}}\,
 \underbrace{\exp(-c mN/H)}_{\text{failure for one assignment}}
 <1
 \quad\text{if}\quad c m/H>\log(CH).
\]

\lead{Why the window has width $m^{3/4}$}
The center comes from counting primes between $Y^{1/L^4}$ and $Y^{1/10}$, with $L=10N$. Their reciprocal sum is
\[
  \log\log(Y^{1/10})-\log\log(Y^{1/L^4})+o(1)
     =4\log L-\log 10+o(1)=\mu+o(1)
\]
for fixed $L$ as $Y\to\infty$. The sieve gives a second moment $O(m)$ about $\mu$ at each vertex, so the expected proportion outside the window is $O(m/H^2)$. Taking $H=\lceil m^{3/4}\rceil$ makes this tend to zero and still gives $m/H\gg\log H$ with room to spare. Lemmas~\ref{commoncover} and~\ref{concen} supply the covering and concentration estimates. The arithmetic work is to realize the chosen labels simultaneously without losing the shared factors.

\newpage
\subsection{From a single identity to a family of inputs}\label{sec:guide}
\lead{The case $n^2+1$}
To see where a grid can come from, put $P(T)=T(T^2+49)/120$. The identity
\[
  1+P(T)^2
   =\left(1+\frac{T^2}{3^2}\right)
    \left(1+\frac{T^2}{5^2}\right)
    \left(1+\frac{T^2}{8^2}\right)
\]
follows by expanding both sides. Moreover $P(T)=(49T/120)(1+T^2/7^2)$. Putting $T=840t$ gives the integral identity at the start of Section~\ref{sec:even}. The four quadratics are scaled copies of a single polynomial. To see a shared factor explicitly, use also the quadruple $(8,7,15,13)$, which satisfies $8+7=15$ and $8^2+8\cdot7+7^2=13^2$. The two cubics
\[
 \frac{T(T^2+49)}{120},\qquad \frac{T(T^2+169)}{840}
\]
both give a factor $1+(T/8)^2$ on adding one to their squares.

Section~\ref{sec:even} varies the quadruple $(3,5,8,7)$ in each coordinate. After separating the fixed primes, the linear factor supplies one extra count $c_0$ common to the grid. The analogue of the three-term equation in Section~\ref{sec:method} is
\[
        b_e+c_0+c_{e(w)}=c_{e(r)}+c_{e(s)}+c_{e(u)}.
\]
The key step is to change the multiplier on a single edge even though that edge shares its vertices with others. Lemma~\ref{span} does this by finite differences. The proof of $\tau(n)=\tau(n^2+1)$ can be read directly in Section~\ref{sec:even} with $a=c=\lambda=1$, using Sections~\ref{sec:tools}--\ref{sec:variance} of the appendix. It is independent of the double-root argument.

\lead{Two further difficulties}
At a double root, a squarefree part with $j$ prime divisors contributes $3^j$ after squaring. The exponent used in the covering must now respect the odd part of a local multiplier modulo $4$. For $n^2+n+1$, a factorization using translations replaces the identity above. Each translation must work for many edges at once. Varying the coefficients in Section~\ref{sec:scales} provides a common denominator, a freedom lost at the original coefficients.

\lead{Guide to the results and proofs}
\begin{center}\small
\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\linewidth}{@{}lY r@{}}
\toprule
 & \textbf{Question or argument} & \textbf{Page}\\
\midrule
\S\ref{sec:class} & Main results and the scope of Conjecture~\ref{conj} & \pageref{sec:class}\\
Ex.~\ref{ex:five} & Two equations for each case of Table~\ref{classification} & \pageref{ex:five}\\
\S\ref{sec:proofs} & The original coefficients and the split case & \pageref{sec:proofs}\\
\S\ref{sec:repeated} & A double root. Equality and the parity of the labels & \pageref{sec:repeated}\\
\S\ref{sec:rrplus} & The ratio classification and two adjacent layers & \pageref{sec:rrplus}\\
\S\ref{sec:even} & \textbf{The cubic substitution for $\boldsymbol{n^2+1}$ and $\boldsymbol{an^2+c}$} & \pageref{sec:even}\\
\S\ref{sec:scales} & Choosing a common scale for a family of substitutions & \pageref{sec:scales}\\
\S\ref{sec:open} & Small examples and the least recurring count & \pageref{sec:open}\\
\S\ref{sec:obstruction} & A finiteness theorem for substitutions of degree at most three & \pageref{sec:obstruction}\\
\S\ref{sec:partial} & Four possible ratios and two parities & \pageref{sec:partial}\\
\S\ref{sec:whole}--\ref{sec:impl} & Integral edges for $n^2+n+1$ and the finite criterion & \pageref{sec:whole}\\
\S\ref{sec:H} & What follows from Hypothesis H & \pageref{sec:H}\\
\S\ref{sec:end} & Scope of the results and three open questions & \pageref{sec:end}\\
App.~\ref{sec:appendix} & Finite coverings, sieve estimates and square divisors & \pageref{sec:appendix}\\
\bottomrule
\end{tabularx}
\end{center}

\clearpage
\running{Main results and open cases}
\section{Main results and open cases}\label{sec:class}
Our main results concern the original coefficients (Theorems~\ref{main}, \ref{quantitative} and~\ref{rr:more}). Table~\ref{classification} and Example~\ref{ex:five} distinguish these from results for selected dilations. Sections~\ref{sec:unresolved}--\ref{sec:gridstatements} describe the remaining case and what the finite covering would require there.

\subsection{Quadratics at their original coefficients}\label{sec:fixedthm}
Case I follows directly from divisibility. If $c=0$, then $f(n)=n(an+b)$, so equality holds precisely when $an+b=1$. This gives at most one solution. We turn to $c\ne0$.

\begin{theorem}[Infinitely many solutions]\label{main}
Let $f(X)=aX^2+bX+c\in\Z[X]$ with $a>0$ and $c\ne0$. The equation
\[
                 \tau(n)=\tau(f(n))
\]
has infinitely many positive integer solutions in each of the following cases of Table~\ref{classification}.
\begin{enumerate}[label=\textup{\Roman*.},start=2,leftmargin=2.7em]
\item $f$ has two distinct rational roots.
\item $f$ has a double root.
\item $f$ is irreducible over $\Q$ and has the form $aX^2+c$.
\end{enumerate}
\end{theorem}
Thus a rational root or the absence of a linear term suffices when $c\ne0$. In fact, we can keep the common divisor count fixed as $n$ varies. More generally, we can prescribe a ratio and give a lower bound for the number of solutions.

\begin{theorem}[Fixed counts and quantitative bounds]\label{quantitative}
Let $f$ be in case II, III or IV of Theorem~\ref{main}. There exists a positive integer $d$ such that
\[
                  \tau(n)=\tau(f(n))=d
\]
for infinitely many $n$. In cases II and IV let $\lambda$ be any positive rational. In case III suppose $\lambda=\tau(n_0)/\tau(f(n_0))$ for at least one $n_0\in\N$ with $f(n_0)>0$. For some $B=B(f,\lambda)$ and an absolute $\kappa>0$,
\begin{equation}\label{mainlower}
 \tcount_f(X;\lambda,B)\gg_{f,\lambda}
            \frac{X^\theta}{(\log X)^\kappa},
 \qquad
 \theta=\begin{cases}
     1   &\text{in case II},\\
     1/6 &\text{in case III},\\
     1/3 &\text{in case IV}.
 \end{cases}
\end{equation}
\end{theorem}
Thus in case III every ratio that occurs once recurs infinitely often. Theorem~\ref{rr:more} gives an explicit test. For $\lambda=1$, \eqref{mainlower} counts the union over $d\le B$. A fixed recurring $d$ follows by the pigeonhole principle.

\begin{center}
\tabletitle{classification}{What is known at the original coefficients}
\small
\begin{tabularx}{\linewidth}{@{}l Y l c c@{}}
\toprule
Case & Hypothesis & Equality & Ratios proved & $\theta$\\
\midrule
I & $c=0$ & At most one solution & --- & ---\\
II & $c\ne0$, $\Delta_f$ a nonzero square & Infinitely many & $\posrat$ & $1$\\
III & $c\ne0$, $\Delta_f=0$ & Infinitely many & see Thm.~\ref{rr:more} & $1/6$\\
IV & $c\ne0$, $b=0$, $\Delta_f$ nonsquare & Infinitely many & $\posrat$ & $1/3$\\
\midrule
V & $bc\ne0$, $\Delta_f$ nonsquare & Open in general & --- & ---\\
\bottomrule
\end{tabularx}
\par\smallskip\raggedright\footnotesize
In case V, Theorem~\ref{thm:scaled} gives all positive rational ratios with $\theta=1/2$ for selected fixed dilations $F_A$.
\end{center}

\lead{Where the exponents come from}
In Section~\ref{sec:proofs} the inputs have degrees $1,6,3$ in cases II, III, IV, respectively. An input of degree $d$ allows a parameter range of length comparable to $X^{1/d}$. A sieve and a finite covering provide the logarithmic factor in \eqref{mainlower}.

\newpage
\pdfbookmark[2]{Examples for the five cases of Table 1}{fivecases}
\begin{example}[The five cases of Table~\ref{classification}]\label{ex:five}
In cases II--V we give one shared solution for each pair of equations. The assertions of infinitude concern each equation separately. The numerical examples do not identify the recurring common value.

\lead{I. Zero constant term}
Consider the equations
\[
            \tau(n)=\tau(n^2),\qquad
            \tau(n)=\tau(n^2+n).
\]
The first has the unique solution $n=1$. The second has no positive integer solution. Indeed, the cofactors of $n$ are $n$ and $n+1$, respectively, and equality requires the cofactor to be $1$.

\lead{II. Two distinct rational roots}
Each of the equations
\[
 \tau(n)=\tau(n^2-1),\qquad
 \tau(n)=\tau\bigl((n+1)(n+2)\bigr)
\]
has infinitely many solutions. At $n=216=2^3\cdot3^3$ the two values are
\[
 46655=5\cdot7\cdot31\cdot43,\qquad 47306=2\cdot7\cdot31\cdot109.
\]
All three numbers have $16$ divisors. The second equation also gives $\tau(105)=\tau(11342)=8$.

\lead{III. A double root}
Theorem~\ref{main} also gives infinitely many solutions to each of
\[
 \tau(n)=\tau\bigl((n-1)^2\bigr),\qquad
 \tau(n)=\tau\bigl((n+1)^2\bigr).
\]
At $n=4$ we have $\tau(4)=\tau(9)=\tau(25)=3$. In the second equation, $n=225$ gives $226^2=2^2\cdot113^2$ and common count $9$.

\lead{IV. No linear term and no rational root}
Each of the equations
\[
             \tau(n)=\tau(n^2+1),\qquad
             \tau(n)=\tau(2n^2+3)
\]
has infinitely many solutions. At $n=15$, the two values are $226=2\cdot113$ and $453=3\cdot151$, so the common count is $4$. The second equation also gives $\tau(10)=\tau(203)=4$. Section~\ref{sec:even} (p.~\pageref{sec:even}) proves infinitude directly. Whether the value $4$ recurs in the first equation is open here.

\lead{V. A linear term and no rational root}
Consider
\[
 \tau(n)=\tau(n^2+n+1),\qquad
 \tau(n)=\tau(n^2+2n+2).
\]
At $n=10$ both equations have common count $4$, since $111=3\cdot37$ and $122=2\cdot61$. Under Hypothesis H, Proposition~\ref{prop:conditional} gives infinitely many solutions with common count $8$ in the first equation and $16$ in the second. Unconditional infinitude for these two equations remains open in this paper.

For comparison, let $P$ be the product of the first $k$ primes. For every sufficiently large \emph{fixed} $k$, each of
\[
 \tau(n)=\tau(n^2+Pn+P^2),\qquad
 \tau(n)=\tau(n^2+2Pn+2P^2)
\]
has infinitely many solutions unconditionally. Indeed, both original quadratics are monic and primitive, with discriminants $-3$ and $-4$. In each application of Theorem~\ref{thm:scaled}, the squarefree integer $P$ is a multiple of the required $B_0$ once $k$ is large enough. This argument does not allow us to set $P=1$.
\end{example}

\newpage
\subsection{All recurring ratios at a double root}\label{sec:rstatement}
Which ratios occur even once in case III? The answer depends on the primes dividing the content $g$ to odd order and on the denominator $h$ of the root. For a reduced ratio $\lambda=P/Q$, a lower bound on $\nu_2(\lambda)$ limits the power of $2$ dividing $Q$.

\begin{theorem}[Classification at a double root]\label{rr:more}
Let $f(X)=g(hX+k)^2$ with $g,h\in\N$, $k\in\Z\setminus\{0\}$ and $\gcd(h,k)=1$. Put $\mathcal P_g=\{p\text{ prime}:\nu_p(g)\text{ is odd}\}$. Then
\[
 \mathcal R_f=
 \begin{cases}
 \{\lambda\in\posrat:\nu_2(\lambda)\ge-\nu_2(\tau(g))\},
       &\text{if every }p\in\mathcal P_g\text{ divides }h,\\[3pt]
 \posrat,&\text{otherwise}.
 \end{cases}
\]
A ratio outside this set never occurs. For each ratio in the displayed set we have, for some $B=B(f,\lambda)$ and absolute $\kappa>0$,
\begin{equation}\label{rr:count}
 \tcount_f(X;\lambda,B)\gg_{f,\lambda} X^{1/6}/(\log X)^\kappa .
\end{equation}
\end{theorem}

For instance, $\tau(2(2n+1)^2)$ has $2$-adic valuation one and so excludes the ratio $1/8$. For $2(n+1)^2$ this ratio occurs at $n=127$ and recurs infinitely often. Section~\ref{sec:rrplus} explains why one exceptional prime suffices.

\lead{Why the prime in the content matters}
At $p\mid h$, coprimality gives $p\nmid hn+k$, so the local factor of $\tau(f(n))$ stays at $\nu_p(g)+1$. A prime of even valuation in $g$ always contributes an odd factor. If every prime of odd valuation divides $h$, these observations fix the entire $2$-part of $\tau(f(n))$. The substantive converse is that \emph{one} prime of odd valuation outside $h$ removes the restriction on the denominator completely.

\begin{center}
\tabletitle{ratios}{Double roots and the power of two in the reduced denominator}
\small\setlength{\tabcolsep}{4pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}l c r l c c@{}}
\toprule
$f(X)$ & $\sup\nu_2(\mathrm{den}\,\lambda)$ & $n$ & $f(n)$ & Counts & $\lambda$\\
\midrule
$(X+1)^2$    & $0$ & $9$ & $2^2\cdot5^2$ & $(3,9)$ & $1/3$\\
$(2X+1)^2$   & $0$ & $4$ & $3^4$ & $(3,5)$ & $3/5$\\
$2(2X+1)^2$  & $1$ & $9$ & $2\cdot19^2$ & $(3,6)$ & $1/2$\\
$8(2X+1)^2$  & $2$ & $9$ & $2^3\cdot19^2$ & $(3,12)$ & $1/4$\\
$6(6X+1)^2$  & $2$ & $25$ & $2\cdot3\cdot151^2$ & $(3,12)$ & $1/4$\\
$2(X+1)^2$   & $\infty$ & $127$ & $2^{15}$ & $(2,16)$ & $1/8$\\
$6(2X+1)^2$  & $\infty$ & $13$ & $2\cdot3^7$ & $(2,16)$ & $1/8$\\
$2(5X+4)^2$  & $\infty$ & $4$ & $2^7\cdot3^2$ & $(3,24)$ & $1/8$\\
$3(X+2)^2$   & $\infty$ & $25$ & $3^7$ & $(3,8)$ & $3/8$\\
\bottomrule
\end{tabular*}
\end{center}
The supremum runs over $\mathcal R_f$. The counts are $(\tau(n),\tau(f(n)))$ for the example. The theorem gives recurrence of each ratio. In the seventh row only $3$ is exceptional, and in the eighth the exceptional prime divides $k$.

\newpage
\subsection{Infinite families with a nonzero linear term}\label{sec:statedil}
Define $F_A(X)=A^2 f(X/A)=aX^2+bAX+cA^2$ for $A\in\N$. Its discriminant is $A^2\Delta_f$. Each admissible $A$ is fixed before $n$ varies.
Write $p_j$ for the $j$-th prime and put
\[
 \Pi_k=\prod_{j=1}^k p_j,\qquad \Pi_k^+=\prod_{\substack{p\le p_k\\p\equiv1\ (3)}}p .
\]
\begin{theorem}[Primorial dilations]\label{thm:special}
For every sufficiently large $k$, put $A=\Pi_k$ or $A=\Pi_k^+$. For each of these fixed choices of $A$ there is an integer $d_A$ for which
\[
               \tau(n)=\tau(n^2+An+A^2)=d_A
\]
has infinitely many solutions $n$.
\end{theorem}
The discriminant is $-3A^2$. No numerical threshold for $k$ is asserted.

\lead{A simple family of scales}
For each primitive quadratic in case V we can fix a squarefree integer $B_0$ so that \emph{every squarefree multiple} $B$ of $B_0$ gives all positive rational ratios at scale $A=aB$. The next theorem also admits higher prime powers and allows us to avoid specified primes.
\begin{theorem}[Dilation of an irreducible quadratic]\label{thm:scaled}
Fix $a,b,c\in\Z$ with $\gcd(a,b,c)=1$, $a>0$, $bc\ne0$ and $\Delta=b^2-4ac$ nonsquare. Put
\[
 F_A(X)=aX^2+bAX+cA^2 .
\]
Fix an integer $r\ge1$ and a finite set of primes $S_*$. There exist a squarefree integer $B_0\ge1$ and a finite set of primes $\mathcal P$ such that
\[
 (B_0,\textstyle\prod_{p\in\mathcal P}p)=1,\quad
 \mathcal P\cap S_*=\varnothing,\quad
 p\nmid B_0\quad(p\in S_*,\ p>3),
\]
and the following assertion holds. For every $B\in\N$ satisfying
\[
 B_0\mid B,\qquad \nu_p(B)\le r\quad(p\in\mathcal P),
\]
put $A=aB$. For each $\lambda\in\posrat$ there is a constant $C$ for which
\begin{equation}\label{eq:main}
\tcount_{F_A}(X;\lambda,C)
       \gg \frac{X^{1/2}}{(\log X)^\kappa}.
\end{equation}
Here $\kappa$ is absolute. The other constants may depend on the fixed data, $A$ and $\lambda$.
\end{theorem}
For $a=b=c=1$ the construction gives $B_0$ coprime to all of $S_*$ and supported on primes $1\bmod3$. This additional property gives the assertion for $\Pi_k^+$. See Section~\ref{sec:scales} for the proofs.
\lead{Four explicit alternatives}
Put $\Pi_0=1$. Among $\Pi_0,\Pi_1,\Pi_2,\Pi_3$ at least one scale admits infinitely many equalities with an explicit common value dependent on the scale.
\begin{proposition}\label{prop:four}
For at least one fixed pair
\[
                    (A,d)\in\{(1,16),(2,24),(6,36),(30,54)\}
\]
there are infinitely many $n$ with $\tau(n)=\tau(n^2+An+A^2)=d$.
\end{proposition}
The proof in Section~\ref{sec:smallfour} does not identify which pair recurs. In particular it leaves open whether the first pair works. The same section gives an example in which all four scales work at one input with a smaller common value.

\newpage
\subsection{What remains open at fixed coefficients}\label{sec:unresolved}
Case V of Table~\ref{classification} consists of the quadratics satisfying
\[
             a>0,\qquad bc\ne0,\qquad b^2-4ac\ \text{nonsquare}.
\]
The unresolved question is whether \emph{every} such fixed polynomial admits infinitely many equalities. Examples include $X^2+X+1$, $X^2+2X+2$ and $X^2+X-1$. Table~\ref{ten} gives individual solutions for ten examples. Hypothesis H settles the general question affirmatively, as shown in Section~\ref{sec:conditionalresults}. Even for $X^2+1$, where infinitude is established in this paper, the least member of $\mathcal D_f$ is not determined by our unconditional arguments.

\lead{Unconditional results with the coefficients fixed}
The first result finds many inputs on which the ratio lies in a set of four values. The second controls the parity of a difference of prime-factor counts. For $F(X)=X^2+X+1$ the first proof takes $n=6\ell$ with $\ell$ prime, while the second uses odd $n$. This prevents a direct combination of the two conclusions.

\begin{proposition}[Four possible ratios]\label{prop:near}
Let $f(X)=aX^2+bX+c\in\Z[X]$ be irreducible over $\Q$ with $a>0$. For $\gg_f X/(\log X)^2$ positive integers $n\le X$ we have
\[
 \tau(n)=8\tau(|c|),\qquad
 \frac{\tau(n)}{\tau(f(n))}\in\left\{\frac12,1,2,4\right\}.
\]
\end{proposition}

Put $F(X)=X^2+X+1$ and $D(n)=\omega(n)-\omega(F(n))$. On squarefree products $nF(n)$ the ratio is $2^{D(n)}$.
\begin{theorem}[Both parities for the third cyclotomic polynomial]\label{parity}
For each $\epsilon\in\{0,1\}$, for all sufficiently large $X$,
\[
 \#\{n\le X:n\text{ odd},\ nF(n)\text{ squarefree},\
              D(n)\equiv\epsilon\pmod 2\}\gg \sqrt X .
\]
In particular the ratio $\tau(n)/\tau(F(n))$ belongs to each of the sets $4^{\Z}$ and $2\cdot4^{\Z}$ for $\gg\sqrt X$ inputs, counted separately.
\end{theorem}
Sections~\ref{sec:near} and \ref{sec:sign} prove these results. An even difference need not be zero. For example, $F(37)=3\cdot7\cdot67$ gives $D(37)=-2$, whereas $F(17)=307$ is prime and $D(17)=0$. The first input gives ratio $1/4$, the second gives $1$. Both are allowed by the even parity conclusion.

\subsection{The conditional classification}\label{sec:conditionalresults}
Schinzel and Sierpi\'nski's Hypothesis H \cite{schinzel} predicts infinitely many simultaneous prime values for a finite family of distinct nonconstant irreducible integral polynomials of positive leading coefficient whose product has no fixed prime divisor.
\begin{proposition}[Assuming Hypothesis H]\label{prop:conditional}
Conjecture~\ref{conj} holds. In addition, for every $f(X)=aX^2+bX+c\in\Z[X]$ irreducible over $\Q$ with $a>0$, infinitely many $n$ satisfy
\[
             \tau(n)=\tau(f(n))=2^{1+\omega(6|c|)}\tau(|c|).
\]
\end{proposition}
\begin{corollary}[Assuming Hypothesis H]\label{cor:smallH}
The recurring common values for the two basic examples are
\[
          \mathcal D_{X^2+1}=2\N\setminus\{2\},
          \qquad \mathcal D_{X^2+X+1}=2\N .
\]
\end{corollary}
The proofs are in Section~\ref{sec:H}. For example, the conditional common value in Proposition~\ref{prop:conditional} is $8$ for $X^2+X+1$ and $16$ for $X^2+X+2$. Both polynomials give common count $2$ at $n=2$, since $5$ and $7$ are prime. The distinction is recurrence. A common count of $2$ requires $n$ prime, and for every odd prime $n$ the value $n^2+1$ is even and greater than $2$. For $n^2+n+1$, Hypothesis H supplies infinitely many simultaneous prime values with $n$. For $n^2+1$, the common count $4$ occurs at $n=8$ since $8^2+1=5\cdot13$. Its recurrence follows under Hypothesis H.

\newpage
\subsection{Integral edges for the third cyclotomic polynomial}\label{sec:gridstatements}
For $F(X)=X^2+X+1$ we obtain two restrictions on a construction and a sufficient condition for infinitude. The restrictions give no upper bound for $\tcount_F(X)$.

Write $u=R/S>0$ in lowest terms, $v=1/u$, $K=R^2-RS+S^2$ and $k=u+v-1=K/(RS)$. For $x\in\Q$ set
\[
 y=x+k,\quad w=x+u,\quad z=x+v,\quad
 g(x)=\frac{wz}{k},\qquad F(g(x))=\frac{F(x)F(y)}{k^2}.
\]
An edge consists of the quadratic vertices $x,y$ and the linear vertices $w,z$. Count each rational of each type only once. Swapping $w,z$ preserves the edge. Translation by $t$ adds $t$ to all four vertices. An edge is integral at $t$ if $g(x+t)\in\Z$.

\lead{Why an integral edge may cease to be integral}
Take $u=2$, $v=1/2$, $k=3/2$ and $K=3$. At $x=1$ the factorization gives
\[
    g(1)=\frac{3\cdot(3/2)}{3/2}=3,\qquad
    F(3)=\frac{F(1)F(5/2)}{(3/2)^2}=\frac{3\cdot(39/4)}{9/4}=13 .
\]
Translating by one gives $g(2)=20/3$. There is no denominator obstruction at $2$, but $F(1)=3$ and $F(2)=7$ differ modulo $K$. This is the extra congruence in Lemma~\ref{local}. The example illustrates that test only, since $K=3$ is excluded by Theorem~\ref{crit}.

\lead{Why the number of edges per vertex matters}
Each vertex carries one unknown prime count. Each edge gives one chance to balance the two linear counts against the two quadratic counts. Give the $E$ edges independent uniform integer labels in $[-H,H]$. If a fixed assignment on the $V$ vertices has a successful choice on at least $90\%$ of the edges, its failure probability is at most $\exp(-cE/H)$. With bounded vertex counts in intervals of length $O(H)$ there are at most $(CH)^V$ assignments. This suggests a requirement of order $H\log H$ edges per vertex. Section~\ref{sec:threshold} obtains such a criterion even when only the differences along most edges lie in range.

\lead{Two ways of counting edges}
In a grid of words, count each choice of the varying coordinate and the other letters, even if distinct choices give the same rational shifts.
\begin{theorem}[Integral edges in a word grid]\label{grid}
Let $u_1,\ldots,u_m$ be positive rationals distinct up to inversion. Put $v_i=1/u_i$, $k_i=u_i+v_i-1$. In direction $i$ choose a letter $d_j\in\{0,u_j,v_j,k_j\}$ at each position $j\ne i$, counting letters with multiplicity. For any common rational $t$, at most $O(4^m\sqrt m)$ of the $m4^{m-1}$ choices of a direction and frozen letters give an integer
\[
           g_i(x)=\frac{(x+u_i)(x+v_i)}{k_i},
            \qquad x=t+\sum_{j\ne i}d_j.
\]
The implied constant is absolute.
\end{theorem}
The surviving fraction is $O(m^{-1/2})$. We now count distinct edges. A shift used in both roles gives two typed vertices.
\begin{theorem}[A family with many edges before the final congruence]\label{cross}
For all sufficiently large $T$ there is a finite family of $E$ distinct edges on $V$ typed vertices with $E/V\ge(\log T)^{0.65}$. For every integer translation, every edge gives an input $g(x+t)$ integral at all primes dividing $RS$ and at every prime up to $\exp((\log T)^{1/5})$. Every individual edge can be made integral by an integer translation. Yet for each common integer translation $t$, the number $E(t)$ of integral edges satisfies $E(t)/V\le(\log T)^{-0.30}$. The denominator $V$ in the last estimate counts all vertices of the original family, including those that become isolated.
\end{theorem}

\newpage
\lead{Using the primes of $K_e$}
Congruences at primes dividing $K_e$ enforce integrality there. Under a separation condition they also supply a correction specific to that edge once the individual vertex factors are accounted for. We therefore need both many edges and enough suitable primes on each edge.

For a vertex $r$ of reduced denominator $d_r$, define the linear and quadratic polynomials
\[
 L_r(t)=d_r(t+r),\qquad Q_r(t)=d_r^2 F(t+r).
\]
We use $L_r$ at a linear vertex and $Q_r$ at a quadratic vertex. The \emph{denominator condition} requires every prime of $d_x$ to divide $RS$ and at least one of $x,y$ to be integral at each prime of $RS$. Write $K_e=R^2-RS+S^2$ on edge $e$.

\begin{theorem}[A finite sufficient condition]\label{crit}
There is an absolute constant $C$ with the following property for sufficiently large $V$. Suppose a family of $E$ distinct edges on $V$ typed vertices satisfies the denominator condition on every edge and
\[
 E/V\ge C\sqrt{\log(2V)}\log\log(3V).
\]
Suppose also that the following finite conditions hold.
\begin{enumerate}
\item The $K_e$ are squarefree, pairwise coprime and coprime to $6$. For some positive integer $W\ge C\sqrt{\log(2V)}$ they satisfy
$W\le\omega(K_e)\le 2W$.
\item For each $p\mid K_e$ one can order the two linear vertices as $w,z$ so that at $t\equiv-w\bmod p$ the only vertex polynomials vanishing modulo $p$ are $L_w,Q_x,Q_y$.
\end{enumerate}
Then there are constants $B$ and $\kappa$ depending on the family for which
\[
 \#\{1\le n\le X:\tau(n)=\tau(F(n))\le B\}
        \gg_{\rm family}\sqrt X/(\log X)^\kappa .
\]
In particular some fixed common divisor count recurs infinitely often.
\end{theorem}
Sections~\ref{sec:gridcount}, \ref{sec:cross} and \ref{sec:impl} give the proofs. The existence of a family satisfying Theorem~\ref{crit} remains to be shown.

\lead{How far the constructed family is from the criterion}
In Theorem~\ref{cross} we have $\log V\sim4\log T$. Before the last congruence, $(\log T)^{0.65}$ exceeds the required order $(\log T)^{1/2}\log\log T$. Two obstacles remain.
\begin{enumerate}
\item \emph{One translation for all edges.} Each edge separately admits an integral translate. With a common translate the surviving edge count divided by the original $V$ tends to zero. Removing isolated vertices changes the denominator, so this estimate leaves open the density on the smaller vertex set.
\item \emph{Primes available for correction.} Even before translation the construction imposes $\omega(K_e)\le(5/4)\log\log T$ by \eqref{tupleconds}. Theorem~\ref{crit} requires at least a constant times $\sqrt{\log T}$ primes per edge at this size of $V$. For a subfamily on $V'$ vertices to pass this test one would need $\log V'\ll(\log\log T)^2$. The density and separation conditions would still have to hold on that subfamily.
\end{enumerate}
Thus the example of Theorem~\ref{cross} distinguishes high initial density from the simultaneous conditions needed for the proof. Neither upper bound excludes other configurations.

\clearpage
\running{The original coefficients}
\section{Proofs for the original coefficients}\label{sec:proofs}
We prove Theorems~\ref{main}, \ref{quantitative} and \ref{rr:more}. After the divisibility argument in case~I, we apply the method of Section~\ref{sec:method} to three linear factors in case~II. The remaining cases use a cubic identity. A double root introduces squares, so each new prime in a squarefree factor contributes $3$ to the divisor count after squaring. We first treat equality in Section~\ref{sec:repeated} and then classify all ratios in Section~\ref{sec:rrplus}. For $n^2+1$ one may go directly to Section~\ref{sec:even}, which develops the cubic identity independently. All three constructions use the estimates of Appendix~\ref{sec:appendix}.

\subsection{Case I. The zero constant term}\label{sec:zero}
If $c=0$, then $f(n)=n(an+b)$. For a positive value of $f(n)$ the integer $an+b$ is at least one. If it exceeds one, the argument preceding Conjecture~\ref{conj} proves strict inequality. Consequently equality is equivalent to $an+b=1$. The only possible solution is $(1-b)/a$, which is valid precisely when it is a positive integer. Thus $X^2$ gives only $1$, $X^2-X$ gives only $2$, and $X^2+X$ and $2X^2+3X$ give no solutions.

\subsection{Case II. Two distinct rational roots}\label{sec:split}
Examples include $X^2-1$, $X^2+3X+2$, $X^2-5X+6$ and $2X^2+5X+2$. The argument treats nonintegral roots without requiring primitive coefficients.

Suppose that $f(X)=aX^2+bX+c$ has integer coefficients, that $a>0$ and $c\ne0$, and that $b^2-4ac$ is a nonzero square. Write
\[
 f(X)=a(X-r_1)(X-r_2),\qquad r_0=0.
\]
The three rational numbers $r_0,r_1,r_2$ are distinct. We prove that for every $\lambda\in\mathbb Q_{>0}$ there is a constant $B$ such that
\begin{equation}\label{split:count}
 \#\{1\le n\le X: f(n)>0,\ \tau(n)=\lambda\tau(f(n)),\ 
          \max(\tau(n),\tau(f(n)))\le B\}
       \gg_{f,\lambda}\frac{X}{(\log X)^N},
\end{equation}
where $N$ is an absolute constant.

\subsubsection{A family of linear forms}
Fix a sufficiently large even integer $m$, independent of $f$ and $\lambda$, and set $N=3^m$. With $L=10N$ as in Appendix~\ref{sec:appendix}, the interval for the number of remaining prime factors at a vertex has center $\mu=4\log L-\log 10$ and radius $H=\lceil m^{3/4}\rceil$.
Use the vertices $\sigma\in\{0,1,2\}^m$. Each edge $e$ fixes the letters $e_j$ outside one coordinate $i$ and contains the vertices $e(0),e(1),e(2)$ obtained by varying that coordinate.
For integers $h_i>\max(0,r_1,r_2)$ to be chosen later, put
\[
 d_{i,l}=h_i-r_l,\qquad v_\sigma=\prod_{j=1}^m d_{j,\sigma_j},
 \qquad A_e=\prod_{j\ne i}d_{j,e_j}.
\]
The quantities $d_{i,l},v_\sigma,A_e$ may be rational. For a common parameter $T$ set
\begin{equation}\label{split:forms}
 n_e=\frac{T}{A_e}+h_i,\qquad
 n_e-r_l=\frac{T+v_{e(l)}}{A_e}\quad(0\le l\le2).
\end{equation}
Thus the three linear factors of $n_e f(n_e)$ come from three vertices of the same edge. In particular, the same form $T+v_\sigma$ occurs on all $m$ edges through $\sigma$.

For a nonzero rational $z$ let $\nu_p(z)$ be its valuation at $p$. At primes where $n_e$ and $f(n_e)$ are integral, the local factor of their divisor-count ratio is
\[
 D_p(e)=\frac{1+\nu_p(n_e)}{1+\nu_p(f(n_e))}.
\]
\lead{The local target}
Let $S$ be a finite set containing the prime divisors of $a$ and of the numerators and denominators of all $d_{i,l}$. Suppose the parts of $T+v_\sigma$ outside $S$ are squarefree and pairwise coprime, and let $c_\sigma$ count their prime factors. For positive integral inputs and outputs, \eqref{split:forms} gives
\[
 \frac{\tau(n_e)}{\tau(f(n_e))}
 =\underbrace{\prod_{p\in S}D_p(e)}_{Q_e}\,
 2^{c_{e(0)}-c_{e(1)}-c_{e(2)}} .
\]
Lemma~\ref{commoncover} will give labels $b_e$ depending only on the grid and the interval, before any $c_\sigma$ is known. With $Q_e=\lambda 2^{b_e}$ on every edge, a single edge with $b_e=c_{e(1)}+c_{e(2)}-c_{e(0)}$ suffices. We prove the stronger local assertion that the $Q_e$ can be prescribed independently as arbitrary positive rationals. The difficulty is that an adjustment at a shared vertex affects several edges at once.

\subsubsection{The local change at one vertex}
Let $S_0$ consist of the primes at most $2L$, the prime divisors of $a$, and the primes occurring in the numerators or denominators of any nonzero difference $r_l-r_{l'}$.
For a target edge $e$ of direction $i$, assign a fresh prime $p\notin S_0$.
Impose on the $h_j$ the conditions
\begin{equation}\label{split:pattern}
 \nu_p(d_{j,l})=
 \begin{cases}
 1 & j\ne i\text{ and }l=e_j,\\
 0 & \text{otherwise}.
 \end{cases}
\end{equation}
These are obtained modulo $p^2$. At each $j\ne i$ lift the specified root to valuation exactly one, and at $i$ avoid the three distinct roots modulo $p$.

The maximum of $\nu_p(v_\sigma)$ is $m-1$, attained precisely on $e$.
For any integer $s\ge0$ we can require
\begin{equation}\label{split:local}
 \nu_p(T)=m-1,\qquad
 \nu_p(T+v_\sigma)=\nu_p(v_\sigma)+s\,\mathbf 1_{\sigma=e(0)} .
\end{equation}
Indeed, the three numbers $p^{1-m}v_{e(l)}$ are distinct units modulo $p$. For $s=0$ choose $p^{1-m}T$ to be a unit avoiding their negatives. For $s>0$ choose this unit to have sum of valuation exactly $s$ with $p^{1-m}v_{e(0)}$. All other vertices have valuation below $m-1$, so the asserted valuations there are automatic. In each case one residue class for $T$ modulo $p^{m+s}$ suffices. Also $\nu_p(A_{e'})\le m-1$ for every edge $e'$, so $T/A_{e'}$ is integral at $p$.

Write $\epsilon_0=1$, $\epsilon_1=\epsilon_2=-1$. At $s=0$, formula~\eqref{split:forms} gives $\nu_p(n_{e'}-r_l)=\nu_p(d_{j,l})$ on every edge $e'$ of direction $j$. Hence
\[
 D_p(e')=
 \begin{cases}
 1 & j=i,\\
 2^{\epsilon_{e_j}} & j\ne i .
 \end{cases}
\]
On changing $s$ from zero, only edges containing $e(0)$ are affected.
The multiplier on $e$ is $s+1$. On the edge of direction $j\ne i$ through $e(0)$, the factor of valuation one has its valuation raised to $1+s$, so the multiplier is $((s+2)/2)^{\epsilon_{e_j}}$. We record these two multipliers, before applying the signs on the other edges, as
\[
                      g_s=\big(s+1,(s+2)/2\big).
\]

\lead{Cancelling the changes on the other edges}
For example, take two coordinates and target the edge $(0,1),(1,1),(2,1)$. At level $s=2$ the ratio on this edge is multiplied by $3$. On the edge $(0,0),(0,1),(0,2)$ the distinguished vertex $(0,1)$ belongs to the denominator, so the multiplier is $1/2$. The other four edges are unchanged. Combining levels $2,2,5$ with the inverse change at level $26$ gives the respective multipliers
\[
 3^2\cdot 6/27=2,\qquad
 (1/2)^2\cdot(2/7)\cdot14=1 .
\]
The same cancellation works at every other edge through the vertex, with either sign. The next lemma generalizes this computation.

\begin{lemma}\label{split:group}
The subgroup of $\mathbb Q_{>0}^2$ generated by the $g_s$ under componentwise multiplication contains $(q,1)$ for every positive rational $q$.
\end{lemma}
\begin{proof}
The identities
\[
 \frac{g_2^2g_5}{g_{26}}=(2,1),\qquad
 \frac{g_7}{g_1^2}=(2,2)
\]
give both $(2,1)$ and $(1,2)$. Use induction on positive integers $q$.
Even $q$ follow by multiplication. For odd $q\ge3$, put $u=(q+1)/2$.
As $g_{u-2}=(u-1,u/2)$, the induction hypothesis and $(1,2)$ give $(1,u)$.
Dividing $g_{q-1}=(q,u)$ by $(1,u)$ gives $(q,1)$. Quotients now give every positive rational.
\end{proof}

\subsubsection{Realizing signed changes with a fixed supply of primes}
An inverse change in Lemma~\ref{split:group} requires a prime already at a positive level. We therefore prepare a finite set of primes, called the reserve, with an initial product of one on each edge. The indices $i,\sigma$ and the initial levels can be chosen before the $h_j$. The actual congruences on $T$ in~\eqref{split:local} will be imposed after the $h_j$ are fixed.
Consider a finite list of possible target vectors $(q_e)_e$.
For each vector and each edge, express $(q_e,1)$ as a product of signed powers of the $g_s$.
A positive occurrence of $g_s$ can be implemented at a prime of pattern~\eqref{split:pattern} by changing the initial choice $0$ to $s$. A negative occurrence can be implemented by changing the initial choice $s$ to $0$.
The initial choices must themselves have a controlled product on every edge.

For this purpose put $w_0=2$, $w_1=w_2=1$, and $W(\sigma)=\prod_j w_{\sigma_j}$.
A collection consists of $W(\sigma)$ distinct primes for each pair $(i,\sigma)$ of a direction and a vertex. Their pattern is~\eqref{split:pattern} for the edge of direction $i$ through $\sigma$, and in~\eqref{split:local} the distinguished vertex is now $\sigma$ itself.
Initialize all primes in a collection at the same level $s$. For a general distinguished vertex $\sigma$, the multiplier on a receiving edge through $\sigma$ varying $j$ is the corresponding component of $g_s$ raised to $\epsilon_{\sigma_j}$.

The initial product on every edge is exactly one. In fact, fix an edge $e'$ of direction $j$. At level zero each direction $i\ne j$ contributes a power of two with exponent
\[
 \sum_\sigma W(\sigma)\epsilon_{\sigma_j}
     =4^{m-1}\sum_{l=0}^2 w_l\epsilon_l=0,
\]
and direction $j$ contributes one. Changing the whole collection to level $s$ multiplies the product on $e'$ by
\[
 \left((s+1)\big((s+2)/2\big)^{m-1}\right)^{
     \sum_{\sigma\in e'} W(\sigma)\epsilon_{\sigma_j}}=1,
\]
since the sum in the exponent again contains the factor $2-1-1$.
Use a separate collection for each signed occurrence, with the prescribed initial level. To activate it make the change at just one prime assigned to $(i,e(0))$. By Lemma~\ref{split:group}, combining the signed occurrences for a target edge multiplies its ratio by the desired rational and leaves every other ratio unchanged. Reserve disjoint collections for all the alternative vectors and include one extra unchanged collection at level zero.

\subsubsection{Choosing the parameters}
We claim that, for any prescribed positive rational numbers $Q_e$, the integers $h_i$ and a progression for $T$ can be chosen so that the $v_\sigma$ are distinct, the $n_e$ are integers, and
\begin{equation}\label{split:product}
                       \prod_{p\in S}D_p(e)=Q_e
\end{equation}
for a fixed finite set $S$ containing $S_0$ and all the reserved primes.

The $h_i$ must satisfy the patterns at the reserved primes. Yet the $h_i$ can introduce new prime factors, which in turn affect the required corrections. We break this dependence by bounding the total multiplicity of these new prime factors uniformly for \emph{any} finite reserve.

Fix an integer $h_*>\max(0,r_1,r_2)$.
For $p\in S_0$ require every $h_i$ to be sufficiently close to $h_*$ modulo a power of $p$ that $\nu_p(h_i-r_l)=\nu_p(h_*-r_l)$ for $0\le l\le2$.
Impose also the prescribed patterns for any finite collection of reserved primes.
By the Chinese remainder theorem we may write $h_i=Jy+t_i$ with one common integer variable $y$, where the primes of $J$ are precisely those just used.
Write $r_l=u_l/b_l$ in lowest terms with $b_l>0$. For $p\le Y^{1/L^4}$ with $p\nmid J$ exclude the roots of
\[
                   \prod_{i=1}^m\prod_{l=0}^2 (b_l h_i-u_l).
\]
There are at most $3m\le L$ such roots modulo $p$, as the leading coefficient is a unit there. No classes are excluded at primes of $J$. By Lemma~\ref{sieve} with $q=1$ and the lower bound for $V(z)$ following its proof, there is a choice $Y<y\le2Y$ for arbitrarily large $Y$ for which every prime of this product outside $J$ exceeds $Y^{1/L^4}$. For sufficiently large $Y$ the product is positive and at most $Y^{3m+1}$. Thus the combined multiplicity outside $J$ is at most $(3m+1)L^4$. The lower threshold for $Y$ may depend on $J$, but this multiplicity bound is independent of the supply of reserved primes.

The $v_\sigma$ are distinct. For two different words choose a coordinate where they differ and a direction $i$ other than that coordinate. A prime in the extra collection matching the first word outside $i$ gives its product valuation $m-1$ and the other valuation at most $m-2$.

Include in $S$ all primes of $J$ and all primes occurring in the numerators or denominators of the $d_{i,l}$ and the nonzero differences $v_\sigma-v_{\sigma'}$.
For every nonreserved $p\in S$, choose
\[
             \nu_p(T)=1+(m+1)\max_{i,l}|\nu_p(d_{i,l})|.
\]
Then $T/A_e$ is integral at $p$, and $\nu_p(n_e-r_l)=\nu_p(d_{i,l})$ for an edge of direction $i$. The nonreserved product $U_e$ of the $D_p(e)$ therefore ranges over a finite list of vectors known in advance. Indeed the valuations at $S_0$ are fixed, the arrays of positive valuations outside $J$ have bounded total sum, and primes added only for differences contribute one. This also shows that the list does not depend on the number of reserved primes.

\lead{Order of choices}
Given $(Q_e)_e$, prepare the collections for all possible vectors $(Q_e/U_e)_e$ before selecting the $h_i$. Choose the $h_i$ by the preceding sieve, compute $U_e$ on every edge and activate just the collections for the resulting vector. The unused collections still contribute one on every edge. The local conditions on $T$ are simultaneous by the Chinese remainder theorem. This proves~\eqref{split:product}. Outside $S$ each $A_e$ is a unit, so $T/A_e$ is integral at every prime and hence is an integer.

\subsubsection{Counting solutions}
Apply Lemma~\ref{commoncover} with these ternary edges. It gives integers $b_e$ in $[\mu-3H,\mu+3H]$ such that whenever at least $7N/8$ vertices receive integer values $c_\sigma\in[\mu-H,\mu+H]$, some fully assigned edge satisfies
\begin{equation}\label{split:hit}
                  b_e+c_{e(0)}=c_{e(1)}+c_{e(2)} .
\end{equation}
Indeed each unassigned vertex removes at most $m$ edges. At least $mN/3-mN/8$ edges remain, and each has exactly one suitable label in the indicated interval.
Take $Q_e=\lambda 2^{b_e}$ in~\eqref{split:product}.

Write $T=T_0+Mt$ for the progression already constructed. The modulus $M$ is supported on $S$ and can be chosen with $\nu_p(M)>\max_\sigma\nu_p(T_0+v_\sigma)$ for every $p\in S$. Put
\[
 R_\sigma(t)=\frac{T_0+Mt+v_\sigma}
                   {\prod_{p\in S} p^{\nu_p(T_0+v_\sigma)}} .
\]
These are integral linear forms, since the denominators of the $v_\sigma$ are supported on $S$. Each is a unit at primes of $S$, and each has one simple root modulo every prime outside $S$. These roots are pairwise distinct by the inclusion of the differences in $S$. Hence the family is admissible and its values are pairwise coprime. Lemma~\ref{concen} with $k=N$ now gives
$\gg Y/(\log Y)^N$ integers $Y<t\le2Y$ with squarefree values and at least $7N/8$ of the counts $c_\sigma=\omega(R_\sigma(t))$ in the required interval. Here the exponent $N$ follows from the $N$ distinct forbidden classes at every prime outside $S$.

For the edge supplied by~\eqref{split:hit}, formula~\eqref{split:forms} now gives
\[
 \frac{\tau(n_e)}{\tau(f(n_e))}
 =Q_e\,2^{c_{e(0)}-c_{e(1)}-c_{e(2)}}=\lambda .
\]
Both divisor counts are bounded, since the contributions from $S$ are fixed on each edge and the three selected counts are bounded. All the $n_e$ are increasing affine functions of $t$ with positive slope. Choosing $Y$ a sufficiently small fixed multiple of $X$ ensures $1\le n_e\le X$ and $f(n_e)>0$ for large $X$. Each integer is obtained from at most one $t$ per edge, so the multiplicity is at most $mN/3$. This proves~\eqref{split:count}.

\subsection{Case III. Equality at a double root}\label{sec:repeated}
For $(X+1)^2$, $(X-1)^2$ and $(2X+1)^2$ a solution must itself be a square, since an integer has an odd number of divisors exactly when it is a square. A content such as the factor $3$ in $3(X+2)^2$ changes this constraint. We first prove equality for every quadratic with a double root and nonzero constant term. Section~\ref{sec:rrplus} then identifies the extra choices needed to prescribe the ratio.

Clearing the denominator of the repeated root gives
\[
 f(n)=g(hn+k)^2,\qquad g,h\in\mathbb N,\quad
 k\in\mathbb Z\setminus\{0\},\quad \gcd(h,k)=1.
\]
The scalar $g$ is integral because the coefficients of $(hn+k)^2$
have greatest common divisor one. Put $C=gk^2$ and $D=ghk$.
Taking $n$ to be $C$ times a square ensures that $n$ and $f(n)$
have the same squarefree part whenever $f(n)>0$. For $f(n)=(n+1)^2$
this enforces the necessary condition that $n$ be a square.

\subsubsection{The substitution and the shared primes}

Take a sufficiently large even $m$ and use the grid of words of length $m$
on $\{r,s,u,w\}$, with $N=4^m$ vertices and $mN/4$ coordinate edges.
In coordinate $i$ choose positive integers $r_i,s_i,u_i,w_i$ satisfying
$u_i=r_i+s_i$ and $w_i^2=r_i^2+r_i s_i+s_i^2$.
Let $v_\sigma$ be the product of the entries selected by the word $\sigma$.
On an edge $e$ varying coordinate $j$, let $A_e$ denote the product over
the other coordinates, so $v_{e(d)}=A_e d_j$ for each letter $d$.
For a fixed multiple $M$ of all $v_\sigma$ define
\[
 K_e=\frac{M w_j^2}{A_e r_j s_j u_j},\qquad
 Q_\sigma(t)=1+D(Mt/v_\sigma)^2 .
\]
We will make every $K_e$ integral. Direct expansion gives
\begin{align}
 1+D K_e^2 t^2 Q_{e(w)}(t)^2
 &=Q_{e(r)}(t)Q_{e(s)}(t)Q_{e(u)}(t),\label{rr:cubic}\\
 n_e=C K_e^2t^2 Q_{e(w)}(t)^2
 &\quad\Longrightarrow\quad
 f(n_e)=C\prod_{d\in\{r,s,u\}} Q_{e(d)}(t)^2.\label{rr:target}
\end{align}
For the second equality note that $h n_e+k=k(1+D K_e^2 t^2 Q_{e(w)}(t)^2)$. For the first use
$r_j^2+s_j^2+u_j^2=2w_j^2$ and
$r_j^2s_j^2+r_j^2u_j^2+s_j^2u_j^2=w_j^4$.

\subsubsection{The label equation and the obstruction modulo four}
Suppose for a moment that we have fixed the valuations at a finite
set of primes containing those of $CK_e$ for all $e$. Outside this set,
assume that $t$ and all the $Q_\sigma(t)$ have squarefree, pairwise
coprime parts. Write $c_0,c_\sigma$ for the numbers of primes in these
parts and $T_e$ for the contribution of the fixed primes to the ratio.
Each remaining prime occurs twice in the relevant square, so
\[
 \frac{\tau(n_e)}{\tau(f(n_e))}
 = T_e\,3^{c_0+c_{e(w)}-c_{e(r)}-c_{e(s)}-c_{e(u)}}.
\]
We want $T_e=3^{b_e}$ for labels $b_e$ chosen before the counts are
known. The covering must then supply an edge on which
$b_e=c_{e(r)}+c_{e(s)}+c_{e(u)}-c_{e(w)}-c_0$.

To obtain a correction specific to $e$, we make two of the three
quadratics on the right of \eqref{rr:target} share a prime. Those
vertices lie together on no other edge. If the prime has exponents
$a$ and $1$ in the two quadratic values, the
correction to multiplying their separate divisor counts after squaring is
\[
 J_a=\frac{2a+3}{3(2a+1)}\qquad(a\ge1).
\]
Call a positive rational \emph{odd} if its numerator and denominator
in lowest terms are both odd. Reduce such rationals modulo $4$ by
inverting the denominator. Each $J_a$ is $1$ modulo $4$. Conversely,
every odd rational congruent to $1$ modulo $4$ is a product of $J_a$'s
and their inverses. In fact,
\begin{equation}\label{rr:products}
 \prod_{a=1}^{b-1}J_a=\frac{2b+1}{3^b}\quad(b\ge1),
 \qquad J_1J_2J_3=\frac19 .
\end{equation}
Thus any odd rational reduces to a power of $3$ modulo the group
generated by the $J_a$'s, and an even power belongs to this group.

Here is how the group enters the construction. We will first obtain
$\tau(CK_e^2)/\tau(C)=G Y_e$ with $G$ common to all edges and $Y_e$
an odd rational. We will keep $t$ a unit at the fixed primes, arrange
that the fixed part of each $Q_\sigma(t)$ is coprime to every
$CK_e$, and give the square of each such part the same divisor
count $U$. The vertex $e(w)$ then contributes
$U$ on the left and the triple on the right contributes $U^3 I_e$,
where $I_e$ is its product of shared-prime corrections. If we also
multiply every initial $\tau(CK_e^2)$ by $X_0$, we get
\[
  T_e=\frac{X_0 G Y_e}{U^2 I_e}.
\]
Thus it suffices to arrange
$I_e=J_0Y_e/3^{b_e}$ and $X_0=U^2J_0/G$, with $J_0$ a common
product of corrections clearing the inverse factors. We verify
these normalizations in \eqref{rr:normalized} and \eqref{rr:shared}.
By \eqref{rr:products}, the exact test for $Y_e/3^{b_e}$ to admit
a signed product is
\[
                 Y_e\equiv 3^{b_e}\pmod4 .
\]
In particular, the fixed factors constrain the parity of each label.
For example, if $Y_e=5$ then $b_e=2$ gives $5/9=J_1$, whereas
$b_e=1$ gives $5/3\equiv3\bmod4$ and hence no signed product.

\subsubsection{Choosing directions with either parity}

The prescribed label parity can disagree with the parity required by
the vertex counts. We will pair directions so that in each $4$ by $4$
plane spanned by a pair, at least one of the eight edges has matching parities. The
quantity we must control in direction $i$ is the parity of
$\Omega(r_i s_i u_i w_i)$, as the calculation in \eqref{rr:bits}
will show. This explains the sign condition in the next lemma.

Write $\Liouv(n)=(-1)^{\Omega(|n|)}$ for $n\ne0$.
We need the following consequence of a theorem of Frantzikinakis and Host.

\begin{lemma}\label{rr:signs}
Set
\[
 r=x^2-y^2,\quad s=y(2x+y),\quad
 u=x(x+2y),\quad w=x^2+xy+y^2 .
\]
Fix any pair of residue classes for $x,y$ modulo an integer $q$
divisible by all primes up to a sufficiently large absolute constant.
For either prescribed sign there are integers $x>y>0$ in these classes
such that $\Liouv(rsuw)$ has that sign and the part of $rsuw$
supported on primes not dividing $q$ is squarefree.
\end{lemma}

\begin{proof}
Here $u=r+s$ and $w^2=r^2+rs+s^2$. The form $w$ is the norm
form $Q_3$ of \cite[Theorem~9.7]{FH}. In the case we need, that theorem
says that the average on $[1,Z]^2$, with a convex set indicator inserted,
of
\[
 G(Q_3(x,y))\prod_{j=1}^s F_j(L_j(x,y))
\]
tends to zero if $G$ is bounded by one and multiplicative, $F_1$ is an
aperiodic multiplicative function bounded by one, $G,F_1$ are extended
evenly, and the remaining $F_j$ are bounded. The integral homogeneous
linear form $L_1$ must be independent of each other form. Here
aperiodicity means mean zero on every infinite arithmetic progression.
Take $G=F_1=\Liouv$, extending the function by zero at zero.
Its aperiodicity follows from the identity
$\Liouv(n)=\sum_{d^2\mid n}\mu_{\rm Mob}(n/d^2)$ and the
prime number theorem for the M\"obius function in progressions,
by first truncating the sum over $d$.
Use $L_1=x-y$ and take the other five forms to be
$x+y,y,2x+y,x,x+2y$. Multiply the Liouville functions on $x$ and $y$
by the prescribed residue indicators. The triangle $1\le y<x\le Z$
is convex. Thus each sign occurs on half the points in those classes,
up to $o_q(Z^2)$.

For $p\nmid q$ the six linear factors have distinct projective zeroes
modulo $p$, disjoint from those of $w$, by substitution. The quadratic
has at most two projective zeroes and these are simple. Consequently
$p^2\mid rsuw$ requires either $p\mid x,y$, divisibility of one of the
linear factors by $p^2$, or $p^2\mid w$. In the last case, if $p\nmid y$
then $x/y$ lies in at most two classes modulo $p^2$, and otherwise
$p\mid x,y$. Each linear factor likewise gives one linear congruence
modulo $p^2$ with a unit coefficient. Combining these conditions with
the fixed classes modulo $q$, and counting one variable at a time, bounds
the number of exceptions for each $p$ by
\[
 O\left(\frac{Z^2}{q^2p^2}+\frac Zq+1\right)
\]
with an absolute constant. Only $p\ll Z$ can occur, since the individual
factors have size $O(Z^2)$. Summing the last two terms costs $o_q(Z^2)$
by the prime number theorem. The first term sums to less than one
quarter of the number of points in the prescribed classes if the
absolute cutoff in $q$ is sufficiently large. Both signs therefore remain.
\end{proof}

\subsubsection{Congruences fixed before the directions}
We separate two decisions about the shared primes. Their identities
must be known when we choose the directions, so that the appropriate
roots coincide. Their exponents in the quadratic values can wait
until we know the labels. We may therefore carry out the next step
with any prescribed positive number of primes per edge. The bound following
\eqref{rr:bits} will apply uniformly to every such choice.

Fix $L=10N$, $\mu=4\log L-\log 10$, $H=\lceil m^{3/4}\rceil$.
Let $S$ consist of all primes up to $2L$, all prime divisors of $CD$,
and all primes below the cutoff in Lemma~\ref{rr:signs}. For every
$p\in S$ put $c_p=\nu_p(C)$ and choose a positive multiple $k_p\ge4$
of $2^{\nu_2(c_p+1)+2}$. At this prime prescribe, in every coordinate,
\begin{equation}\label{rr:small}
 \nu_p(s_i)=k_p,\qquad \nu_p(r_i)=\nu_p(u_i)=\nu_p(w_i)=0 .
\end{equation}
For odd $p$ this is obtained with $x\equiv1$, $y\equiv p^{k_p}$
modulo $p^{k_p+1}$. At $p=2$ use $x\equiv1$ and
$y\equiv 2^{k_p-1}$ modulo $2^{k_p+1}$.

Reserve a finite number of distinct primes for each edge. A bound
for the number needed will be given below. Each reserved prime $p$
lies outside $S$, is sufficiently large in terms of $m$, and satisfies
$p\equiv1\pmod{24|D|}$. Dirichlet's theorem supplies such primes.
Both $3$ and $-D$ are nonzero squares modulo $p$ by quadratic
reciprocity. For a prime reserved for an edge varying coordinate $j$,
impose the following conditions.
\begin{enumerate}
 \item All entries of all coordinates are units at $p$, and
 $\nu_p(r_j-s_j)=1$.
 \item The vertex products are distinct modulo $p$ up to sign, except
 for the pairs obtained by interchanging $r$ and $s$ at $j$ with every
 other letter unchanged.
\end{enumerate}
Use $y=1$ locally in each coordinate. At $j$ solve $x^2-2x-2=0$
modulo $p$ and lift to valuation exactly one using simplicity.
Here $r_j=s_j\ne0$, $u_j=2r_j$ and $w_j^2=3r_j^2$ modulo $p$.
Install the other coordinates successively. For existing products $B,B'$
and different letters $d,d'$, the equation
$B^2d(x,1)^2=B'^2d'(x,1)^2$ modulo $p$ excludes at most four values
of $x$, since no two of the four polynomials are proportional for large
$p$. Also exclude their zeroes. The number excluded is bounded solely
in terms of $m$. For identical letters, distinct old squares remain
distinct. This proves both requirements. Reserve at least one prime
per edge, so the integer products $v_\sigma$ are distinct. For two
different words use a prime attached to a direction other than one
where they differ.

Combine all prescriptions by the Chinese remainder theorem. Choose
the directions successively by Lemma~\ref{rr:signs}, requiring
$\Omega(r_i s_i u_i w_i)$ to be odd in half of them and even in the
other half. At any prime outside $S$ occurring in an earlier direction,
require all entries of the new direction to be units. This is possible
by avoiding the at most seven roots at $y=1$. These primes are distinct
from the reserved primes. Thus each prime in the entries outside $S$
belongs to exactly one letter of one coordinate, and has exponent one.
Let $n_{i,d}$ count such primes for the letter $d$ in coordinate $i$.
In particular, the sums $\sum_d n_{i,d}$ have the prescribed parities,
since every $k_p$ is even.

\subsubsection{Fixed factors and a uniform bound on the reserve}

We now construct an initial $M$. At $p\in S$ take
$\nu_p(M)=(m+1)k_p$. Then
\[
 \frac{c_p+2\nu_p(K_e)+1}{c_p+1}
\]
is an odd rational congruent to $1$ modulo $4$, since $\nu_p(K_e)$ is
a nonnegative multiple of $k_p$. These factors range over a fixed
finite set independent of the reserve.

The numbers $n_{i,d}$ can be large. We assign consecutive odd levels
so that the product of the relative contributions telescopes. In
particular, the shift by $-2$ below will give the same ratio $3/5$
for every group size.

For each $(i,d)$ divide its $n_{i,d}$ primes into at most two groups
of odd size, using no groups for the empty set. For a group of odd
size $q$ take $B=2+3q$ and assign the $q$ primes the distinct levels
\[
 E_p=2\nu_p(M)+1=B,B+2,\ldots,B+2q-2 .
\]
Use $\prod_p E_p$ over these primes as the contribution of the group
to a common multiplier. When $i$ is fixed on an edge and the chosen
letter is $d$, or when $i$ varies and $d\in\{r,s,u\}$, the actual
contribution relative to this multiplier is
\[
 R=\prod_p\frac{E_p-2}{E_p}
   =\frac{B-2}{B+2q-2}=\frac35=3J_2J_3 .
\]
For example, a group of three primes has levels $11,13,15$ and gives
$(9\cdot11\cdot13)/(11\cdot13\cdot15)=3/5$. If $i$ varies and
$d=w$, the square of $w_i$ in $K_e$ shifts each level by $4$, so the
relative contribution is
\begin{align*}
 S_q&=\prod_p\frac{E_p+4}{E_p}
       =\frac{(B+2q)(B+2q+2)}{B(B+2)}\\
 &=R^{-2}\frac{B-2}{B}\frac{B-2}{B+2}
         \frac{B+2q}{B+2q-2}\frac{B+2q+2}{B+2q-2}.
\end{align*}
The four fractions after $R^{-2}$ form a product of three
ratios of successive odd numbers and three inverse ratios.
Each increasing ratio is $3J_a$ for some $a\ge1$, and the powers of
$3$ cancel. Also $R^{-2}=J_1/(J_2J_3)$. Thus $S_q$ is a product of
at most nine $J_a$'s or their inverses, uniformly in $q$, and is
$1$ modulo $4$. In all other cases the relative contribution is one.

Include in $M$ to exponent one every prime of a nonzero difference
$v_\sigma^2-v_{\sigma'}^2$ that has not yet been included and is
not reserved. Each adds a common factor $3$. This gives
$\nu_p(M)>\max_\sigma\nu_p(v_\sigma)$ for all $p\mid M$ and integral
$K_e$ whose prime factors divide $M$. In summary,
\begin{equation}\label{rr:ratio}
 \frac{\tau(C K_e^2)}{\tau(C)}=G Y_e,
\end{equation}
where $G$ is a common odd integer and $Y_e$ is the product of the
relative contributions just described. Write $\epsilon_e\in\{0,1\}$
for the bit with $Y_e\equiv3^{\epsilon_e}\pmod4$. Only $R$ is $3$
modulo $4$, and the number of groups at $(i,d)$ is congruent to
$n_{i,d}$ modulo $2$ since all groups have odd size. For an edge
varying $j$, this gives
\begin{equation}\label{rr:bits}
 \epsilon_e\equiv\sum_{i\ne j}n_{i,e_i}
           +n_{j,r}+n_{j,s}+n_{j,u}\pmod2 .
\end{equation}

For any $b_e\equiv\epsilon_e\pmod2$ with $|b_e|\le 4\mu+12H+2$,
the quotient $Y_e/3^{b_e}$ is a product of at most $B_*$ factors
$J_a^{\pm1}$ for a bound $B_*$ available before any reserved primes are
chosen. Indeed, apply \eqref{rr:products} to the fixed finite list
of factors at $S$ and take the maximum total length over the edges.
There are at most $8m$ groups, each contributing at most nine signed
factors and at most one further power of $3$. The remaining power
of $3$ is even by \eqref{rr:bits}, and each pair of powers costs
three signed factors by \eqref{rr:products}. Thus a sufficient reserve
per edge is $1+(1+|\mathcal E|)B_*$ primes, where $\mathcal E$ is the
set of edges. The bound uses only the number of factors, with no
restriction on their indices $a$.

\subsubsection{Covering with a prescribed parity}

Set $\eta=2$ if $-D$ is an integer square and $\eta=1$ otherwise.
In the split case we count the primes of two linear factors for
each vertex. We claim that labels
\[
 b_e\equiv\epsilon_e\pmod2,\qquad
 |b_e-(2\eta-1)\mu|\le (4\eta+1)H
\]
can be chosen so that for any assignment of integers satisfying
\[
 |c_0-\mu|\le H,\qquad |c_\sigma-\eta\mu|\le \eta H
\]
with at most $N/100$ vertex values missing, some fully assigned edge has
\begin{equation}\label{rr:hit}
 b_e+c_0+c_{e(w)}=c_{e(r)}+c_{e(s)}+c_{e(u)} .
\end{equation}

To check the parity condition, temporarily complete a partial assignment
arbitrarily. Pair the $m/2$ directions of odd total parity with those
of even total parity. In each $4$ by $4$ plane on a paired set of
directions $j,l$, sum \eqref{rr:bits} over the four edges varying $j$.
The result modulo $2$ is $\sum_d n_{l,d}$. The corresponding sum over
the four edges varying $l$ is $\sum_d n_{j,d}$, of the opposite parity.
But the four required labels
$c_{e(r)}+c_{e(s)}+c_{e(u)}-c_{e(w)}-c_0$ in either direction
sum modulo $2$ to the sum of all sixteen vertex values. Thus the
number of edges having the correct parity in this plane is odd, in
particular positive. The planes for these pairs partition the edges
into groups of eight. After discarding edges incident to missing vertices
there remain at least $mN/32-mN/100$ fully assigned edges of correct
parity. On each the required label lies in the displayed interval.

We can now apply Lemma~\ref{commoncover}. For completeness, choose labels independently and uniformly from
their allowed sets. The failure probability for any given assignment
is at most $\exp(-c mN/H)$ for an absolute $c>0$. The number of
assignments is at most $(4H+3)^{N+1}$. The union bound proves the
claim for all sufficiently large $m$.

\subsubsection{Realizing the corrections}

Fix such labels. It remains
to realize the exact positive rational $T_e=3^{b_e}$ on each edge.
Express $Y_e/3^{b_e}$ by the signed products above.
Let $J_0$ be the product of one copy of $J_a$ for every
negative occurrence of $J_a$ in these expressions over all edges.
Then
\[
 I_e=J_0Y_e/3^{b_e}
\]
has an expression using only nonnegative exponents, with at most
$(1+|\mathcal E|)B_*$ factors per edge. For each copy $J_a$ in $I_e$
take a separate prime $p$ reserved for $e$. At this prime require
\[
 \nu_p(Q_{e(r)}(t))=a,\qquad
 \nu_p(Q_{e(s)}(t))=1,\qquad
 \nu_p(Q_\sigma(t))=0\quad(\sigma\ne e(r),e(s)).
\]
Indeed the first two quadratics have the same two simple roots modulo
$p$, and their difference at a unit $t$ has valuation exactly one
by the imposed congruences on $r_j,s_j$. For $a>1$ lift the first
to the required exact valuation. For $a=1$ avoid the at most two
lifts giving valuation at least two in either polynomial. No other
quadratic vanishes at that residue. At unused reserved primes take
$t$ a unit avoiding all roots, possible since $p>2N+1$.
All these conditions can be imposed on $Mt$ before fixing the final
$M$, which will remain a unit at the reserved primes.

For each vertex let $V_\sigma$ be the product of $2a'+1$ over the
prescribed positive valuations $a'$ of its quadratic at reserved primes.
Choose an odd integer $U$ divisible by all $V_\sigma$ and sufficiently
divisible that
\[
 X_0=U^2J_0/G
\]
is an odd positive integer. This is possible since $G$ is odd and
$J_0$ is an odd rational. Denote the current values by $M_{\mathrm{in}}$
and $K_{e,\mathrm{in}}$. Multiply $M_{\mathrm{in}}$ by a fresh prime to exponent
$(X_0-1)/2$, omitting the change if $X_0=1$. Choose this prime outside
all the preceding data. The final values satisfy
$K_e/K_{e,\mathrm{in}}=M/M_{\mathrm{in}}$, so the new prime contributes
exactly $X_0$ to every numerator in \eqref{rr:ratio}. Thus
\begin{equation}\label{rr:normalized}
 \frac{\tau(C K_e^2)}{\tau(C)}=X_0 GY_e=U^2 I_e\,3^{b_e}.
\end{equation}
At each vertex with $U/V_\sigma>1$ take a distinct fresh prime
$p_\sigma\equiv1\pmod{24|D|}$, avoiding $M$, the reserved primes
and all differences of vertex squares. Force its valuation in
$Q_\sigma$ to be $(U/V_\sigma-1)/2$ by simple root lifting. It
divides no other quadratic value. Thus the fixed prime part of each
$Q_\sigma$ has divisor count $U$ after squaring.

Require also $t\equiv1\pmod p$ at all primes dividing $M$. Every
$Q_\sigma$ is a unit at these primes since $p\mid M/v_\sigma$.
Use the Chinese remainder theorem to put $t=t_0+Jy$, imposing each
specified positive valuation modulo at least the next prime power,
with the prime divisors of $J$ exactly those just treated. Enlarge each exponent of $J$ beyond all prescribed valuations at that prime. Every chosen class for $t$ is a unit at its prime, since any forced quadratic root is nonzero. All the
congruences on $Mt$ are converted to congruences on $t$ using the
final $M$. Write $P_\sigma$ for the fixed positive part of
$|Q_\sigma|$ supported on primes dividing $J$. Then
$\tau(P_\sigma^2)=U$. The three vertices on the right of
\eqref{rr:target} satisfy
\begin{equation}\label{rr:shared}
 \tau\left(\prod_{d\in\{r,s,u\}}P_{e(d)}^2\right)=U^3 I_e .
\end{equation}
In fact two different vertices belong together to at most one edge.
Hence the only shared primes in this product are exactly the ones
used for $I_e$, and each gives its prescribed correction.

\subsubsection{The final sieve}

Take $t$ as the linear polynomial in $y$ above. For $\eta=1$ use the
$N$ quadratic polynomials $Q_\sigma(t)/P_\sigma$, changing sign
if necessary to make the leading coefficient positive. For $\eta=2$
write $-D=b^2$, $b>0$, and use the two linear factors
$b(M/v_\sigma)t-1$ and $b(M/v_\sigma)t+1$ at each vertex,
dividing each by its part supported on the primes of $J$. Those parts
are fixed because the two factors are odd and differ by two, so they are coprime. The congruences determine which factor is divisible by each fixed prime.
In both cases the polynomials after division are integral since the fixed
parts divide the constant terms, and the variable coefficients before
division are multiples of $J$. Let $F_\sigma$ be the product at the
vertex after division, so that $|Q_\sigma|=P_\sigma F_\sigma$ for
large positive $y$.

All remaining polynomials are units at the primes of $J$. Outside
$J$ the leading coefficients are units, and distinct vertices have
disjoint root sets since a common root would give equal vertex squares
modulo that prime. The form $t$ has no root in common with the vertex
factors. Every remaining linear polynomial has one root per prime
outside $J$. In the nonsplit case the number of roots of each
quadratic is $1+(\frac{-D}{p})$ there, with the symbol defining a
nonprincipal quadratic character outside the excluded primes. Thus the
linear and irreducible quadratic factors have the same mean root
count one, as required by the sieve and concentration estimate.
There are at most $2N+1$ roots in total at any such prime.

Apply Lemma~\ref{concen} to $Y<y\le2Y$. For $\gg_f Y/(\log Y)^L$
parameters all the residual factors are squarefree and pairwise
coprime, $c_0=\omega(t)$ lies in $[\mu-H,\mu+H]$, and
$c_\sigma=\omega(F_\sigma)$ lies in
$[\eta\mu-\eta H,\eta\mu+\eta H]$ at all but at most $N/100$ vertices.
In the split case discard a vertex if either linear count is exceptional.
The covering gives an edge satisfying \eqref{rr:hit}. Its divisor
counts, by \eqref{rr:target}, \eqref{rr:normalized} and \eqref{rr:shared},
are
\begin{align*}
 \tau(n_e)&=\tau(C)U^3 I_e\,3^{b_e+c_0+c_{e(w)}},\\
 \tau(f(n_e))&=\tau(C)U^3 I_e\,3^{c_{e(r)}+c_{e(s)}+c_{e(u)}}.
\end{align*}
They are equal and bounded, since the labels, the fixed factors and
the allowed ranges are all fixed. Each $n_e$ is a polynomial of
degree six in $y$ with positive leading coefficient. Consequently each
output has at most $6|\mathcal E|$ preimages and $n_e\ll_f Y^6$.
This proves a lower bound $\gg_f X^{1/6}/(\log X)^L$ for the number
of solutions $n\le X$ with bounded divisor counts. In particular some
fixed common value occurs infinitely often.

\clearpage
\subsection{Ratios at a repeated root}\label{sec:rrplus}

We prove Theorem~\ref{rr:more}. Recall that $\mathcal P_g$ consists of the primes $p$ with $\nu_p(g)$ odd. We call such a prime \emph{exceptional} if $p\nmid h$. The corrections $J_a$ of Section~\ref{sec:repeated} have zero $2$-adic valuation. We must therefore account for the entire power of $2$ in the target ratio before applying those corrections. We do this by varying the coefficient of the square in $n_e$ and, when available, using one exceptional prime in $f(n_e)$.

\proofpart{The obstruction and the target equations}{rr-target}
For any $n$ with $f(n)>0$,
\[
 \tau(f(n))=\prod_q \bigl(\nu_q(g)+2\nu_q(hn+k)+1\bigr).
\]
Every prime $q\notin\mathcal P_g$ contributes an odd factor. If $q\in\mathcal P_g$ and $q\mid h$, then $q\nmid k$, so its factor is exactly $\nu_q(g)+1$. When all primes of $\mathcal P_g$ divide $h$, it follows that
\[
 \nu_2(\tau(f(n)))=\nu_2(\tau(g)),\qquad
 \nu_2\left(\frac{\tau(n)}{\tau(f(n))}\right)\ge-\nu_2(\tau(g)).
\]
This excludes every disallowed ratio at every input.

Retain $C=gk^2$. Choose a positive multiple $A$ of $|k|$ and replace
$D$ by $hA/k$ throughout the definition of the $Q_\sigma$ and the
cubic identity \eqref{rr:cubic}. The edge products $A_e$ and the
numbers $K_e$ have the same definitions as before. We now have
\begin{equation}\label{rrplus:sub}
 n_e=A K_e^2t^2Q_{e(w)}^2,\qquad
 f(n_e)=C Q_{e(r)}^2Q_{e(s)}^2Q_{e(u)}^2 .
\end{equation}
Indeed $hn_e+k=k(1+DK_e^2t^2Q_{e(w)}^2)$. We will use $C'=C$ in
the first case. In the second case we extract a fixed prime power from
$Q_{e(s)}$ and incorporate its square in $C'$.

To see the algebra behind \eqref{rrplus:sub}, put $Z=D(Mt/A_e)^2$. For the four entries of direction $j$, suppressing the subscript, the identity is
\[
 (Z+r^2)(Z+s^2)(Z+u^2)=(rsu)^2+Z(Z+w^2)^2.
\]
For example $(x,y)=(2,1)$ gives $(r,s,u,w)=(3,5,8,7)$ and
\[
 (Z+9)(Z+25)(Z+64)=14400+Z(Z+49)^2.
\]
Dividing the general identity by $(rsu)^2$ gives \eqref{rr:cubic}. The parameter $A$ enters only through $D$ and the input.

Let $G$ be the common odd multiplier from the ordinary groups of primes and the new primes of differences in Section~\ref{sec:repeated}. With the initial $M$, our target is
\begin{equation}\label{rrplus:require}
 Y_e=\frac{\tau(AK_e^2)}{\lambda\,\tau(C')G},\qquad
 \nu_2(Y_e)=0,\qquad Y_e\equiv3^{b_e}\pmod4.
\end{equation}
Here the labels $b_e$ must cover the assignments in \eqref{rr:hit}. The valuation condition makes $Y_e$ an odd rational. The congruence puts $Y_e/3^{b_e}$ in the group generated by the $J_a$ of \eqref{rr:products}. We can then correct its exact value. For instance $J_1=5/9$ is the correction for a shared prime of valuation one at each of two vertices, since $5$ replaces $3\cdot3$ after squaring.

\par\Needspace{18\baselineskip}
\lead{Two ways to meet the same conditions}
When an exceptional prime $p$ is available, we can increase
$\nu_2(\tau(f(n_e)))$ by extracting $p^b$ from the same position
$e(s)$ on every retained edge. This changes the local divisor count
at $p$ from $\nu_p(C)+1$ to $\nu_p(C)+2b+1$. Since $\nu_p(C)$
is odd, the latter number can have arbitrarily large $2$-adic
valuation. A vertex of the full grid can play the role
of $e(s)$ on one edge and $e(w)$ on another. We therefore keep only
two layers, making $e(s)$ the unique upper vertex of every retained
edge. The paired planes used to control parity are then unavailable.
This changes the order in which we solve \eqref{rrplus:require}.

\begin{center}
\small\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\linewidth}{@{}lYY@{}}
\toprule
 & \textbf{Case one} & \textbf{Case two}\\
\midrule
Prime condition & Every $p\in\mathcal P_g$ divides $h$. & Some $p\in\mathcal P_g$ satisfies $p\nmid h$.\\
Vertices & Full grid & Two adjacent layers\\
Right-hand coefficient & $C'=C$ & $C'=Cp^{2b}$\\
Powers of $2$ & Adjust the coefficient $A$. &
Balance the prime blocks in $A K_e^2$ by choosing $b$.\\
Labels and residues & Determine $Y_e\bmod 4$ first, then choose compatible labels in paired planes. &
Choose the labels first, then adjust $Y_e\bmod 4$ independently on each edge.\\
\bottomrule
\end{tabularx}
\end{center}

In case two, Lemma~\ref{rr:layers} gives the labels.
Lemmas~\ref{rr:separate} and~\ref{rr:odd} together give the residue
adjustment, and Lemma~\ref{rr:extract} supplies the compensating
prime power. Both cases use Lemma~\ref{rr:reserve} for the final
exact corrections. In case two the exponent $b$ at $p$ is common to all edges.
Each label $b_e$ governs a power of $3$ in the covering.

\proofpart{Covering two adjacent layers}{rr-layers}
We need enough edges per retained vertex for the covering argument.
The letter $s$ occurs on average $m/4$ times in a word, so we use
the two layers just at and below this value. Fix a sufficiently large
multiple $m$ of $4$ and write
\[
 N=4^m,\quad L=10N,\quad
 \mu=4\log L-\log 10,\quad H=\lceil m^{3/4}\rceil,\quad j_0=m/4.
\]
A frozen word records the $m-1$ letters outside the variable coordinate of an edge.

\begin{lemma}[Covering two adjacent layers]\label{rr:layers}
In $\{r,s,u,w\}^m$ keep the words with $j_0-1$ or $j_0$ occurrences of $s$, and the edges with $j_0-1$ occurrences of $s$ in the frozen word. Write $V_-,V_+$ for the two layer sizes, $V=V_-+V_+$ and $E$ for the number of retained edges. Then $E\ge mV/8$. There are integer labels $|b_e-\mu|\le5H$ with the following property. For every integer $|c_0-\mu|\le H$ and every assignment of integers $|c_\sigma-\mu|\le H$ leaving at most $V/100$ vertices blank, some fully assigned edge satisfies
\[
     b_e+c_0+c_{e(w)}=c_{e(r)}+c_{e(s)}+c_{e(u)} .
\]
\end{lemma}
\begin{proof}
The sole upper vertex of $e$ is $e(s)$. Each lower vertex has $m-j_0+1$ choices of a non-$s$ letter to vary, whereas an upper vertex has $j_0$ choices of an $s$. Counting incidences gives
\[
 3E=(m-j_0+1)V_-,\quad E=j_0V_+,\quad
 \frac VE=\frac3{m-j_0+1}+\frac1{j_0}\le\frac8m.
\]
Each blank removes at most $m$ edges. At least $(1/8-1/100)mV$ edges remain. On each, the required label differs from $\mu$ by at most $5H$ by the triangle inequality.

Choose all labels independently and uniformly among the integers of the stated interval. Each retained, fully assigned edge succeeds with probability at least $1/(10H+1)$. The probability that any admissible assignment is missed is at most
\[
 (2H+3)^{V+1}
 \exp\left(-\frac{(1/8-1/100)mV}{10H+1}\right)<1
\]
for all sufficiently large $m$, since $m/H$ grows faster than $\log H$. The choices of labels are the only random variables in this argument.
\end{proof}

\lead{Example with four coordinates}
For $m=4$ the lower layer has $3^4=81$ vertices and the upper layer has $4\cdot3^3=108$. The $108$ retained edges include
\[
 (r,u,w,r),\quad (r,u,w,s),\quad (r,u,w,u),\quad (r,u,w,w)
\]
as one edge. Its second vertex alone belongs to the upper layer. This example illustrates the incidences. The covering estimate requires sufficiently large $m$.

\proofpart{Distinguishing an edge by its valuations}{rr-separate}
With $b_e$ fixed we must be able to change the residue on a chosen
edge $e$ while preserving it on all other edges. We first arrange
that a valuation difference takes one particular value only on $e$.
We shall then prescribe the odd part of a divisor count as a
function of this difference.

For arbitrary direction entries put
\[
 K_{e'}=\frac{M w_{j'}^2}{A_{e'}r_{j'}s_{j'}u_{j'}},
 \qquad e'\ \text{varying coordinate }j'.
\]
The difference $\nu_q(K_{e'})-\nu_q(M)$ records only those entries. It is independent of $M$.

\begin{lemma}[Separation of a prescribed edge]\label{rr:separate}
Fix an edge $e$ varying coordinate $j$, and a sufficiently large prime $q\equiv1\bmod3$. There are residue conditions on the direction parameters of Lemma~\ref{rr:signs} at $q$ such that, for every edge $e'$,
\begin{equation}\label{rrplus:sep}
 \Delta_e(e'):=\nu_q(K_{e'})-\nu_q(M)\in\mathcal I
 =\{-6m,\ldots,10m\},\qquad
 \Delta_e(e')=9m+1\ \Longleftrightarrow\ e'=e.
\end{equation}
Each vertex product has $q$-adic valuation at most $6m-1$. The values of $\Delta_e$ are independent of the particular prime used.
\end{lemma}
\begin{proof}
Impose $\nu_q(w_j)=5m$. At each coordinate $l\ne j$ prescribe valuation $1$ on the entry selected by the frozen letter of $e$ at $l$. All other entries are units. To see that these conditions are possible, set $y=1$ locally in Lemma~\ref{rr:signs}. For $r,s,u,w$ use respectively the simple roots
\[
    1,\qquad -1/2,\qquad 0,\qquad \zeta,\qquad
    \zeta^3=1,\quad \zeta\ne1\quad\text{in }\mathbb F_q .
\]
Each is a unit position for the other three entries. Lift the selected root to the required exact valuation. A vertex product can collect at most $5m+(m-1)$.

If $j'=j$, then $\Delta_e(e')=10m-a$, where $a$ is the number of matching frozen letters. Equality with $9m+1$ means $a=m-1$, hence $e'=e$. If $j'\ne j$, the variable coordinate contributes either $-1$ or $2$, and the frozen product has valuation at most $5m+m-2$. Thus
\[
              1-6m\le\Delta_e(e')\le2.
\]
Both assertions follow from the assigned valuations alone.
\end{proof}

\proofpart{Prescribing the odd part while fixing the power of two}{rr-modfour}
For a positive integer $n$ put $\operatorname{odd}(n)=n/2^{\nu_2(n)}$. The next lemma is independent of the grid. The factor indexed by $i$ will determine a residue at $z=i$ and have a fixed odd part modulo $4$ at every other $z$. We choose its exponent $R_i$ to offset the valuations contributed by those other factors at $i$, making the total valuation constant. The common parameter is $R_*$, while $R_i$ is indexed by every $i\in\mathcal I$, including zero.

\begin{lemma}[Independent odd parts modulo four]\label{rr:odd}
Let $\mathcal I$ be a finite interval of integers of cardinality $T\ge2$. Choose an integer $R_*$ large enough that
\begin{equation}\label{rr:levels}
 R_i=R_*-\sum_{\substack{a\in\mathcal I\\a\ne i}}\nu_2(i-a)
       \ \ge\ 2+\lceil\log_2 T\rceil\qquad(i\in\mathcal I).
\end{equation}
For $\xi_i\in\{1,3\}$ and $z\in\mathcal I$ put
\begin{equation}\label{rrplus:block}
 B(z)=\prod_{i\in\mathcal I}2\bigl(\xi_i2^{R_i}+z-i\bigr).
\end{equation}
Then
\[
 \nu_2(B(z))=T+R_*,
 \qquad
 \operatorname{odd}(B(z))\equiv
 \xi_z\prod_{\substack{i\in\mathcal I\\i\ne z}}
       \frac{z-i}{2^{\nu_2(z-i)}}\pmod4.
\]
In particular one can prescribe the odd part modulo $4$ independently at every $z$.
\end{lemma}
\begin{proof}
Each parenthesis in \eqref{rrplus:block} is positive. At $i=z$ it has valuation $R_z$ and odd part $\xi_z$. At $i\ne z$ put $v=\nu_2(z-i)$. Since $0<|z-i|\le T-1$, we have $R_i-v\ge2$, and
\[
  2^{-v}(\xi_i2^{R_i}+z-i)
  =\xi_i2^{R_i-v}+(z-i)/2^v
  \equiv (z-i)/2^v\pmod4.
\]
This is odd, even when $z-i$ is negative. Adding the valuations gives
$T+R_z+\sum_{i\ne z}\nu_2(z-i)=T+R_*$, and multiplication gives the claimed residue. The remaining product is an odd unit modulo $4$, so one of the two choices of $\xi_z$ gives either desired residue.
\end{proof}

\lead{A three-point example}
For $\mathcal I=\{-1,0,1\}$ and $R_*=5$, the indexed exponents are $(4,5,4)$. Changing only $\xi_0$ has the following effect.
\begin{center}\small
\begin{tabular}{@{}ccccc@{}}
\toprule
$(\xi_{-1},\xi_0,\xi_1)$ & $\nu_2(B(z))$ for all $z$ &
$\operatorname{odd}(B(-1))$ & $\operatorname{odd}(B(0))$ & $\operatorname{odd}(B(1))$\\
\midrule
$(1,1,1)$ & $8$ & $1$ & $3$ & $1$\\
$(1,3,1)$ & $8$ & $1$ & $1$ & $1$\\
\bottomrule
\end{tabular}
\end{center}
The last three columns are residues modulo $4$. At $z=1$ the factor $2(32+1)$ changes to $2(96+1)$. Their odd parts have the same residue, although their exact values differ. All exact corrections must therefore follow the residue choices.

\lead{Application to the edges}
Use $\mathcal I=\{-6m,\ldots,10m\}$, $T=16m+1$ and strengthen the lower bound in \eqref{rr:levels} to $4+\lceil\log_2(20m)\rceil$. For every retained edge $e$ take a separate block of $T$ primes $q_{e,i}$, one for each $i\in\mathcal I$. All primes are distinct, greater than $2L$, prime to $6ghk$ and congruent to $1$ modulo $3$. Denote their union by $\mathcal Q$. Use Lemma~\ref{rr:separate} for $e$ throughout its block and require
\[
 \nu_{q_{e,i}}(A)=1,\qquad
 \nu_{q_{e,i}}(M)=\xi_{e,i}2^{R_i}-i-1 .
\]
The latter exponent is at least $320m-10m-1>6m-1$. This gives strict divisibility at all vertex products and nonnegative valuations at all $K_{e'}$. Writing $z=\Delta_e(e')$, the local divisor count at this prime in $AK_{e'}^2$ is
\[
 1+\nu_{q_{e,i}}(AK_{e'}^2)
   =2+2(\xi_{e,i}2^{R_i}-i-1+z)
   =2(\xi_{e,i}2^{R_i}+z-i).
\]
The block thus contributes $B_e(\Delta_e(e'))$, with $B_e$ defined as in \eqref{rrplus:block}. By Lemmas~\ref{rr:separate} and \ref{rr:odd}, toggling $\xi_{e,9m+1}$ multiplies the odd part modulo $4$ by $3$ on $e$ alone. Every block contributes $T+R_*$ to the $2$-adic valuation on every edge.

\proofpart{Extracting the exceptional prime power}{rr-lift}
The block construction has a cost of $E(T+R_*)$ powers of $2$ in the divisor count on the left of \eqref{rrplus:sub}. We now give the local construction that will match this cost on the right.

\begin{lemma}[A prime power on the upper layer]\label{rr:extract}
Use the two layers of Lemma~\ref{rr:layers}. Fix a prime $p$ and an integer $b\ge3$, and assume $D\equiv p^b-1\bmod p^{b+1}$. There are congruences on the direction parameters and a choice of $\nu_p(M)$ such that, for any final $M$ with this valuation, a single unit class of $t$ modulo $p^{b+1}$ gives, on every retained edge,
\[
 \nu_p(K_e)=0,\quad \nu_p(Q_{e(s)}(t))=b,\quad
 \nu_p(Q_{e(r)}(t))=\nu_p(Q_{e(u)}(t))=\nu_p(Q_{e(w)}(t))=0 .
\]
\end{lemma}
\begin{proof}
Take $a_0=b+3$. In each direction impose
\[
   x_i\equiv1,\qquad y_i\equiv p^{a_0}/2\pmod{p^{a_0+b+2}},
\]
using the inverse of $2$ for odd $p$ and $2^{a_0-1}$ for $p=2$. Substituting in the direction formulas yields
\[
 r_i\equiv u_i\equiv w_i\equiv1,\qquad
 \frac{s_i}{p^{a_0}}\equiv 1+\frac{p^{a_0}}4\equiv1\pmod{p^{b+1}}.
\]
Indeed $s_i=2x_i y_i+y_i^2$ and the errors in this polynomial are divisible by $p^{a_0+b+2}$ before division. For $p=2$ the second summand after division is $2^{a_0-2}=2^{b+1}$, which explains the choice of $a_0$.

Set $\nu_p(M)=a_0j_0$. On an edge the frozen product $A_e$ has valuation $(j_0-1)a_0$ and $s_j$ has valuation $a_0$. The other three variable entries are units. Thus
\[
 \nu_p(K_e)=j_0a_0-(j_0-1)a_0-a_0=0.
\]
For a lower vertex, $\nu_p(M/v_\sigma)=a_0$, so $Q_\sigma(t)\equiv1\bmod p$. For every upper vertex, $v_\sigma/p^{a_0j_0}\equiv1\bmod p^{b+1}$. After $M$ has been finalized, require
\begin{equation}\label{rr:unit}
            (M/p^{a_0j_0})t\equiv1\pmod{p^{b+1}} .
\end{equation}
Then $(M/v_\sigma)t\equiv1\bmod p^{b+1}$ on the whole upper layer and
$Q_\sigma(t)\equiv1+D\equiv p^b\bmod p^{b+1}$. Only the retained vertices need $v_\sigma\mid M$.
\end{proof}

\lead{Example when the exceptional prime divides the shift}
Take $f(X)=2(11X+20)^2$. At $n=12100=2^2\cdot5^2\cdot11^2$ one has
\[
 11n+20=2^{11}\cdot5\cdot13,\qquad
 f(n)=2^{23}\cdot5^2\cdot13^2,\qquad
 \frac{\tau(n)}{\tau(f(n))}=\frac{27}{216}=\frac18 .
\]
Here $\nu_2(k)=2$. The additional exponent in the linear expression is $11-2=9$, so extracting $2^9$ from a vertex contributes $2^{18}$ on top of the $2^5$ already in $C=gk^2$. This example illustrates the accounting at $p$.

\proofpart{A uniform reserve for the exact corrections}{rr-prepare}
We next justify a choice that must precede the construction of the directions. The magnitude of a valuation at a reserved prime can be fixed later. Only the number of primes must be bounded in advance.

\begin{lemma}[Bounded length of the corrections]\label{rr:reserve}
Let $\mathcal F$ be a fixed nonempty finite set of positive odd rationals and $B_1\ge1$. Suppose that $Y$ is a member of $\mathcal F$ multiplied by at most $8m$ factors, each of the form $R$ or $S_q$ from Section~\ref{sec:repeated}, with arbitrary odd group sizes $q$. If $b\in\Z$ satisfies $|b|\le B_1$ and $Y\equiv3^b\bmod4$, then $Y/3^b$ is a product of at most $B_*$ factors $J_a^{\pm1}$. The number $B_*$ depends only on $\mathcal F,m,B_1$. For $E$ such expressions a common product $J_0$ can be chosen so that each $J_0Y/3^b$ uses at most $(1+E)B_*$ factors with positive exponents, counted with multiplicity.
\end{lemma}
\begin{proof}
For each $z\in\mathcal F$ choose $\delta_z=0$ or $1$ with $z\equiv3^{\delta_z}\bmod4$. By \eqref{rr:products} there is a signed expression for $z/3^{\delta_z}$. Let $B_2$ be the maximum of these finitely many lengths. In Section~\ref{sec:repeated} we proved $R=3J_2J_3$ and expressed every $S_q$ as at most nine signed factors, uniformly in $q$. Thus after removing these signed products the remaining exponent of $3$ is
\[
                  \delta_z+\#\{R\text{ factors}\}-b .
\]
It is even by the congruence, and its absolute value is at most $1+8m+B_1$. Each pair of powers costs three signed factors because $J_1J_2J_3=1/9$. We may take
\[
        B_*=B_2+72m+3\left\lceil(1+8m+B_1)/2\right\rceil .
\]
Multiply one copy of $J_a$ into $J_0$ for every negative occurrence in any of the $E$ expressions. This cancels all negative occurrences on each edge and adds at most $EB_*$ factors to its original list.
\end{proof}

\proofpart{Choosing the parameters and completing the proof}{rr-assemble}
\begin{proof}[Proof of sufficiency in Theorem~\ref{rr:more}]
Fix $\lambda$ in the claimed set. Choose $m$ a sufficiently large absolute multiple of four, so that both covering arguments and the concentration estimates apply. Take $B_1=4\mu+12H+2$ in Lemma~\ref{rr:reserve}. This bounds the labels in both the split and nonsplit situations of Section~\ref{sec:repeated}, as well as in Lemma~\ref{rr:layers}.

\lead{What must be known in advance}
The following formulas for the local contributions hold for
\emph{any} directions satisfying the congruence and squarefreeness conditions below. We first
use them to find a finite set $\mathcal F$ as in Lemma~\ref{rr:reserve}.
In case two this means allowing \emph{all} choices of the residues
$\xi_{e,i}$ in that set. This suffices to bound the number of primes
to reserve. Only after reserving them will we choose the directions,
evaluate the local contributions and make the final residue choices.

\lead{Ordinary prime factors}
In each case below the ordinary set $S$ contains all primes up to $2L$, all primes in the cutoff of Lemma~\ref{rr:signs} and all prime divisors of $ACD$, subject to the following exclusions. In case two we remove the chosen prime $p$ and the set $\mathcal Q$ of primes in the blocks. For $q\in S$ use \eqref{rr:small} with $c_q=\nu_q(A)$ and $\nu_q(M)=(m+1)k_q$. If $j_e$ counts the frozen letters $s$ of $e$, then $\nu_q(K_e)=(m-j_e)k_q$. The change relative to the contribution from $A$ alone is
\begin{equation}\label{rr:ordinary}
 W_e=\prod_{q\in S}\left(1+\frac{2(m-j_e)k_q}{c_q+1}\right)
 \equiv1\pmod4 .
\end{equation}
The choice $2^{\nu_2(c_q+1)+2}\mid k_q$ proves this term by term. The list of possible $W_e$ is finite before any directions are chosen.

For primes dividing direction entries outside $S$ and the excluded sets, use the groups and levels of Section~\ref{sec:repeated}. Let $\Pi_e^{\mathrm{grp}}$ denote the product of their relative contributions $R$ or $S_q$, omitting factors $1$. There are at most two groups for each of $4m$ slots. The common odd multiplier $G$ includes the initial levels of these groups and one factor of $3$ per newly adjoined prime of a difference of vertex squares. We omit the reserved primes and, in case two, the primes in $\{p\}\cup\mathcal Q$ from these new primes. We describe the two choices of the remaining data before carrying out the ordinary construction.

\lead{Case one. Every prime of $\mathcal P_g$ divides $h$}
Use the full grid, set $C'=C$ and take no exceptional primes. Since $\nu_2(\tau(C))=\nu_2(\tau(g))$, put
\[
 d=\nu_2(\lambda\tau(C))\ge0,\qquad
 A=k^2\ell^{\,2^d-1},\qquad Z=\frac{\tau(A)}{\lambda\tau(C)}
\]
for a new prime $\ell\nmid6ghk$. Here $\tau(A)=2^d\tau(k^2)$, so $Z$ is an odd rational, including when $d=0$. For instance, with $g=2,h=2,k=1$ and $\lambda=3/2$ we get $d=0$, $A=1$ and $Z=1/3\equiv3\bmod4$.

For this choice the local product is
\[
       \tau(AK_e^2)=\tau(A)W_eG\Pi_e^{\mathrm{grp}},\qquad Y_e=ZW_e\Pi_e^{\mathrm{grp}} .
\]
Use the finite set of possible $ZW_e$ for $\mathcal F$ in Lemma~\ref{rr:reserve}. The actual labels will be chosen only after the direction primes are known. If $Z\equiv3^\delta\bmod4$, the parity prescribed by \eqref{rr:bits} gains $\delta$ on each edge. In a paired plane the sum in each direction gains $4\delta$, which is even. Thus the lower bound $mN/32-mN/100$ on eligible edges remains valid. The same random choice within the prescribed parities supplies labels satisfying \eqref{rr:hit} and \eqref{rrplus:require}. This includes the split case $-D$ a square, with center $2\mu$ for each vertex count.

\lead{Case two. Some $p\in\mathcal P_g$ does not divide $h$}
Keep the two layers of Lemma~\ref{rr:layers}. Fix the labels from that lemma now, before any primes are chosen. Prepare the blocks following Lemma~\ref{rr:odd} and choose their primes away from $p$. Write $C_{\rm out}=C/p^{\nu_p(C)}$. Increase the global parameter $R_*$ in \eqref{rr:levels}, still before selecting the exponents of $M$, until
\begin{equation}\label{rr:balance}
 d=\nu_2(\tau(|k|))+1+E(T+R_*)-\nu_2(\lambda)
                     -\nu_2(\tau(C_{\rm out}))>0.
\end{equation}
Since $\nu_p(C)=\nu_p(g)+2\nu_p(k)$ is odd, choose an odd positive $v$ large enough that
\[
 b=\frac{2^dv-\nu_p(C)-1}{2}\ge3 .
\]
This is an integer and $\nu_2(\nu_p(C)+2b+1)=d$. Put
\[
 A=|k|\ell\prod_{q\in\mathcal Q}q,\qquad
 C'=Cp^{2b},\qquad D=\operatorname{sgn}(k)h\ell\prod_{q\in\mathcal Q}q .
\]
Choose the prime $\ell\nmid6ghk$ outside $\mathcal Q$ so that $D\equiv p^b-1\bmod p^{b+1}$. The coefficient of $\ell$ is a unit at $p$ even if $p\mid k$, and $p^b-1$ is a unit. Dirichlet's theorem applies. Each $q\in\mathcal Q$ occurs exactly once in $D$, so $-D$ is nonsquare as required for the center $\mu$ in Lemma~\ref{rr:layers}.

Use Lemma~\ref{rr:extract} at $p$ and omit $p$ and $\mathcal Q$ from $S$. To make all dependencies explicit, the local product at any retained edge $e'$ is
\begin{equation}\label{rr:ledger}
 \tau(AK_{e'}^2)=2\tau(|k|)\,W_{e'} G \Pi_{e'}^{\mathrm{grp}}
                  \prod_{e} B_e\bigl(\Delta_e(e')\bigr).
\end{equation}
Indeed $\ell$ contributes the initial factor $2$, with its subsequent change included in $W_{e'}$. The factor at $p$ is already counted in $\tau(|k|)$ because $\nu_p(K_{e'})=0$. The blocks include the entire contribution at $\mathcal Q$, including the exponent one in $A$.

By Lemma~\ref{rr:odd} the valuation of \eqref{rr:ledger} at $2$ equals
\[
 \nu_2(\tau(|k|))+1+E(T+R_*)
    =\nu_2(\lambda)+\nu_2(\tau(C_{\rm out}))+d
    =\nu_2(\lambda\tau(C')).
\]
Thus
\[
 Z_{e'}=\frac{2\tau(|k|)W_{e'}}{\lambda\tau(C')}
                   \prod_e B_e\bigl(\Delta_e(e')\bigr)
\]
is an odd rational for \emph{every} setting of the $\xi_{e,i}$. The set of these numbers as $e'$ and all settings vary is finite and known before the directions are chosen. Use it as $\mathcal F$ in Lemma~\ref{rr:reserve}. We have $Y_{e'}=Z_{e'}\Pi_{e'}^{\mathrm{grp}}$. Once the ordinary groups have been determined, start with all $\xi_{e,i}=1$. On precisely those edges $e$ with the wrong residue, change $\xi_{e,9m+1}$ to $3$. Equations~\eqref{rrplus:sep} and \eqref{rrplus:block} guarantee \eqref{rrplus:require} simultaneously. Use the final exact values of all $Y_e$ from this point on.

\par\Needspace{8\baselineskip}
\lead{Order of choices in both cases}
We spell out how to realize the data just described. First fix the finite set $\mathcal F$ for the relevant case and compute the bound of Lemma~\ref{rr:reserve}. Write $E$ for the number of edges in use, including $E=mN/4$ for the full grid. Before choosing the directions, reserve $1+(1+E)B_*$ primes per edge as in Section~\ref{sec:repeated}, all outside the specified sets and congruent to $1$ modulo $24|D|$. The extra prime permits separation even if no correction is needed.

At each reserved prime impose the direction congruences of Section~\ref{sec:repeated}, separating the entire grid up to the designated $r,s$ coincidences. Every direction has a retained edge, so for two distinct words a prime for a direction other than one in which they differ distinguishes their products. Impose the ordinary and, when present, the exceptional congruences on the direction parameters at the same time. All these prime sets are disjoint. Choose the directions successively by Lemma~\ref{rr:signs}. Require the new entries to be units at primes of earlier entries outside $S$ and the excluded sets. In case one use half the directions of each prescribed sign, as in the proof of \eqref{rr:bits}. In case two either sign is allowed. The remaining primes thus occur in disjoint slots with exponent one.

Now form the ordinary groups and adjoin the missing primes of differences. In case one choose the parity-compatible labels at this stage. In case two keep the earlier labels and make the residue choices just described. This determines the initial $M$, the exact $Y_e$ and $G$. Only the length bound $B_*$ was needed in advance. The indices $a$ of the factors $J_a$ may be arbitrarily large, since a reserved simple root can be lifted to arbitrary precision.

\par\Needspace{20\baselineskip}
\lead{Exact corrections and normalization}
Apply Lemma~\ref{rr:reserve} to the final ratios and put
\[
                       I_e=J_0Y_e/3^{b_e}.
\]
For every occurrence of $J_a$ in $I_e$ use a separate reserved prime of $e$ at which $Q_{e(r)},Q_{e(s)}$ have valuations $a,1$ and every other vertex is a unit. The lifting argument of Section~\ref{sec:repeated} applies because the two roots agree modulo the prime but separate modulo its square. Specify these classes on $Mt$ for now, avoiding all roots and zero at unused reserved primes. Future changes of $M$ are by units there.

Let $V_\sigma$ be the divisor count of the square of the fixed part at the reserved primes of vertex $\sigma$. If $J_0=a'/b'$ in lowest terms, both $a'$ and $b'$ are odd. An explicit simultaneous choice is
\[
 U=b'G\prod_\sigma V_\sigma,\qquad
 X_0=U^2J_0/G=a'b'G\left(\prod_\sigma V_\sigma\right)^2 .
\]
Both $X_0$ and every $U/V_\sigma$ are positive odd integers. As in Section~\ref{sec:repeated}, write $M_{\mathrm{in}},K_{e,\mathrm{in}}$ for the initial integers. Enlarge $M_{\mathrm{in}}$ by a fresh prime to exponent $(X_0-1)/2$, skipping this step if $X_0=1$. This multiplies each initial divisor count $\tau(AK_{e,\mathrm{in}}^2)$ by $X_0$ and leaves $G,Y_e$ unchanged in the formula for the initial count. For the final integers $M,K_e$ we obtain
\begin{equation}\label{rr:finalfixed}
 \tau(AK_e^2)=\lambda\tau(C') X_0G Y_e
             =\lambda\tau(C')U^2I_e3^{b_e}.
\end{equation}

At a separate fresh prime $1\bmod 24|D|$ for each vertex with $U/V_\sigma>1$, prescribe valuation $(U/V_\sigma-1)/2$ there as in Section~\ref{sec:repeated}. Avoid all preceding primes and differences of vertex squares. Convert the reserved classes on $Mt$ to classes on $t$ using the final $M$. At primes of $M$ require $t\equiv1$ modulo the prime, except at $p$ in case two, where we use \eqref{rr:unit}. The Chinese remainder theorem gives a progression $t=t_0+Jy$ with unit classes at every prime of $J$. Take all exponents in $J$ strictly greater than the valuations imposed on the vertex values, including precision at least $p^{b+1}$ at the exceptional prime.

Write $d_\sigma=p^b$ on the upper layer in case two, and $d_\sigma=1$ elsewhere. Define $P_\sigma$ by removing $d_\sigma$ from the part of $|Q_\sigma(t)|$ supported on the primes of $J$. Thus
\[
 |Q_\sigma(t)|=d_\sigma P_\sigma F_\sigma(y),\qquad
 \tau(P_\sigma^2)=U,\qquad
 \tau\left(\prod_{a\in\{r,s,u\}}P_{e(a)}^2\right)=U^3 I_e .
\]
For the last identity, two vertices lie together on at most one coordinate edge, so only the primes reserved for this edge give a shared correction in its triple. In case two $d_{e(s)}^2=p^{2b}$ is already in $C'$ and no $P_\sigma$ contains $p$. In both cases the $P_\sigma$ are coprime to $C'$ and to $AK_e^2$.

\lead{Checking the fixed ratio}
The fixed part of the input uses a single vertex $e(w)$, so it contributes the first factor below times $U$. On the output side the upper-layer prime power, if present, has already been included in $C'$. Thus the ratio contributed by the fixed primes is
\[
 \frac{\tau(AK_e^2)\,U}{\tau(C')\,U^3 I_e}
 =\frac{\lambda\tau(C')\,U^2I_e3^{b_e}\,U}
        {\tau(C')\,U^3 I_e}
 =\lambda 3^{b_e}.
\]
All that remains is the equation \eqref{rr:hit} in the counts of the residual factors.

\par\Needspace{29\baselineskip}
\lead{The final sieve and count}
Write $\eta=2$ if $-D$ is a square and $\eta=1$ otherwise. As in Section~\ref{sec:repeated}, each $F_\sigma$ is a single irreducible quadratic in the nonsplit case, with its sign chosen for large $y$, or a product of two coprime linear factors in the split case. In the latter case $2\in S$ and $M/v_\sigma$ is even, so the undivided linear factors are odd and differ by two. The progression modulus fixes the valuations in each. In both cases the residual factors are integral and units at all primes dividing $J$ by the choice of precision. Outside $J$ a root is simple, and a shared root at different vertices would imply equal vertex squares modulo that prime. All prime divisors of those differences have been included. The linear form $t$ has no common root with any vertex factor.

With $V$ the number of vertices in use, there are $1+\eta V\le2N+1$ residual factors including $t$. Use Lemma~\ref{concen} on $Y<y\le2Y$ with $t$ as the specified index. Write $c_0=\omega(t)$ and $c_\sigma=\omega(F_\sigma(y))$. Call a vertex bad if one of its individual factors has count outside $[\mu-H,\mu+H]$. We need the number of bad vertices relative to $V$, which may be much smaller than $N$. The individual second moment estimate \eqref{eq:singlemoment} in the proof of Lemma~\ref{concen} gives an absolute $C_1$ such that on the sifted set
\[
 \begin{aligned}
 \EE\,\#\{\text{bad vertices}\}&\le C_1\eta V m^{-1/2},\\
 \PP\bigl(\#\{\text{bad vertices}\}>V/100
       \ \text{or}\ |c_0-\mu|>H\bigr)
       &\le C_1(100\eta+1)m^{-1/2}.
 \end{aligned}
\]
For sufficiently large absolute $m$ this is less than $1/2$. For fixed data, \eqref{squaretail} removes $o(Y/(\log Y)^{1+\eta V})$ further arguments. On the remaining set all residual factors are squarefree and pairwise coprime, and every good vertex satisfies $|c_\sigma-\eta\mu|\le\eta H$.

Use the plane covering of Section~\ref{sec:repeated} in case one and Lemma~\ref{rr:layers} in case two. The edge supplied by the covering has only good vertices. Since each prime dividing $AK_e^2$ divides $M$, the progression makes $t$ coprime to $AK_e^2$. In case two the vertex $e(w)$ is on the lower layer, so $d_{e(w)}=1$. Hence \eqref{rrplus:sub} and \eqref{rr:finalfixed} give
\[
 \begin{aligned}
 \tau(n_e)&=\lambda\tau(C')U^3 I_e\,3^{b_e+c_0+c_{e(w)}},\\
 \tau(f(n_e))&=\tau(C')U^3 I_e\,3^{c_{e(r)}+c_{e(s)}+c_{e(u)}} .
 \end{aligned}
\]
The exponents agree by \eqref{rr:hit}, giving the desired ratio. All fixed factors and all permitted counts on the selected edge are bounded independently of $Y$.

Each input $n_e$ is a polynomial in $y$ of degree six with positive leading coefficient. With $Y$ a sufficiently small fixed multiple of $X^{1/6}$ every input is at most $X$ for large $X$. Each output has at most $6E$ preimages among all pairs $(e,y)$. Dividing the sifted lower bound by $6E$ proves \eqref{rr:count}, for example with $\kappa=L$. The dimension $m$ was chosen absolutely. The starting point for $Y$ and the bound on the two divisor counts may depend on $f,\lambda$.
\end{proof}

\lead{A negative shift and a split vertex}
For $f(X)=(X-1)^2$ and $\lambda=1$ the first case gives $A=C=1$ and $D=-1$. The factor $Q_\sigma(t)$ is then $1-(Mt/v_\sigma)^2$. For large $t$, its absolute value is the product of $Mt/v_\sigma-1$ and $Mt/v_\sigma+1$. These are coprime because $Mt/v_\sigma$ is even. This explains the center $2\mu$ in the covering. The small solution $n=4$ gives $\tau(4)=\tau(9)=3$, without specifying which common count recurs in the proof.

\clearpage
\subsection{Case IV. \texorpdfstring{$n^2+1$}{n squared plus one} and other irreducible quadratics without a linear term}\label{sec:even}
We give the proof for $f(n)=an^2+c$ with $a>0$, $c\ne0$ and $-ac$ nonsquare. It can be read independently of the double-root argument. To follow the proof of $\tau(n)=\tau(n^2+1)$ alone, take $a=c=\lambda=1$ throughout. The three general inputs are the covering lemma, the sieve and the concentration estimate of Appendix~\ref{sec:appendix} (Lemmas~\ref{commoncover}--\ref{concen}).

\lead{One cubic input}
Putting $T=840t$ in the first identity of Section~\ref{sec:guide} gives $n=343t(1+120^2t^2)$. The factorization
\[
 n^2+1=(1+280^2t^2)(1+168^2t^2)(1+105^2t^2)
\]
reduces the degree-six expression on the left to three quadratics. The input itself contains a fourth quadratic. The sieve can therefore handle all the variable factors on both sides. The identity alone gives no reason for their divisor counts to balance. We will use many such identities, sharing the quadratic factors among different inputs, and control the divisor counts of the analogues of $343$ up to one common multiplier.

\lead{A collection of inputs}
Take $m$ a sufficiently large even integer and use the alphabet $\A=\{r,s,u,w\}$, with vertices $\V=\A^m$. Each edge $e\in\E$ varies one letter, say at position $j$, and fixes the letters $e_i$ at $i\ne j$. Write $e(d)$ for its vertex with letter $d$ at $j$. As in Section~\ref{sec:tools}, set
\[
 N=4^m,\qquad L=10N,\qquad \mu=4\log L-\log 10,\qquad H=\lceil m^{3/4}\rceil.
\]
Put $D=ac$. The product $ac$ enters the quadratic factors, while $c$ supplies the signed coefficient in the input.

\subsubsection{A cubic identity}
For positive integers $r,s$ suppose that $u=r+s$ and $w^2=r^2+rs+s^2$ with $w$ a positive integer. For example $(r,s,u,w)=(3,5,8,7)$ works. A supply of such quadruples is
\begin{equation}\label{param}
 r=x^2-1,\quad s=2x+1,\quad u=x(x+2),\quad w=x^2+x+1\qquad (x\ge2).
\end{equation}
Take one quadruple $(r_i,s_i,u_i,w_i)$ per coordinate, using $x=x_i$ in \eqref{param}. For a letter $d$ let $d_i$ denote the corresponding entry of this quadruple. Put
\[
 v_\sigma=\prod_i(\sigma_i)_i,\quad A_e=\prod_{i\ne j}(e_i)_i,\quad
 H_e=\frac{Mw_j^2}{A_e r_j s_j u_j},\quad C_e(M)=|c|H_e.
\]
Thus $v_{e(d)}=A_e d_j$. For an integer $M$ divisible by all $v_\sigma$ put
$Q_\sigma(t)=1+D(Mt/v_\sigma)^2$. Then for any $D$ we have
\begin{equation}\label{generalcubic}
 1+D H_e^2 t^2Q_{e(w)}(t)^2
  =\prod_{d\in\{r,s,u\}}Q_{e(d)}(t).
\end{equation}
Indeed, $r^2+s^2+u^2=2w^2$ and $r^2s^2+r^2u^2+s^2u^2=w^4$. Expansion gives the identity. In particular, for $D=ac$ we get
\begin{equation}\label{ev:target}
 n_e=cH_e t Q_{e(w)}(t),\qquad
 f(n_e)=c\prod_{d\in\{r,s,u\}} Q_{e(d)}(t).
\end{equation}
Both expressions have positive leading coefficient even for $c<0$. Taking one coordinate with $(3,5,8,7)$, $M=840$ and $a=c=1$ gives the opening identity.

\par\Needspace{12\baselineskip}
\lead{The required weights}
To see what to prescribe, suppose for the moment that each $Q_\sigma(t)$ has a fixed prime power contributing $K$ divisors, and a squarefree cofactor with $c_\sigma$ prime factors. Write $c_0=\omega(t)$ and suppose $t$ is squarefree. With the coprimality conditions established below, \eqref{ev:target} gives
\[
 \frac{\tau(n_e)}{\tau(f(n_e))}
 =\frac{\tau(C_e(M))}{\tau(|c|)K^2}
 \,2^{c_0+c_{e(w)}-c_{e(r)}-c_{e(s)}-c_{e(u)}} .
\]
The $K^2$ in the denominator comes from three quadratic factors in $f(n_e)$ and one in $n_e$. Thus for a covering label $b_e$ we want
\[
 \tau(C_e(M))=\lambda\tau(|c|)K^2\,2^{b_e}.
\]
We first prescribe the relative weights $2^{b_e}$ up to a single common multiplier. Lemma~\ref{span} isolates one edge at a time, and Lemma~\ref{fixed} realizes all the weights by one choice of $M$ and the $x_i$. Finally we choose $K$ and adjust the common multiplier. This freedom allows every positive rational $\lambda$ without a parity constraint.

\subsubsection{Independent adjustments at auxiliary primes}
Changing $M$ at a prime affects every edge. Our first task is to combine changes at several primes so that their effects cancel on every edge except one. Logarithms turn these multiplicative corrections into sums, and a change of one in a valuation becomes a first difference.

For a prime $p\nmid ac$, a \emph{pattern} specifies at each coordinate either no letter or a single letter $d$ with an exponent $\alpha\in\{1,2\}$. It requires $\vp(d_i)=\alpha$ at that letter, and valuation zero at every unmarked letter. Denote the resulting array by $\alpha_{i,d}$. Put $B=\vp(M)+1$. The local contribution of $p$ to $\tau(C_e(M))$ is
\begin{equation}\label{factor}
 B+\delta_e,\qquad
 \delta_e=2\alpha_{j,w}-\alpha_{j,r}-\alpha_{j,s}-\alpha_{j,u}
                  -\sum_{i\ne j}\alpha_{i,e_i}.
\end{equation}
For the auxiliary primes $B\ge 2m+4$. Write $\ell(B)=\log B$ and let $\mathsf S$ denote the forward shift of a function of $B$. A change from $B$ to $B+1$ adds the vector
\begin{equation}\label{switch}
       \big(\Delta\ell(B+\delta_e)\big)_{e\in\E},\qquad
 (\mathsf S\ell)(B)=\ell(B+1),\quad \Delta=\mathsf S-1
\end{equation}
to the logarithms of the divisor counts. The reverse change gives its negative.

\begin{lemma}[Independent changes]\label{span}
Integer combinations of the vectors \eqref{switch} contain every vector $(\log q_e)_{e\in\E}$ with $q_e\in\Q_{>0}$.
\end{lemma}
\begin{proof}
Fix a target edge with variable coordinate $j$. For a given coordinate, marking one letter produces a shift of the argument of the local function $\ell$ in \eqref{switch}. These shifts commute across different coordinates because the contributions to $\delta_e$ add. Taking differences or sums of marking choices amounts to taking the same integer combinations of the corresponding shift operators, evaluated on each edge.

\lead{Selecting the variable coordinate}
At coordinate $j$, add the four choices of one letter with exponent $\alpha$, subtract three copies of the unmarked choice and subtract one unmarked choice with $B$ replaced by $B-\alpha$. On an edge where $j$ is fixed, the four choices give $3+\mathsf S^{-\alpha}$, so this combination vanishes. On edges with variable coordinate $j$ the four shifts instead sum to $\mathsf S^{2\alpha}+3\mathsf S^{-\alpha}$. After the two subtractions the operator is
\[
 R_\alpha=\mathsf S^{2\alpha}+2\mathsf S^{-\alpha}-3.
\]
A direct multiplication gives
\begin{equation}\label{operator}
 \mathsf S R_2-(\mathsf S^3+2\mathsf S+1)R_1=(\mathsf S-1)^3.
\end{equation}
Shifts of $B$ in this formula are allowed by starting sufficiently far above $2m+4$.

\par\Needspace{10\baselineskip}
\lead{Selecting the fixed letters}
For example, take $m=2$ and target the edge $(*,s)$, where the star varies. After \eqref{operator} with $j=1$, the four edges $(d,*)$ have disappeared. On the four remaining edges, marking $s$ in the second position to exponent one gives the following shifts in \eqref{factor}.
\[
\begin{array}{c|rrrr}
 e & (*,r)&(*,s)&(*,u)&(*,w)\\ \hline
 \text{change in }\delta_e&0&-1&0&0
\end{array}
\]
Subtracting the unmarked choice now kills the three unwanted entries and acts by $\mathsf S^{-1}-1$ on $(*,s)$. The full operator on the target is $(\mathsf S^{-1}-1)\Delta^3\Delta\ell(B)=-\Delta^5\ell(B-1)$.

In general, at each coordinate $i\ne j$ mark the desired fixed letter with exponent one and subtract the unmarked choice. On surviving edges this acts by $\mathsf S^{-1}-1$ if the letter agrees, and by zero otherwise. Expanding the product of these choices isolates the target edge. Its sole nonzero entry is
\[
 (\mathsf S^{-1}-1)^{m-1}\Delta^3\Delta\ell(B)
    =(-1)^{m-1}\Delta^{m+3}\ell(B-m+1).
\]
Thus for every sufficiently large integer $n$ we can achieve the vector
\[
                  \Delta^{m+3}\ell(n)\,\mathbf e_{\rm target},
\]
where $\mathbf e_{\rm target}$ is the unit vector of the chosen edge. This step uses only integer coefficients, including the translations of $B$.

\lead{Integer interpolation}
It remains to recover an arbitrary logarithm of a rational number using only these high differences at large arguments. Put $h=m+3$. For $P,Q\in\N$ choose a sufficiently large integer $b$ and consider
\[
       \mathcal D(Z)=(1-Z^{bQ})^h-(1-Z^{bP})^h.
\]
It is divisible by $(Z-1)^h$ in $\Z[Z]$. Both $\mathcal D$ and the quotient have no terms of degree below $b\min(P,Q)$, since the two constant coefficients cancel and $Z-1$ is a unit at zero. If $\mathcal D(Z)=\sum_j d_jZ^j$, then
\begin{align*}
 \sum_{j\ge1}d_j\log j
  &=\sum_{i=1}^{h}(-1)^i\binom hi\big(\log(ibQ)-\log(ibP)\big)\\
  &=\log(P/Q).
\end{align*}
Indeed, writing $\mathcal D(Z)=(Z-1)^h\sum_j a_j Z^j$ gives $\sum_j d_j \ell(j)=\sum_j a_j\Delta^h\ell(j)$. All indices on the right are sufficiently large, and all the $a_j$ are integers. This proves the lemma one edge at a time.
\end{proof}

\lead{Implementing signed combinations}
A collection of primes realizes one signed occurrence of \eqref{switch} as follows. Take one prime for every pattern with the same number of exponents one and the same number of exponents two as the given pattern, including all choices of coordinates and letters. Initially use the same $B$ at every prime in this collection. The product in \eqref{factor} over the collection is a positive integer independent of the edge. Indeed, the distribution of the exponents over coordinates is invariant under permutations. Conditional on the exponents, all four letters are equally represented wherever a letter is marked. The variable coordinate therefore has the same distribution of contributions for every edge, and the fixed letters have the same distribution of matches.

For a positive occurrence start the whole collection at $B$ and raise the designated prime to level $B+1$. For a negative occurrence start the whole collection at $B+1$ and lower that prime to level $B$. In either case one may leave the entire collection unchanged. Distinct occurrences use disjoint collections of primes. This represents any prescribed finite list of alternative corrections, all with a common initial product. After the arithmetic data are known we apply just the corrections for the chosen alternative.

\lead{Realizing the patterns}
Use distinct primes $p\equiv1\pmod3$, with $p>\max(2L,11)$ and $p\nmid ac$. In \eqref{param} the roots $1,-1,-1/2,0,-2$ of $rsu$ are simple and distinct modulo $p$. The two roots of $w$ are the nontrivial cube roots of unity. They are simple and disjoint from the other five, as is seen by substitution. For a chosen letter we can lift a simple root to valuation exactly one or two, using a residue class modulo $p^3$. For an unmarked coordinate we avoid all seven roots. The Chinese remainder theorem imposes these choices independently on every $x_i$. There are infinitely many usable primes by the prime number theorem in arithmetic progressions, or by the elementary argument using $z^2+z+1$ at multiples of any finite list of primes and of $3$.

\subsubsection{Choosing the fixed factors}
Prescribing congruences for the $x_i$ may introduce additional prime divisors into the four entries of each quadruple. Their identities are unknown when we reserve the auxiliary primes. The sieve will bound their total multiplicity independently of the reserve. This gives a finite list of possible contributions, so we can prepare one correction for each possibility.
\begin{lemma}\label{fixed}
For any $q_e\in\Q_{>0}$ there are instances of \eqref{param} and integers $M,G>0$ such that the $v_\sigma$ are pairwise distinct, the $H_e$ are integers, and
\begin{equation}\label{fixedformula}
               \tau(C_e(M))=G q_e\qquad(e\in\E).
\end{equation}
Every prime of a vertex divides $M$, with $\vp(M)>\max_\sigma\vp(v_\sigma)$ for every $p\mid M$. Also $M$ is divisible by all primes up to $2L$, all primes dividing $ac$, and all prime divisors of $v_\sigma^2-v_{\sigma'}^2$ for $\sigma\ne\sigma'$.
\end{lemma}
\begin{proof}
Put $S_0=\{p:p\le2L\text{ or }p\mid ac\}$. For any $p\in S_0$ prescribe $x_i\equiv2\pmod{p^4}$ throughout. All valuations are then those of $(3,5,8,7)$. At such primes set $\vp(M)=1+\sum_{i,d}\vp(d_i)$. These primes contribute a known positive integer vector to the divisor counts. Here \eqref{factor} holds with $B=1+\vp(M)+\vp(|c|)$ for the actual valuation array.

Consider any finite list of auxiliary patterns from the preceding construction with assigned primes, and impose their congruences as well. There is a common modulus $J$ with exactly these auxiliary primes and the primes of $S_0$ and a parametrization $x_i=J y+t_i$ for all $i$. The degree-$7m$ polynomial
\[
                 \prod_i r_i s_i u_i w_i
\]
has leading coefficient $2^mJ^{7m}$. For $p\nmid J$ forbid its roots, at most $7m\le L$ of them, and forbid nothing at $p\mid J$. Lemma~\ref{sieve} gives arbitrarily large $Y$ with a choice of $y\in(Y,2Y]$ for which every prime outside $J$ in this product exceeds $Y^{1/L^4}$. For $Y$ sufficiently large the product is at most $Y^{7m+1}$. Hence the total multiplicity of such primes is at most
\[
                       U=(7m+1)L^4.
\]
This bound is independent of the number, size and patterns of the auxiliary primes.

At every such additional prime set $\vp(M)=1+\sum_{i,d}\vp(d_i)$. Their contributions, together with those for $p\in S_0$, form a vector $W=(W_e)$ from a finite list known in advance. To obtain a list, enumerate all lists of nonzero arrays of $4m$ nonnegative integers with combined sum at most $U$, and use \eqref{factor} with these valuations. That formula is valid also for general valuation arrays.

Before choosing the $x_i$, prepare the collections from the preceding construction for each possible correction $(q_e/W_e)_e$. Include a further unchanged collection of all patterns with just one letter marked to exponent one. The latter distinguishes any two vertices differing at a coordinate, by a prime dividing just one of the two products. Choose the $x_i$ by the sieve above and activate the corrections for the actual $W$ only. If $G_0$ is the common product of all initial collection factors, the resulting divisor count at edge $e$ is $G_0 W_e(q_e/W_e)=G_0q_e$. The chosen exponents $\vp(M)$ exceed the sum of the slot valuations at each prime, ensuring integrality and the strict inequalities. Finally include any missing prime of a difference of squares in $M$ to exponent one. It occurs in no slot, so it doubles the common factor for each such prime. Calling the final common factor $G$ proves \eqref{fixedformula}.
\end{proof}

\subsubsection{Normalization and counting}
We now make the choices anticipated after \eqref{ev:target}. We choose the labels before specifying the coefficients. The single extra integer in the covering lemma accounts for the factor $t$ shared by every input.
Lemma~\ref{commoncover} gives labels $b_e$ in $[\mu-5H,\mu+5H]$ such that if $c_0$ and at least $7N/8$ vertex counts $c_\sigma$ are integers in $[\mu-H,\mu+H]$, some fully assigned edge has
\begin{equation}\label{ev:hit}
 b_e+c_0+c_{e(w)}=c_{e(r)}+c_{e(s)}+c_{e(u)}.
\end{equation}
Indeed at least $mN/4-mN/8$ edges remain, and the required label is in the stated range on each.

Write $\lambda=P/Q$ with $P,Q$ positive integers. Apply Lemma~\ref{fixed} with $q_e=2^{b_e}$. We may take $G\ge2$ by adjoining a fresh prime to exponent one in $M$ if necessary. Multiply $M$ by a further fresh prime to exponent $GPQ\tau(|c|)-1$, retaining the notation $M$. With $K=GQ$ this gives
\[
 \tau(C_e(M))=G^2PQ\tau(|c|)\,2^{b_e}=\lambda\tau(|c|)K^2 2^{b_e}.
\]
For each vertex take a distinct prime $p_\sigma\equiv1\pmod{8|D|}$ outside $M$ by Dirichlet's theorem, and impose
\[
                  \nu_{p_\sigma}(Q_\sigma(t))=K-1 .
\]
Quadratic reciprocity makes $-D$ a nonzero square at that prime, so a simple root can be lifted to the prescribed valuation modulo $p_\sigma^K$. This forces $t$ to be a unit there. No other quadratic vanishes there, since otherwise $v_\sigma^2\equiv v_{\sigma'}^2\pmod{p_\sigma}$, contrary to Lemma~\ref{fixed}. Require also $t\equiv1\pmod{\operatorname{rad}(M)}$, where $\operatorname{rad}(M)$ is the product of the distinct primes of $M$.

\par\Needspace{20\baselineskip}
\subsubsection{The final sieve and the successful edge}
Write $t=t_0+Jy$ with $J=\operatorname{rad}(M)\prod_\sigma p_\sigma^K$. The integral polynomials
\[
       F_0(y)=t,\qquad F_\sigma(y)=Q_\sigma(t)/p_\sigma^{K-1}
\]
are units at the primes of $J$ because $p\mid M/v_\sigma$ at each $p\mid M$ and the prescribed valuations are exact. All are irreducible over $\Q$ by the assumption on $-D$. Outside $J$ their roots are simple and disjoint by the same difference-of-squares test and $Q_\sigma(0)=1$.

By Lemma~\ref{concen} with the specified index $0$, there are $\gg_{f,\lambda}Y/(\log Y)^{N+1}$ parameters giving pairwise coprime squarefree absolute values for which $c_0=\omega(t)$ and the good values $c_\sigma=\omega(|F_\sigma(y)|)$ satisfy the covering hypotheses. For the successful edge \eqref{ev:target} gives
\begin{align*}
 \tau(n_e)&=\lambda\tau(|c|)K^3\,2^{b_e+c_0+c_{e(w)}},\\
 \tau(f(n_e))&=\tau(|c|)K^3\,2^{c_{e(r)}+c_{e(s)}+c_{e(u)}}.
\end{align*}
For large $y$, the sign of each $Q_\sigma(t)$ is the sign of $c$, and $n_e=C_e(M)t|Q_{e(w)}(t)|$. All primes of $C_e(M)$ and $c$ divide $M$, so the displayed factors are obtained by multiplicativity. Equation~\eqref{ev:hit} gives the desired ratio, and both counts are bounded. Each $n_e$ is cubic in $y$ and is $\ll_{f,\lambda}Y^3$. Taking $Y$ a sufficiently small fixed multiple of $X^{1/3}$ and dividing the count by at most $3|\E|$ proves the claimed bound.

\par\Needspace{7\baselineskip}
\lead{The conclusion for \(\boldsymbol{n^2+1}\)}
In particular, for $a=c=\lambda=1$ this gives
\[
 \#\{1\le n\le X:\tau(n)=\tau(n^2+1)\le B\}
 \gg \frac{X^{1/3}}{(\log X)^{N+1}}
\]
for some fixed $B$. At least one common value therefore occurs infinitely often. To see the cancellation explicitly, the powers of $K$ on the input side come from the prescribed $K^2$ in $\tau(C_e(M))$ and the single quadratic at $e(w)$. On the output side they come from the three quadratics at $e(r),e(s),e(u)$. Both sides thus have the factor $K^3$. Precisely the powers of $2$ left over are balanced by \eqref{ev:hit}.

\lead{Completion of Theorems~\ref{main} and \ref{quantitative}}
The bounds in cases II--IV give \eqref{mainlower} with $\kappa$ equal to the largest of the three absolute logarithmic exponents. The ratio $\lambda=1$ is allowed in all three cases. The finitely many possible common counts up to $B$ therefore include one that recurs infinitely often. This proves Theorem~\ref{quantitative} and hence Theorem~\ref{main}. In particular, for any $a>0$ and $c\ne0$, the polynomial $aX^2+c$ is covered by case II if $-ac$ is a square and by case IV otherwise. Examples in case IV include
\[
 X^2+1,\quad X^2+2,\quad X^2+3,\quad X^2-2,\quad
 2X^2+1,\quad 3X^2+5,\quad 2026X^2+2027.
\]
For $X^2+1$ the common counts in the proof have the form $K^3 2^j$ with $3(\mu-H)\le j\le3(\mu+H)$. A prescribed positive integer can be made to divide $K$ by multiplying the initial $M$ by a fresh prime to the appropriate exponent before the final normalization. This divisibility statement gives no minimality information about the recurring value.

\clearpage
\running{Dilated quadratics}
\section{Infinite families in the irreducible mixed case}\label{sec:scales}
A rational substitution will express the input as a product of two linear factors and the output as a product of two quadratic factors, up to constants. Its denominator depends on the direction of the edge. In Theorem~\ref{thm:scaled} we can choose a common multiple of all these denominators as the scale. This makes every edge available to the covering. For $a=b=c=1$ the same construction gives Theorem~\ref{thm:special}. We also show that the admissible scales for the third cyclotomic polynomial occupy a positive proportion of each residue class. Section~\ref{sec:smallfour} gives an independent proof of Proposition~\ref{prop:four}.

\subsection{Which scales the construction supplies}
Assume the hypotheses of Theorem~\ref{thm:scaled}. We keep $a,b,c,r,S_*$ fixed as in that theorem. For $A=aB$ we write
\[
 F_A(X)=aX^2+bAX+cA^2,\qquad \Delta=b^2-4ac.
\]
The discriminant $A^2\Delta$ remains nonsquare. Each squarefree multiple $B$ of $B_0$ in the theorem satisfies the valuation conditions. In particular $A=a\Pi_k$ works for every sufficiently large $k$. For fixed admissible $A$ and fixed $\lambda$, the inputs counted in \eqref{eq:main} give only finitely many pairs $(\tau(n),\tau(F_A(n)))$. At least one pair therefore recurs.
\lead{Progressions of coefficients}
For the triple $a=b=c=1$ we will obtain $B_0$ coprime to all of $S_*$. For any modulus $h\ge1$, include its prime divisors in $S_*$. For this triple, in every residue class $B\equiv b_0\pmod h$ the conditions $B\equiv0\pmod{B_0}$ and $B\equiv1\pmod{\prod_{p\in\mathcal P}p}$ then specify a nonempty arithmetic progression, by the Chinese remainder theorem. Thus each class contains a positive proportion of admissible $A=B$. We will also arrange that every prime of $B_0$ is $1\bmod 3$. This proves the assertion about $\Pi_k^+$ as well as the one about $\Pi_k$ in Theorem~\ref{thm:special}.

\lead{Example}
For $f(X)=2X^2+3X+3$ the discriminant is $-15$. Setting $A=2\Pi_k$ produces the family
\[
         2X^2+6\Pi_k X+12\Pi_k^2 .
\]
For each sufficiently large fixed $k$ every positive rational ratio recurs. The proof does not specialize to the original polynomial by taking $A=1$.

\subsection{A factorization with four shifts}\label{sec:identity}
Keep $f$ for the original integral quadratic. Its monic normalization $f_0$ satisfies
\[
 \beta=b/a,\qquad \gamma=c/a,\qquad
 f_0(x)=f(x)/a=x^2+\beta x+\gamma,\qquad F_A(Ax)=aA^2 f_0(x).
\]
For $u\in\Q^\times$ put $v=\gamma/u$ and $k=u+v-\beta$. Then $k\ne0$ by irreducibility. Direct expansion gives
\begin{equation}\label{eq:identity}
 g=x+\frac{f_0(x)}{k}=\frac{(x+u)(x+v)}{k},
 \qquad f_0(g)=\frac{f_0(x)f_0(x+k)}{k^2}.
\end{equation}
Indeed $f_0(x+k)=f_0(x)+k(2x+\beta)+k^2$. A related norm identity is used by Ter\"av\"ainen \cite[\S8, (8.3)]{Ter} to study signs of the Liouville function. We will use many translates of \eqref{eq:identity} at once. For $f_0(x)=x^2+x+1$, the choice $u=2$ gives
\[
  g=\frac{(x+2)(2x+1)}3,\qquad
  g^2+g+1=\frac49 (x^2+x+1)
               \left((x+3/2)^2+(x+3/2)+1\right).
\]
For example, take $a=b=c=1$. At $x=2$ this gives $g=20/3$. Taking $A=3$ makes $n=Ag=20$ integral and gives $F_3(20)=469=7\cdot67$. The same $A$ works for integrality at every integral $x$ in this example. In Section~\ref{sec:whole}, with $A=1$ prescribed, we shall have to ask which edges give integers at the same translate. Here we choose $A$ only after constructing all the shifts, then hold it fixed as $n$ varies.

\lead{From the factorization to the desired ratio}
For each shift $\sigma$ we shall have a linear polynomial $L_\sigma$ and a quadratic polynomial $Q_\sigma$. Write $\ell_\sigma$ and $h_\sigma$ for the numbers of distinct prime factors left in their respective values after the fixed prime powers are removed. On an edge $e$, the numerator uses the shifts $u,v$ and the denominator uses $0,k$. When the remaining factors are squarefree and pairwise coprime, their contribution to the ratio is
\[
                  2^{\ell_{e(u)}+\ell_{e(v)}-h_{e(0)}-h_{e(k)}} .
\]
Thus a fixed contribution $\lambda 2^{b_e}$ reduces the problem to one linear equation in the four counts. We choose the labels $b_e$ first. To realize them we shall allow a prime to divide two linear factors together. The extra multiplier from their common prime can be confined to one edge. The remaining multipliers will be absorbed by weights on individual vertices.

Take $m$ a sufficiently large even absolute integer. As in Section~\ref{sec:tools}, put
\[
 N=4^m,\qquad L=10N,\qquad \mu=4\log L-\log 10,\qquad H=\lceil m^{3/4}\rceil .
\]
\subsection{The grid and the integer inputs}\label{sec:grid}
\subsubsection{A covering by edge labels}
The $N$ words $\sigma$ of length $m$ on the alphabet $\{0,k,u,v\}$ form a set $\V$. An edge $e$ of direction $i$ fixes every letter except the $i$-th. Write $e(d)$ for the vertex with letter $d$ there. The set $\E$ of edges has size $mN/4$. Each vertex lies on $m$ edges.
\begin{lemma}\label{lem:cover}
There are integers $b_e$ with $|b_e|\le4H$ such that the following holds. Give all but at most $N/100$ vertices pairs of integers $(\ell_\sigma,h_\sigma)$ in $[\mu-H,\mu+H]^2$. Some fully assigned edge satisfies
\begin{equation}\label{eq:hit}
 b_e+\ell_{e(u)}+\ell_{e(v)}=h_{e(0)}+h_{e(k)}.
\end{equation}
\end{lemma}
\begin{proof}
Choose the labels independently and uniformly from $[-4H,4H]\cap\Z$. For each assignment at least $mN/4-mN/100$ edges are fully assigned. Each has exactly one successful label in the range. The probability that any assignment is missed is at most
\[
 ((2H+2)^2+1)^N\exp\left(-\frac{mN}{5(8H+1)}\right)<1
\]
for sufficiently large $m$, since $m/H$ grows faster than $\log H$. This proof does not assume independence of arithmetic quantities at the vertices.
\end{proof}
Relative to Lemma~\ref{commoncover}, the only change in this argument is that an assigned vertex has $O(H^2)$ possible values for the pair of counts. Fix $m$ large enough for this covering and Lemma~\ref{concen}, and fix the labels. All choices so far are absolute.

\subsubsection{Integer polynomials at each vertex}
To clear the denominators in \eqref{eq:identity}, we first put all the shifts on a lattice $M^{-1}\Z$. Writing $k_i=K_i/M$ and taking $x$ on the same lattice makes $g$ a quotient with denominator dividing $M K_i$. The following choice of shifts will let us control the prime factors of these denominators.
We will take distinct large primes $P_1,\ldots,P_m$ and a positive integer $q$. Put
\[
 R=\prod_j P_j,\quad M=a qR,\quad R_i=qR/P_i,\quad
 u_i=R_i/P_i,\quad v_i=\gamma/u_i,\quad k_i=u_i+v_i-\beta .
\]
The four letters in position $i$ have values $0,k_i,u_i,v_i$. After multiplication by $M$ these are the integers
\begin{equation}\label{eq:letters}
 0,\quad K_i=aR_i^2-bR_iP_i+cP_i^2,\quad aR_i^2,\quad cP_i^2.
\end{equation}
In particular $K_i=M k_i$. We will take $q$ sufficiently large to make all $K_i$ positive. Let $V_\sigma$ be the sum of the selected entries in \eqref{eq:letters}, and put
\[
 L_\sigma(T)=T+V_\sigma,\qquad
 Q_\sigma(T)=L_\sigma(T)^2+\beta M L_\sigma(T)+\gamma M^2.
\]
They are integral, and $Q_\sigma$ has nonsquare discriminant $(qR)^2\Delta$. We will ensure that the $V_\sigma$ are distinct. The $2N$ polynomials will then be pairwise coprime over $\Q$, by irreducibility and comparison of the linear coefficients of the monic quadratics.

If $M K_i\mid A$ for every $i$, put $C_i=A/(M K_i)$. On an edge in direction $i$ take $x=L_{e(0)}(T)/M$ in \eqref{eq:identity}. Then $x+u_i=L_{e(u)}/M$, $x+v_i=L_{e(v)}/M$ and $x+k_i=L_{e(k)}/M$. Also $Q_\sigma=M^2f_0(L_\sigma/M)$. Taking $n_e=Ag$ and using $F_A(Ag)=aA^2f_0(g)$ gives
\begin{equation}\label{eq:edge}
 \boxed{\quad n_e=C_i L_{e(u)} L_{e(v)},\qquad
        F_A(n_e)=a C_i^2 Q_{e(0)}Q_{e(k)}.\quad}
\end{equation}
All four values here are evaluated at the same $T$. Notice that the coefficients outside the polynomials depend only on the direction.

\subsection{Local changes and the number of primes required}\label{sec:correction}

The scale determines $C_i$ in \eqref{eq:edge}, yet the shifts that determine the allowed scales must already satisfy congruences at the primes used for the corrections. We separate the \emph{number} of primes needed from the \emph{valuations} to impose there.
\begin{enumerate}
\item In this section we bound the number of primes in terms of the grid, the fixed coefficients, $S_*$ and $r$. We treat the $C_i$ as unknown positive integers.
\item Section~\ref{sec:construction} chooses these primes, forming $\mathcal P$, and constructs the shifts. Equation~\eqref{eq:base} then determines $B_0$.
\item In Section~\ref{sec:finish} we can take any allowed $A=aB$ and any $\lambda$. The $C_i$ are now known, so we can specify the valuations and the vertex weights.
\end{enumerate}

\subsubsection{Sharing a prime between two linear factors}
We reserve primes for each direction. A prime $p$ reserved for $i$ will not divide $a M\prod_j K_j$. For each edge $e$ of direction $i$ we will be able to make $L_{e(u)}$ and $L_{e(v)}$ vanish at a common residue of $T$ modulo $p$, with the following properties.
\begin{enumerate}
\item The difference of the two linear polynomials has valuation exactly one.
\item No other polynomial among the $2N$ vanishes at this residue.
\end{enumerate}
Section~\ref{sec:construction} proves that these requirements can be met for every possible choice of $e$ in the direction. A given prime will be used on only one edge, or left unused.

Put $d=\nu_p(A)$, so that $\nu_p(C_i)=d$ in all directions. Choose
\[
       \nu_p(L_{e(u)})=j,\qquad \nu_p(L_{e(v)})=1\qquad(j\ge1).
\]
For $j>1$ this follows by lifting the first linear root to valuation exactly $j$. For $j=1$ avoid at most two lifts modulo $p^2$. For an unused prime avoid all roots. The baseline contribution to $\tau(n_{e'})/\tau(F_A(n_{e'}))$ on every edge $e'$ is $(d+1)/(2d+1)$ if all polynomials are units. A single linear valuation $x$ contributes a multiplier $(d+1+x)/(d+1)$ relative to that baseline wherever this linear polynomial is used. On the chosen edge the exponent of $p$ in the input rises from $d$ to $d+j+1$. Dividing the actual multiplier $(d+j+2)/(d+1)$ by the two individual multipliers gives the correction
\begin{equation}\label{eq:J}
 J_{d,j}=\frac{(d+1)(d+j+2)}{(d+2)(d+j+1)} .
\end{equation}
No other edge contains both vertices. Thus, apart from factors attached to individual vertices and a common baseline, the change affects just the chosen edge. For example, if $d=0$ and $j=1$, the two individual multipliers predict $2\cdot2=4$, whereas $\tau(p^2)=3$. Thus the edge receives $J_{0,1}=3/4$. Using a second prime with $d=0$, $j=2$ gives $J_{0,1}J_{0,2}=(3/4)(2/3)=1/2$.

\begin{lemma}\label{lem:group}
For fixed $d\ge0$, every positive rational is a product of factors $J_{d,j}^{\pm1}$ with $j\ge1$. Each $(x+1)/x$ for an arbitrary integer $x\ge1$ requires at most $4(d+2)$ such factors.
\end{lemma}
\begin{proof}
Let $\rho=(d+1)/(d+2)$ and $W(t)=\rho(t+1)/t$ for $t\ge d+2$. Then $W(t)=J_{d,t-d-1}$. For even $t\ge2(d+2)$,
\[
               W(t)W(t+1)/W(t/2)=\rho.
\]
Thus $(s+1)/s$ uses at most four factors when $s\ge d+2$. For general $x$ multiply these consecutive quotients from $s=(d+2)x$ to $(d+2)(x+1)-1$. Every rational is a product of consecutive quotients and their inverses.
\end{proof}

\subsubsection{The primes handled before making the grid}
Let $S$ be the union of $S_*$, the primes up to $2L$ and the prime divisors of $ac\Delta$. Enlarging $S$ by any fixed finite set is harmless. We first describe congruences at $S$. Write $W_0(X)=aX^2-bX+c$. Choose a positive integer $\eta$ satisfying, at every $p\in S$,
\begin{equation}\label{eq:smallchoice}
  \nu_p(\eta W_0(\eta))\le1,\qquad
  \nu_p(\eta W_0(\eta))=0\ \text{ if }p>3.
\end{equation}
For primitive $(a,b,c)$ the polynomial is nonzero modulo each prime. Where possible, choose a unit that is not a root. If all units are roots then $p=2$ or $3$. When $p\nmid c$ choose $\nu_p(\eta)=1$. Otherwise $W_0(X)\equiv X(aX-b)\bmod p$, so all units can be roots only at $p=2$ with $a,b$ odd. Lift the simple root $1$ to give valuation exactly one. The Chinese remainder theorem combines the choices. For $a=b=c=1$ take $\eta=1$.

We require $P_i$ to be sufficiently close to $1$ and $q$ sufficiently close to $\eta$ at all $p\in S$. Here $q$ will be a prime times a fixed divisor of $6$. Require also $T$ sufficiently close to one fixed large positive integer $T_*$. To specify the precision, temporarily substitute $P_i=1,q=\eta$ in the integer formulas. Then $M=a\eta$ and $K_i=W_0(\eta)\ne0$. Take $T_*$ so large that all model values of $L_\sigma,Q_\sigma$ are positive. At each prime take the congruences to precision higher than the valuations of all these values and of $a\eta W_0(\eta)$. Thus the valuations in question are fixed. Put
\[
 \ell_{p,e}=\nu_p(L_{e(u)})+\nu_p(L_{e(v)}),\qquad
 h_{p,e}=\nu_p(Q_{e(0)})+\nu_p(Q_{e(k)})\quad(p\in S).
\]
These sums are valuations at fixed primes, distinct from the residual counts $\ell_\sigma,h_\sigma$. All the sums are known before the reserved primes are chosen. Once the $C_i$ are integral, set $x_{p,i}=\nu_p(C_i)$ and $y_{p,i}=\nu_p(a)+2x_{p,i}$. The extra factor from $S$ after removing the contribution of $C_i$ and $a C_i^2$ is
\begin{equation}\label{eq:small}
 D_e=\prod_{p\in S}
 \frac{x_{p,i}+1+\ell_{p,e}}{x_{p,i}+1}
 \frac{y_{p,i}+1}{y_{p,i}+1+h_{p,e}} .
\end{equation}
We do not separate the vertex contributions at these primes. In particular $D_e$ will depend on $A$. What is fixed already is the distance between the numerator and denominator of each displayed fraction before reduction.

\subsubsection{A uniform reserve and signed products}
For direction $i$ let $\E_i$ be its $N/4$ edges. Set
\[
 H_0=\max_e\left(|b_e|+\sum_{p\in S}(\ell_{p,e}+h_{p,e})\right),\qquad
 U=4(r+2)(1+H_0).
\]
For any $0\le d\le r$, every $2^{b_e}/D_e$ can be expressed as a signed product of at most $U$ factors $J_{d,j}$. Indeed each ratio in \eqref{eq:small} telescopes into at most $\ell_{p,e}+h_{p,e}$ adjacent quotients or inverses. Lemma~\ref{lem:group} gives the bound independently of $x_{p,i}$ and $y_{p,i}$.

The signed products present a second difficulty. Each prime supplies $J_{d,j}$ directly, but an inverse need not be available. Multiplying every target in direction $i$ by the same product will clear all the inverses. Section~\ref{sec:finish} removes this common factor. For example, targets $J_{d,1}^{-1}$ and $J_{d,2}$ become $1$ and $J_{d,1}J_{d,2}$ after multiplication by $J_{d,1}$.

Reserve $(r+1)U|\E_i|(1+|\E_i|)$ distinct primes for direction $i$, with different directions using disjoint sets. After $A$ has been fixed, at least $U|\E_i|(1+|\E_i|)$ of them have the same valuation $d_i\in[0,r]$ in $A$, by the condition in Theorem~\ref{thm:scaled} and the exclusion of divisors of $a$. Use only this group. Express the desired ratios on this direction as just described. Let $Z_i$ be the product of one copy of $J_{d_i,j}$ for each occurrence of its inverse in any of these expressions, counting multiplicities. Then each
\begin{equation}\label{eq:edgeadjust}
                   I_e= Z_i 2^{b_e}/D_e\qquad(e\in\E_i)
\end{equation}
is a product without inverses of at most $U(1+|\E_i|)$ factors. Assign one distinct reserved prime of the chosen valuation for each occurrence, using \eqref{eq:J}. The reserve suffices. The extra multiplier $Z_i$ is common to the direction and will be removed later. Only the required number of primes was fixed in advance. The exponents $j$ can be chosen after $A$ is known.

\subsection{Constructing the primes and the scale}\label{sec:construction}
\subsubsection{Separating the vertices at a reserved prime}
For each direction choose the stated number of distinct primes $p$ outside $S$, large enough in terms of the grid, for which $\gamma$ is a nonzero square modulo $p$. Such primes exist by Dirichlet's theorem and quadratic reciprocity, for instance among primes $1\bmod 8|ac|$. If $a=b=c=1$, we instead choose all of them $2\bmod3$, since $\gamma=1$. Let $\mathcal P$ be the union of these sets. We now give simultaneous congruences on $P_1,\ldots,P_m,q$ at each such prime.

Fix $p$ reserved for $i$. Choose $\xi$ with $\xi^2=\gamma$ and $\xi\ne\beta$ in $\mathbb F_p$, which is possible because the two roots are nonzero and distinct. Set $u_i=\xi$ locally, so $v_i=\xi$ and $k_i=2\xi-\beta\ne0$ because $\Delta\not\equiv0\pmod p$. Use $P_i\equiv1$ locally. At a zero of $L_{e(u)}$, the normalized values $L_\sigma/M$ on the target edge in the order $0,k,u,v$ are
\[
                -\xi,\quad \xi-\beta,\quad 0,\quad0 .
\]
The first two are nonzero, and $f_0$ on them has value $\xi(2\xi-\beta)\ne0$. At the last two it has value $\gamma\ne0$. This checks exactly the desired vanishing on the target edge. In the special case $\beta=\gamma=1$ we take $\xi=-1$, avoiding the extra linear zero that $\xi=1$ would create.

We can choose nonzero residues of the other $P_j$ so that $u_j=\xi/P_j^2$ for $j\ne i$ gives $k_j\ne0$ and the same test excludes every vertex outside the target edge, simultaneously for every edge of direction $i$. In detail, let $z_\sigma=V_\sigma/M$ be the sum of unscaled letters. For each pair $(e,\sigma)$ with $\sigma\notin e$, forbid
\[
       z_\sigma-z_{e(u)}=0,\qquad f_0(z_\sigma-z_{e(u)})=0 .
\]
Also forbid $z_\sigma=z_{\sigma'}$ whenever the two words differ outside $i$. At a coordinate $j\ne i$ where the words differ, the four letters as functions of $P_j$ are
\[
       0,\quad \xi/P_j^2+\xi P_j^2-\beta,\quad
       \xi/P_j^2,\quad \xi P_j^2 .
\]
Every pairwise difference is nonconstant. Hence each forbidden equality, after clearing denominators, is a nonzero polynomial equation of degree bounded in terms of $m$ only. The same holds for $k_j=0$. A nonzero polynomial of total degree $D$ in $s$ variables has at most $D p^{s-1}$ zeros on $\mathbb F_p^s$, by induction on $s$. This gives the simultaneous avoidance for sufficiently large $p$, also excluding zero residues for all the $P_j$.

The required values of $u_j$ are consistent because $u_j=qR/P_j^2$. Once the actual primes $P_j$ in these classes have been fixed (so their residues modulo $p^2$ are known), require $q\equiv \xi P_i^2/R\bmod p$. Choose a lift modulo $p^2$ so that $\nu_p(u_i-v_i)=1$. This is possible because the derivative of $u_i-\gamma/u_i$ with respect to $u_i$ is $2$ at $\xi$ and $u_i$ is a unit times $q$ locally. Thus
\[
 \nu_p(L_{e(u)}-L_{e(v)})=1,\qquad p\nmid aM\prod_j K_j .
\]
The conditions of Section~\ref{sec:correction} follow. They also force the integers $V_\sigma$ to be distinct. For two different words select a coordinate $j$ where they differ and a direction $i\ne j$. At a prime for $i$, the condition on pairs differing outside $i$ separates the two words.

\subsubsection{Finding prime parameters and a squarefree divisor condition}
Use the Chinese remainder theorem and Dirichlet's theorem to choose distinct primes $P_j$ in the prescribed classes at $S$ and $\mathcal P$, avoiding those sets. Put $t_0=\prod_{p\in S,\ p\mid\eta}p$. By \eqref{eq:smallchoice} this divides $6$, and $\eta/t_0$ is a unit at all primes of $S$. Write $q=t_0 Q$ for a new prime $Q$. Require $Q$ sufficiently close to $\eta/t_0$ at $S$ and impose the indicated congruences on $q$ at $\mathcal P$ by division by $t_0$. This gives a reduced class for $Q$ modulo an integer $J_0$ supported exactly on $S\cup\mathcal P$.

For $p\nmid J_0$, consider the polynomials
\[
            G_i(X)=a(t_0 R/P_i)^2 X^2-b(t_0 R/P_i)P_i X+cP_i^2.
\]
When $p\nmid R$, the leading coefficient is a unit and the discriminant $t_0^2 R^2\Delta$ is a unit. When $p\mid R$, each $G_i$ on units is either a nonzero constant or a nonzero multiple of $X^2$ modulo $p$. In the first case the union has at most $2m$ roots among units, all simple for their respective polynomials. In the second case the union is empty. Since $p>2L$, we have $2m<p-1$. Thus Lemma~\ref{lem:prime} applies. Choose a sufficiently large prime $Q$ distinct from all $P_j$ and outside $S\cup\mathcal P$, making all $K_i=G_i(Q)$ positive and squarefree outside $S\cup\mathcal P$. None has a factor in $\mathcal P$ or dividing $QR$, by the preceding checks and the constant term at $Q$.

At $p\in S$ all $K_i$ have valuation $\nu_p(W_0(\eta))$ and $\nu_p(M)=\nu_p(a)+\nu_p(\eta)$. Hence \eqref{eq:smallchoice} bounds the valuation of $(M/a)\operatorname{lcm}_iK_i$ there by one. Outside $S$ the factors $Q,R$ of $M/a$ are squarefree, coprime to one another and coprime to each $K_i$. Outside $S$, any prime shared by several $K_i$ occurs just once in their least common multiple. Consequently
\begin{equation}\label{eq:base}
         M\operatorname{lcm}(K_1,\ldots,K_m)=a B_0
\end{equation}
where $B_0$ is squarefree, coprime to all primes of $\mathcal P$, and supported outside $S$ except possibly at $2,3$. This gives the required divisibility $MK_i\mid A$ whenever $A=aB$ and $B_0\mid B$. In the special case $a=b=c=1$, we have $t_0=1$, $Q,P_i\equiv1\bmod3$, and no prime of $S$ divides $B_0$. Each prime $p\mid K_i$ satisfies
\[
              (R_i/P_i)^2-R_i/P_i+1\equiv0\pmod p .
\]
The residue $-R_i/P_i$ is a nontrivial cube root of unity since $p\ne3$. Thus every prime of $B_0$ is $1\bmod3$.

\par\Needspace{12\baselineskip}
\subsection{Normalization and the count of solutions}\label{sec:finish}
\subsubsection{Contributions at the fixed primes}
We now fix $B$ and $\lambda$ as in Theorem~\ref{thm:scaled}. Thus $A=aB$ is fixed. All the polynomials in \eqref{eq:edge} have been constructed, and $C_i$ is a positive integer. Let $\mathcal T$ initially contain $S$, $\mathcal P$, all prime divisors of $aAM\Delta\prod_i K_i$, and all primes dividing resultants between distinct members of the family of $2N$ polynomials $L_\sigma,Q_\sigma$. The resultants are nonzero. Outside $\mathcal T$ all roots are simple and disjoint.

At $S$ use the congruences for $T$ of Section~\ref{sec:correction}. At $\mathcal P$ implement the nonnegative products \eqref{eq:edgeadjust}, leaving every other reserved prime unused. At the remaining primes in $\mathcal T$ avoid all roots, possible because $p>2L$ and at most $3N$ classes are forbidden. All polynomials are monic.

For a vertex $\sigma$, let $U_\sigma$ be the product of the individual linear multipliers
\[
  \frac{\nu_p(A)+1+\nu_p(L_\sigma)}{\nu_p(A)+1}
       \qquad(p\in\mathcal P).
\]
These are positive rationals. Write $R_i^*=\tau(C_i)/\tau(a C_i^2)$. By direct multiplication of the local factors, the ratio contributed by the primes so far on an edge of direction $i$ is
\begin{equation}\label{eq:inter}
 R_i^* D_e I_e\, U_{e(u)} U_{e(v)}
       = R_i^* Z_i\, 2^{b_e} U_{e(u)} U_{e(v)}.
\end{equation}
The equality uses \eqref{eq:edgeadjust}. At a used reserved prime every quadratic is a unit. The two linear valuations contribute a common-prime correction only on the edge for which that prime was used. All contributions of $S$, including shared primes, were counted directly in \eqref{eq:small}.

\subsubsection{Weights at the vertices}
The two kinds of surplus factors in \eqref{eq:inter} require different adjustments. The $U_\sigma$ come from linear factors alone, so we compensate them on those factors individually. To cancel $R_i^*Z_i$ we use the fact that the two sides of an edge share all letters outside direction $i$.
For each position $i$ choose four positive rational weights by
\[
 w_{i,u}=\frac{\lambda}{R_i^* Z_i},\qquad w_{i,0}=w_{i,k}=w_{i,v}=1,\qquad
 W_\sigma=\prod_{j=1}^m w_{j,\sigma_j}.
\]
On an edge in direction $i$, all weights from the other positions cancel, so
\[
 \frac{W_{e(u)}W_{e(v)}}{W_{e(0)}W_{e(k)}}=\frac{\lambda}{R_i^* Z_i}.
\]
Take a common positive integer $K$ for which every $K W_\sigma$ and $K W_\sigma/U_\sigma$ is an integer. At each vertex use separate new primes to give $L_\sigma$ the further divisor multiplier $K W_\sigma/U_\sigma$ and $Q_\sigma$ the multiplier $K W_\sigma$. This is possible as follows. A multiplier $z>1$ is obtained by imposing valuation $z-1$ at a fresh prime outside $\mathcal T$ and outside all previously used primes. A linear polynomial has a simple root there. For a quadratic choose the prime $1\bmod 8|\Delta|$ so that the discriminant is a nonzero square modulo that prime, and lift a simple root to the exact valuation. No other polynomial vanishes there by the resultant condition. A multiplier one needs no prime.

Enlarge $\mathcal T$ by these primes. Combining the multipliers with \eqref{eq:inter} now gives the exact fixed ratio on every edge
\begin{equation}\label{eq:fixed}
 R_i^* Z_i\,2^{b_e}
  \frac{(K W_{e(u)})(K W_{e(v)})}{(K W_{e(0)})(K W_{e(k)})}
   =\lambda 2^{b_e}.
\end{equation}
This cancellation is why the possibly very large exponents of primes outside $\mathcal P$ do not require a larger reserve.

\par\Needspace{14\baselineskip}
\subsubsection{The remaining prime counts}
Use the Chinese remainder theorem to combine all choices as $T=T_0+Jy$, taking the prime support of $J$ exactly $\mathcal T$. At each $p\in\mathcal T$ take the exponent of $J$ above all the prescribed valuations of the polynomials and large enough to preserve the chosen classes. For every polynomial $G$ in our list put
\[
 G^*(y)=G(T_0+Jy)\Big/\prod_{p\in\mathcal T}p^{\nu_p(G(T_0))}.
\]
The fixed part divides the constant coefficient and every nonconstant coefficient before division, so these are integer polynomials. They are units at all primes of $\mathcal T$. Outside this set the changes preserve simple disjoint roots. Irreducibility over $\Q$ is unchanged.

Apply Lemma~\ref{concen} to these $2N$ polynomials. For $\gg Y/(\log Y)^{2N}$ integers $y\in(Y,2Y]$ the residual values are positive, squarefree and pairwise coprime. All but at most $N/1000$ vertices have both counts
\[
 \ell_\sigma=\omega(L_\sigma^*(y)),\qquad h_\sigma=\omega(Q_\sigma^*(y))
\]
in the required interval. Discard vertices with either count exceptional. By Lemma~\ref{lem:cover} there is an edge satisfying \eqref{eq:hit}. By \eqref{eq:edge} and \eqref{eq:fixed} its full ratio is
\[
 \frac{\tau(n_e)}{\tau(F_A(n_e))}
   =\lambda 2^{b_e+\ell_{e(u)}+\ell_{e(v)}-h_{e(0)}-h_{e(k)}}=\lambda .
\]
Both counts are bounded since the prime parts in $\mathcal T$ have fixed valuations on each of finitely many edges and the selected residual counts are bounded.

Every $n_e$ is a quadratic polynomial in $y$ with positive leading coefficient. Take $Y$ a sufficiently small fixed multiple of $X^{1/2}$. Then $1\le n_e\le X$ and $F_A(n_e)>0$ for all edges and large $X$. At most $2|\E|$ arguments across the grid give any one output. Dividing by this bound proves \eqref{eq:main} with $\kappa=2N$, and completes the proofs of Theorems~\ref{thm:special} and \ref{thm:scaled}.

\lead{Allowing a fixed content}
The same proof allows an arbitrary fixed integer multiplier $g>0$ on the right, with $g F_A$ in place of $F_A$. Include its primes in $S$ before the construction. Replace $y_{p,i}$ in \eqref{eq:small} by $\nu_p(ga)+2x_{p,i}$ and $R_i^*$ by $\tau(C_i)/\tau(ga C_i^2)$. All reserved primes are outside $S$, so every other step is unchanged. Thus one can first divide the coefficients of any integer quadratic by their greatest common divisor and use the primitive leading coefficient in the scale $A=aB$.

\newpage
\subsection{Four small coefficients}\label{sec:smallfour}
There is a separate unconditional result for small coefficients. This section is independent of Theorem~\ref{thm:scaled}. The almost-prime theorem of Kao \cite{kao} leaves four possibilities for a single prime-factor count. We choose the scale to match whichever count recurs. The scale now compensates for the unknown count, while in \eqref{eq:edge} it cleared denominators.

\begin{proof}[Proof of Proposition~\ref{prop:four}]
Consider $G(t)=900t^2+30t+1$. It has discriminant $-2700$, is a unit modulo $2,3,5$, and has at most two roots among the units at any larger prime. We use the following specific consequence of Kao \cite[Theorem~1, Table~1 and the end of \S3]{kao}. If an irreducible integral quadratic $G$ of positive leading coefficient has fewer than $p-1$ roots among the units modulo each prime $p$, then for some fixed $0<\delta<2/3$ there are $\gg_G Y/(\log Y)^2$ primes $\ell\in(Y,2Y]$ with $\Omega(G(\ell))\le4$ and all prime divisors of $G(\ell)$ exceeding $Y^\delta$. The last condition is explicit in the conclusion of the weighted sieve in \S3 of that preprint. For the four-factor bound see also Wu and Xi \cite[Theorem~1.1]{WX}. We use $\ell=p$ below.

We may also require $G(p)$ squarefree. The square-divisor estimate \eqref{squaretail} costs $O(Y^{1-\delta}+Y^{2/3})$ integer arguments for prime squares with prime base exceeding $Y^\delta$. Thus some fixed $j=\omega(G(p))\in\{1,2,3,4\}$ occurs infinitely often on the remaining primes. Choose $A$ as the product of the first $4-j$ primes, with empty product one, and set $n=30Ap$. Then $A\mid30$, $\gcd(G(p),30)=1$, and
\[
 n^2+An+A^2=A^2G(p),\qquad
 \tau(n)=3^{4-j}2^j=\tau(A^2G(p)).
\]
This proves the proposition. In fact for the recurring $j$ any divisor of $30$ with exactly $4-j$ prime factors works.
\end{proof}

The table gives one example for each alternative. It does not determine which alternative occurs infinitely often.
\begin{center}
\tabletitle{smalltable}{One solution for each alternative in Proposition~\ref{prop:four}}
\begin{tabular}{@{}rrrrlr@{}}
\toprule
$j$ & $A$ & $p$ & $n$ & $G(p)$ & $d$\\
\midrule
4 & 1 & 113 & 3390 & $7\cdot43\cdot181\cdot211$ & 16\\
3 & 2 & 29 & 1740 & $7\cdot103\cdot1051$ & 24\\
2 & 6 & 7 & 1260 & $73\cdot607$ & 36\\
1 & 30 & 41 & 36900 & $1514131$ & 54\\
\bottomrule
\end{tabular}
\end{center}

\lead{One input for all four scales}
At $n=259=7\cdot37$ the values of $n^2+An+A^2$ for $A=1,2,6,30$ are, in that order,
\[
 3\cdot22447,\qquad 67\cdot1009,\qquad 43\cdot1597,\qquad 13\cdot5827.
\]
All four counts are $4$. Proposition~\ref{prop:four} gives infinitely many inputs for at least one fixed pair in its list. This computation supplies a single input for all four scales.

\clearpage
\running{Fixed polynomials}
\begingroup
\setlength{\parskip}{1.0pt plus .5pt minus .3pt}
\setlength{\abovedisplayskip}{8pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{8pt plus 2pt minus 2pt}
\section{Fixed coefficients and a restriction on cubic substitutions}\label{sec:open}
Can the cubic identity for $n^2+1$ be adapted to $n^2+n+1$? Proposition~\ref{prop:obstruction} limits such a construction when every factor must come from the same finite list by dilation. First we separate two questions about fixed polynomials. One concerns the recurrence of equality, the other the recurrence of a specified common value.

\subsection{Ten examples with small coefficients}
Even a positive proportion of admissible dilations in every arithmetic progression does not decide admissibility at a specified dilation. To take $A=1$ in Theorem~\ref{thm:scaled} one must check its divisibility and valuation conditions at that very value. For the ten fixed polynomials below, infinitude remains unproved here. Each row gives two products of three distinct primes, hence a common count of $8$. The two products may share primes when $|c|>1$.

\begin{center}
\tabletitle{ten}{Individual solutions with common value eight}
\small
\setlength{\tabcolsep}{5pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}l r l l@{}}
\toprule
$f(X)$ & $\Delta_f$ & $n$ & $f(n)$\\
\midrule
$X^{2} + X + 1$ & $-3$ & $102=2\cdot 3\cdot 17$ & $10507=7\cdot 19\cdot 79$ \\
$X^{2} - X + 1$ & $-3$ & $110=2\cdot 5\cdot 11$ & $11991=3\cdot 7\cdot 571$ \\
$X^{2} + X + 2$ & $-7$ & $195=3\cdot 5\cdot 13$ & $38222=2\cdot 29\cdot 659$ \\
$X^{2} + X + 3$ & $-11$ & $102=2\cdot 3\cdot 17$ & $10509=3\cdot 31\cdot 113$ \\
$X^{2} + 2 X + 2$ & $-4$ & $30=2\cdot 3\cdot 5$ & $962=2\cdot 13\cdot 37$ \\
$X^{2} + 2 X + 4$ & $-12$ & $165=3\cdot 5\cdot 11$ & $27559=7\cdot 31\cdot 127$ \\
$X^{2} + X - 1$ & $5$ & $102=2\cdot 3\cdot 17$ & $10505=5\cdot 11\cdot 191$ \\
$X^{2} + 3 X + 1$ & $5$ & $138=2\cdot 3\cdot 23$ & $19459=11\cdot 29\cdot 61$ \\
$2 X^{2} + X + 1$ & $-7$ & $110=2\cdot 5\cdot 11$ & $24311=7\cdot 23\cdot 151$ \\
$2 X^{2} + 3 X + 3$ & $-15$ & $42=2\cdot 3\cdot 7$ & $3657=3\cdot 23\cdot 53$ \\
\bottomrule
\end{tabular*}
\end{center}

\subsection{How small can the common value be?}\label{sec:least}
Theorem~\ref{quantitative} gives $\mathcal D_f\ne\varnothing$ in cases II--IV. For $f(X)=X^2+1$ a common count of $2$ forces $n$ prime. Every odd prime gives an even value $n^2+1>2$, so $n=2$ is the unique solution with this count. A common count of $3$ is impossible since $n^2+1$ lies strictly between consecutive squares. The least candidate left by these arguments is $4$. We have
\[
 8^2+1=5\cdot13,\qquad 15^2+1=2\cdot113,\qquad
 22^2+1=5\cdot97,
\]
and each of $8,15,22$ has four divisors. We do not know from these arguments whether $4\in\mathcal D_{X^2+1}$. More generally, the lower bounds in this paper give no asymptotic equivalent for $\tcount_f(X)$.

\newpage
\subsection{Why the cubic construction does not transfer directly}\label{sec:obstruction}

Call $uH(vT)$ with $u,v\in\Q^\times$ a \emph{dilate} of $H\in\Q[T]$. In Section~\ref{sec:even} with $a=c=1$, every irreducible factor of $n_e(T)(n_e(T)^2+1)$ before the final progression is a dilate of one of just two polynomials,
\[
                         T,\qquad 1+T^2 .
\]
The dimension can grow without enlarging this list. At the same time the cubic inputs themselves vary even up to a change of variable $T\mapsto vT$. Indeed write a single input from \eqref{generalcubic} as
\[
 g(T)=\frac{T(T^2+w^2)}{rsu}=\alpha T+\beta T^3.
\]
Here we have absorbed a rational scale into $T$. The invariant $\alpha^3/\beta=w^6/(rsu)^2$ is unchanged by $T\mapsto vT$. For the quadruples in \eqref{param} it grows like $x^2/4$, giving infinitely many inequivalent cubics.

The next proposition shows that these two properties cannot hold together when $abc\ne0$ and the discriminant is nonsquare. Its scope is limited to one fixed finite list, rational dilations and substitutions of degree at most three.

\begin{proposition}\label{prop:obstruction}
Let $f(X)=aX^2+bX+c\in\mathbb Q[X]$, with $abc\ne0$ and
$b^2-4ac$ nonsquare in $\mathbb Q$. Fix a finite list of nonconstant
polynomials in $\mathbb Q[T]$. Up to the change $T\mapsto vT$ with
$v\in\mathbb Q^\times$, there are only finitely many $g\in\mathbb Q[T]$
of degree one, two or three for which every irreducible factor of
$g(T)f(g(T))$ over $\mathbb Q$ is a dilate of a polynomial on the list.
\end{proposition}

\begin{proof}
We count the possible ratios of the scales of the factors over the quadratic field of the roots of $f$. The coefficients of $g$ are rational, so their irrational parts give equations in those scales. Only one case requires more than linear or quadratic equations. It leads to the curve \eqref{eq:obstruction-curve}.

\emph{Recovering the substitution from the scales.} Write
\[
 h=-\frac b{2a},\qquad D=\frac{b^2-4ac}{4a^2},\qquad
 \delta=\sqrt D,\qquad K=\mathbb Q(\delta),\qquad \alpha=h+\delta.
\]
Thus $hD\ne0$ and $h^2-D=c/a\ne0$. Write $A$ for the leading
coefficient of $g$. Factoring the list over $K$ gives a finite list
of possible monic irreducible factors of $(g-\alpha)/A$, up to
dilation and restoration of the leading coefficient to one.
In particular, the roots contributed by each factor are a fixed
multiset times one nonzero rational scale. We count repeated factors
separately. Once all ratios of these scales are fixed, a rational
change of variable fixes the monic polynomial $(g-\alpha)/A$.
After this change, writing $A$ for the new leading coefficient, the coefficient of $\delta$ in the monic constant term is $-1/A$,
so this also determines $g$.

A single irreducible factor therefore gives only finitely many
possibilities. For two factors, at least one is linear.
Its root is in $K\setminus\mathbb Q$, since $g$ takes rational
values at rational arguments. The sum of all roots is rational
when $\deg g\ge2$. Equating its $\delta$ coefficient to zero
gives a linear relation fixing the ratio of the two scales.

\emph{Three linear factors over the quadratic field.} There remain three linear factors. Write their roots as
$t_i(u_i+\delta)$, with $t_i\in\mathbb Q^\times$ and
$u_i\in\mathbb Q$ from a finite set. The sum of the roots
and the sum of their squares are both rational, so
\[
 t_1+t_2+t_3=0,\qquad u_1t_1^2+u_2t_2^2+u_3t_3^2=0.
\]
Substituting $t_3=-t_1-t_2$ gives a binary quadratic, which fixes
$t_1:t_2$ up to finitely many choices unless $u_1=u_2=u_3=0$.
In this exceptional case put $(t_1,t_2,t_3)=(r,s,-r-s)$ and write
\[
 U(x,y)=x^2+xy+y^2,\qquad V(x,y)=xy(x+y).
\]
Expanding the product of the three monic factors gives
\[
 \frac{g(T)-\alpha}{A}=T^3-DU(r,s)T+D\delta V(r,s),
 \qquad A=-\frac{1}{DV(r,s)},\qquad g(0)=h.
\]
If $g$ is irreducible over $\mathbb Q$, the list and $g(0)=h\ne0$
give finiteness. If it has a quadratic irreducible factor, fixing
the scale of that factor determines the remaining root, since the
sum of the roots is zero. Again $g(0)=h$ fixes the multiplier.

\emph{The exceptional split cubic.} Finally, suppose the roots of $g$ are $x,y,-x-y\in\mathbb Q$.
Comparison of coefficients gives a rational point $[x:y:r:s]$
on the projective curve
\begin{equation}\label{eq:obstruction-curve}
 U(x,y)=D U(r,s),\qquad V(x,y)=-hD V(r,s).
\end{equation}
We check smoothness over $\overline{\mathbb Q}$. Neither coordinate
pair vanishes, since $U$ and $V$ have no common projective zero.
Dependence of the two gradients would force the gradients of $U$
and $V$ at each pair to be dependent. Their determinant at $(x,y)$ is
\[
 (x-y)(2x+y)(x+2y).
\]
At any nonzero pair where this vanishes, $U\ne0$ and
$V^2/U^3=4/27$. Applying this to both pairs in
\eqref{eq:obstruction-curve} yields $h^2=D$, a contradiction.

Over $\overline{\mathbb Q}$ the first equation defines a smooth
quadric surface $\mathbb P^1\times\mathbb P^1$, and the second cuts
out a divisor of bidegree $(3,3)$. It is connected, since any
decomposition into two nonzero effective divisors of bidegrees
$(i,j)$ and $(3-i,3-j)$ has intersection number
$i(3-j)+j(3-i)>0$. Smoothness now gives geometric irreducibility,
and adjunction gives genus $(3-1)(3-1)=4$.
Faltings' theorem \cite{faltings} gives only finitely many rational
points. Each fixes $r:s$, as required.
\end{proof}

\lead{What remains available}
The argument leaves open varying lists, translations and higher-degree substitutions. For example, in Section~\ref{sec:identity} the quadratic factors $F(T+x)$ and $F(T+y)$, where $F(X)=X^2+X+1$, are translates. To see why this distinction matters, compare
\[
  F(T+x)=T^2+(2x+1)T+F(x)
  \quad\text{and}\quad uF(vT).
\]
The square of the linear coefficient divided by the product of the constant and leading coefficients is invariant under dilation. For the translates this quantity is $(2x+1)^2/F(x)=4-3/F(x)$, which takes infinitely many values already for positive integer $x$. Thus translations supply infinitely many different classes of factors. Section~\ref{sec:whole} studies the arithmetic cost of using them at the original coefficients.

\clearpage
\endgroup
\running{Partial results and criteria}
\begingroup
\setlength{\parskip}{1.4pt plus .6pt minus .3pt}
\setlength{\abovedisplayskip}{10pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{10pt plus 2pt minus 2pt}
\section{Approximation, parity and finite coverings}\label{sec:partial}
For $F(X)=X^2+X+1$ the question left by Section~\ref{sec:scales} is whether one can take the scale $A=1$. At this scale, two substitutions can share enough factors to control a sign. To force equality by a finite covering we would need many substitutions to work together. The proofs below separate these two tasks.

\begin{description}[leftmargin=7.2em,labelwidth=6.8em,labelsep=.4em,style=multiline,font=\normalfont\bfseries,itemsep=2pt,topsep=4pt,parsep=0pt]
\item[\S\S\ref{sec:near}--\ref{sec:sign}] We prove the two unconditional estimates of Section~\ref{sec:unresolved}. The first restricts the ratio on a sifted set. The second gives both parities of its exponent on squarefree products.
\item[\S\S\ref{sec:whole}--\ref{sec:cross}] We examine simultaneous integrality in the two settings of Section~\ref{sec:gridstatements}. Theorem~\ref{grid} counts words with multiplicity. Theorem~\ref{cross} uses distinct rational vertices of each type.
\item[\S\S\ref{sec:threshold}--\ref{sec:impl}] We derive the density needed for our covering and prove the finite criterion of Theorem~\ref{crit}. The question of constructing a family satisfying it remains open.
\item[\S\ref{sec:H}] Under Hypothesis H one can prescribe prime values directly. This proof is independent of the grid arguments.
\end{description}

\subsection{Four possible ratios for a fixed irreducible quadratic}\label{sec:near}
\begin{proof}[Proof of Proposition~\ref{prop:near}]
Take $d=2^{\nu_2(|c|)+1}3^{\nu_3(|c|)+1}$ and $A=|c|d$. Then $\tau(A)=4\tau(|c|)$, since each local divisor count at $2,3$ doubles. The polynomial
\[
 R(t)=f(At)/|c|=a|c|d^2t^2+bdt+\operatorname{sgn}(c)
\]
is primitive and irreducible. For $p=2,3$ it is a unit at every argument. For any other prime it has at most two roots among the $p-1$ nonzero classes. Thus it satisfies the local conditions for the almost-prime theorem of Kao \cite{kao}. The bound of four prime factors at prime arguments was also obtained by Wu and Xi \cite{WX}.

By the sifted form of Kao's theorem used in Proposition~\ref{prop:four}, there exists $\delta\in(0,2/3)$ such that $\gg_R Y/(\log Y)^2$ primes $\ell\in(Y,2Y]$ satisfy $\Omega(R(\ell))\le4$ with every prime divisor of $R(\ell)$ exceeding $Y^\delta$.

We can further require $R(\ell)$ to be squarefree. Estimate~\eqref{squaretail} in the proof of Lemma~\ref{concen} bounds the number of integer arguments in this interval with a prime square divisor above the cutoff (that is, $p^2\mid R(\ell)$ with $p>Y^\delta$) by $O_R(Y^{1-\delta}+Y^{2/3})$. For the remaining primes take $n=A\ell$. Then $\ell\nmid A$ and $\gcd(R(\ell),c)=1$ for large $Y$. Hence
\[
 \tau(n)=8\tau(|c|),\qquad
 \tau(f(n))=2^{\Omega(R(\ell))}\tau(|c|).
\]
Take $Y=X/(2A)$. Since $R(\ell)>1$ eventually, the four alternatives follow.
\end{proof}

For $f(n)=n^2+n+1$, Proposition~\ref{prop:near} uses $n=6\ell$ and $R(\ell)=36\ell^2+6\ell+1$. Exactly three distinct prime factors for the squarefree $R(\ell)$ would give equality in this construction. For example, $\ell=17$ gives
\[
 102=2\cdot 3\cdot 17,\qquad 102^2+102+1=10507=7\cdot19\cdot79.
\]
The four-alternative result alone does not show that this happens infinitely often.

In particular, for $\gg X/(\log X)^2$ integers $n\le X$ we have
\[
        \tau(n)=8,\qquad \tau(n^2+n+1)\in\{2,4,8,16\}.
\]
Theorem~\ref{parity} controls a different feature of the same equation.

\subsection{Both parities for the third cyclotomic polynomial}\label{sec:sign}
Throughout the rest of this section, until the discussion of Hypothesis H, write $F(X)=X^2+X+1$ and $D(n)=\omega(n)-\omega(F(n))$. If $nF(n)$ is squarefree, then
\[
    \frac{\tau(n)}{\tau(F(n))}=2^{D(n)},\qquad
    \Liouv(nF(n))=(-1)^{D(n)} .
\]
\lead{Proof of Theorem~\ref{parity}}
Our aim is to find four inputs for which the product of the four signs is negative. This forces both signs among the inputs without specifying the sign at any one of them. Two intersecting edges allow us to cancel the quadratic factors, leaving six linear factors. The analytic estimate for the six factors must stay away from one uniformly as we enlarge the modulus used to remove small square divisors.
\subsubsection{Two edges with a common quadratic factor}
For $u\in\Q_{>0}$ let $v=1/u$, $k=u+v-1$. The identity underlying the construction is
\begin{equation}\label{basic}
 g(x)=x+F(x)/k=(x+u)(x+v)/k,\qquad
 F(g(x))= F(x)F(x+k)/k^2 .
\end{equation}
This is the case $a=b=c=1$ of \eqref{eq:identity}. Take bases $t$ and $t+h$ with $h$ integral. Their second quadratic arguments agree precisely when $h=k_1-k_2$. Thus we seek two different $k_i$ with the same fractional part.

For $u=R/S$ in lowest terms, $k=(R^2-RS+S^2)/(RS)$ has reduced denominator $RS$. The smallest product with two distinct unordered coprime factorizations is $6=6\cdot1=3\cdot2$. These give numerators $31$ and $7$, congruent modulo $6$. Their difference gives $h=(31-7)/6=4$, so the bases also have the same parity. We therefore use
\[
  (x,u,k)=(t,6,31/6),\qquad (t+4,3/2,7/6).
\]
Write
\begin{align*}
 n_1&=t,& n_2&=t+4,\\
 n_3&=(t+6)(6t+1)/31,& n_4&=(2t+11)(3t+14)/7.
\end{align*}
The common quadratic is $Q(t)=36F(t+31/6)=36t^2+408t+1183$. We obtain
\[
 F(n_3)=F(t)Q(t)/31^2,\qquad F(n_4)=F(t+4)Q(t)/7^2.
\]
Thus
\[
              \prod_{i=1}^4 F(n_i)
             =\left(\frac{F(t)F(t+4)Q(t)}{217}\right)^2 .
\]
When all inputs are positive integers this is an integer square. Complete multiplicativity and $\Liouv(31)\Liouv(7)=1$ give
\begin{equation}\label{six}
 \prod_{i=1}^4\Liouv(n_iF(n_i))
   =\Liouv\big(t(t+4)(t+6)(6t+1)(2t+11)(3t+14)\big).
\end{equation}
If the right side is negative then the four signs on the left include both signs. We need this while excluding repeated prime factors. The next lemma gives a gap independent of the modulus used to remove small prime squares.

\subsubsection{A uniform gap for six linear factors}
Write $\EE^{\log}_{X/W\le s\le X}$ for averaging with weights $1/s$, normalized to total mass one, where $W\to\infty$ and $2\le W\le X/2$. For a prime average $\EE^{\log}_{p\le D}$ use weights $1/p$ on primes, again normalized.

\begin{lemma}\label{gap}
Let $A_i,B_i$ be fixed positive integers for $1\le i\le6$, with $A_i B_j\ne A_j B_i$ for $i\ne j$. For every sequence of windows as above,
\[
 \limsup_{X\to\infty}\left|
 \EE^{\log}_{X/W\le s\le X}\prod_{i=1}^6\Liouv(A_i s+B_i)\right|
 \le 1-2^{-11}.
\]
The constant is uniform in the fixed coefficients. No rate of convergence uniform in the coefficients is asserted.
\end{lemma}
\begin{proof}
We argue by contradiction. Near constancy of the product would persist for many prime dilations of the shifts. Along a progression of such primes we can pair off five factors and reduce the sixth to a two-point correlation.

Choose a subsequence realizing the absolute limsup. By diagonal extraction the average tends to a limit $c$ and, for each fixed prime $p$, replacing every $B_i$ by $pB_i$ gives a limit $c_p$. Suppose $|c|>1-2^{-11}$, and put $\sigma=\operatorname{sgn}(c)$. By the entropy decrement identity \cite[Lemma~5.1, (5.4)]{Ter}, applied with six copies of $\Liouv$,
\[
                     c=\lim_{D\to\infty}\EE^{\log}_{p\le D}c_p .
\]
Indeed, first fix $D$ and take the subsequence limit (eventually $D\le\sqrt{\log W}$), then let $D$ tend to infinity. The error in that identity tends to zero in this order and $\Liouv(p)^6=1$.

Consequently the primes with $\sigma c_p>1-2^{-9}$ have positive relative upper density. To see this, their lower proportion with reciprocal-prime weights is at least $3/4$ by the average of $1-\sigma c_p$. A set of primes of relative upper density zero has reciprocal sum $o(\log\log D)$ by partial summation. The relative Green--Tao theorem \cite[Theorem~1.2]{GT} gives arbitrarily long arithmetic progressions in the indicated set.

We need one direction for each of the last five forms. Taking the number of directions to be a power of two also makes every interior binomial coefficient even, so we use eight directions, allowing repetitions. Choose $L>0$ divisible by all $|A_1 B_j-B_1 A_j|$, $2\le j\le6$. Form a list of eight vectors by using
\[
                  \frac{L(B_j,-A_j)}{A_1B_j-B_1 A_j}
          \qquad(2\le j\le6)
\]
and three extra copies of the first vector. Call the list $h_1,\ldots,h_8\in\Z^2$. Each adds $L$ to the form $(s,p)\mapsto A_1s+B_1p$. For every other form at least one vector adds zero. Choose a progression of the good primes of length greater than $2\sum_j |(h_j)_2|+2$, with common difference $d>0$ and middle term $p$. For every $\varepsilon\in\{0,1\}^8$ put
\[
          (s_\varepsilon,p_\varepsilon)
             =(s,p)+d\sum_{j=1}^8\varepsilon_j h_j.
\]
Every $p_\varepsilon$ belongs to the progression. Fixed integer translates of $s$ leave the limiting logarithmic averages unchanged, by summing the differences of the weights and the endpoint errors. At each corner the product of the six signs therefore equals $\sigma$ with limiting probability greater than $1-2^{-10}$. The union bound gives lower limiting probability at least $3/4$ that every product equals $\sigma$.

Multiply over all the corners. Factors $2,\ldots,6$ cancel in pairs. The first factor appears at shift $jLd$ with multiplicity $\binom8j$. Only the endpoint multiplicities are odd since $(1+z)^8=1+z^8$ in $\mathbb F_2[z]$. Thus the whole product is
\[
     \Liouv(A_1s+B_1p)\Liouv(A_1s+B_1p+8Ld).
\]
It equals $+1$ with lower limiting probability at least $3/4$, whereas Tao's logarithmically averaged two-point theorem \cite[Theorem~1.2]{Tao} gives limiting probability $1/2$. The forms are nonproportional since $8Ld\ne0$. This contradiction proves the lemma.
\end{proof}

\subsubsection{Removing prime squares}
We first need a single odd value $t_*$ for which all four inputs are integral and each $n_iF(n_i)$ is squarefree. To make $n_3,n_4$ integral it suffices to take $31\mid 6t+1$ and $7\mid 3t+14$. Together with oddness these give
\[
   t\equiv5\pmod{31},\qquad t\equiv0\pmod7,\qquad t\equiv1\pmod2,
   \quad\Longleftrightarrow\quad t=315+434j\quad(j\in\Z).
\]
For $j=0,1,2,3,4$ the obstructions are, respectively,
\[
    3^2\mid n_1,\qquad 7^2\mid F(n_2),\qquad 13^2\mid n_1,\qquad
    7^2\mid n_1,\qquad 11^2\mid n_3.
\]
\Needspace{11\baselineskip}
The next choice $j=5$ gives $t_*=2485$ with the following factorizations.
\begin{center}
\tabletitle{twoval}{The four inputs at $t=2485$}
\small\setlength{\tabcolsep}{4pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}cllcc@{}}
\toprule
$i$ & $n_i$ & $F(n_i)$ & $\tau(n_i)$ & $\tau(F(n_i))$\\
\midrule
1 & $5\cdot7\cdot71$ & $3\cdot31\cdot181\cdot367$ & 8 & 16\\
2 & $19\cdot131$ & $7\cdot37\cdot23929$ & 4 & 8\\
3 & $13\cdot37\cdot47\cdot53$ & $3\cdot7\cdot181\cdot367\cdot1029139$ & 16 & 32\\
4 & $11\cdot17\cdot97\cdot293$ & $31\cdot37\cdot23929\cdot1029139$ & 16 & 16\\
\bottomrule
\end{tabular*}
\end{center}
Here $(n_1,n_2,n_3,n_4)=(2485,2489,1198171,5314727)$ and the differences are $(-1,-1,-1,0)$. In particular $F(5314727)=28246328399257$ gives the common count $16$. The argument below preserves both parities without being able to preserve the zero difference.
    
For a sufficiently large fixed $Z$ put $M=\prod_{p\le Z}p^5$ and $t=t_*+Ms$. For $s\ge1$ all four inputs are odd positive integers. At each $p\le Z$ the values displayed above are preserved modulo $p^2$, since the only denominators in the formulas divide $7^2\cdot31^2$. Thus each $n_i F(n_i)$ has no prime square divisor with prime base up to $Z$. We only require squarefreeness within each pair.

At larger primes we need only exclude prime squares dividing the six linear forms in \eqref{six} or the three quadratics $F(t),F(t+4),Q(t)$. Indeed these nine polynomials in $t$ are pairwise coprime over $\Q$ with nonzero discriminants for the quadratics. Choose $Z$ above all prime divisors of the leading coefficients, relevant resultants and discriminants. The affine change to $s$ is invertible at the remaining primes.

On $Y<s\le2Y$, simple root lifting bounds the loss from $Z<p\le Y^{2/3}$ by $O(Y/Z+Y^{2/3})$, with an absolute constant. Larger prime squares cannot occur for a linear form for large $Y$ with $M$ fixed. Write one of the quadratic values as $A s^2+B s+C=h p^2$, with $p>Y^{2/3}$. Then $1\le h\ll_M Y^{2/3}$ and
\[
                (2As+B)^2-4Ahp^2=B^2-4AC\ne0.
\]
For fixed $h$, the positive fractions $(2As+B)/p$ lie within $O_M(\sqrt h/Y^2)$ of $\sqrt{4Ah}$ by $p\asymp_M Y/\sqrt h$. They are distinct for distinct solutions by the nonzero discriminant and are separated by $\gg_M h/Y^2$. Thus each $h$ costs $O_M(1)$ solutions. Summing and using dyadic intervals shows that the number of bad $s\le Y$ is at most $C_0Y/Z+O_M(Y^{2/3})$ with $C_0$ absolute.

By partial summation the bad set has upper limiting proportion at most $C_0/Z$ in any of the logarithmic windows of Lemma~\ref{gap}. Choose $Z$ so that $C_0/Z<2^{-14}$. The six linear forms after substitution are pairwise nonproportional with positive coefficients. The lemma gives proportion at least $2^{-12}-o(1)$ with negative sign. Hence the good $s$ with negative sign have positive lower limiting proportion in every such window.

This implies positive lower natural density. Otherwise take a sequence $Y_j\to\infty$ with proportions $\eta_j\to0$ up to $Y_j$ and $W_j=\min(\sqrt{Y_j},\eta_j^{-1/2})$, using infinity in the second entry at zero. The weighted proportion on $[Y_j/W_j,Y_j]$ is $O(W_j\eta_j/\log W_j)=o(1)$, a contradiction. For each successful $s$ both signs occur by \eqref{six}, and $\Liouv(n_iF(n_i))=(-1)^{D(n_i)}$ by squarefreeness. Each map $s\mapsto n_i$ is increasing and at most quadratic. Taking $s\le c\sqrt X$ with fixed $c>0$ sufficiently small gives Theorem~\ref{parity}, since each output has at most four preimages.

\lead{What the signs determine}
Equation~\eqref{six} detects the parity of the sum of four differences $D(n_i)$. A negative sign forces an odd number of odd differences. Replacing any one difference by that difference plus two leaves the test unchanged, so it cannot distinguish $0$ from $2$. The inputs produced in Proposition~\ref{prop:near} for $F$ are even, whereas the inputs just used are odd. In particular, one cannot intersect the two constructions to deduce that $D(n)=0$. Even on squarefree values a ratio in $4^\Z$ can be different from one.

\subsection{From complete grids to integral subfamilies}\label{sec:whole}
We return to the exact equation. In Section~\ref{sec:grid}, the free scale $A$ absorbs all the denominators in \eqref{eq:edge} at once. At $A=1$ we must arrange integrality by the choice of the shifts and a common translation. With two edges this was possible by elementary congruences. With a full grid, changing a single letter moves the bases of edges in every other direction. We show how this interaction can force incompatible congruences at one prime.

The local obstructions below concern the construction from \eqref{basic}. They give no upper bound for $\tcount_F(X)$.

\subsubsection{The complete grid}
Take $A=1$. Allow arbitrary nonzero rational $u_i$, and put $v_i=1/u_i$, $k_i=u_i+v_i-1$. For a rational parameter $t$ let $x_e=t+\sum_{j\ne i}d_j$ where each $d_j$ is one of $0,k_j,u_j,v_j$. Assume $m\ge3$ and all edge inputs
\[
             g_e=(x_e+u_i)(x_e+v_i)/k_i
\]
are integers. We show that every $u_i$ must be $1$ or $-1$, so the paired linear factors coincide.

Fix an odd prime $p$, and set $a_i=|\nu_p(u_i)|$. If $a_i>0$ then $\nu_p(k_i)=-a_i$. Integrality of $g_e$ requires $\nu_p(x_e)\ge-a_i$ in every case. Indeed, below that threshold both linear factors have valuation $\nu_p(x_e)$ and the quotient has negative valuation. Suppose $a_j=d>0$ is maximal. Switching letter $0$ to $k_j$ on any other direction $i$ changes $x_e$ by a number of valuation $-d$, so $a_i=d$ as well.

Now $p^d x_e$ is integral at $p$. Multiplying both numerator factors by $p^d$ shows that one of them must vanish modulo $p$ after this scaling, since $p^{2d}k_i$ has valuation $d$. Hence $p^d x_e$ belongs to at most two residue classes. But varying two frozen positions between $0$ and their $k_j$ gives a translate of $\{0,s,t',s+t'\}$ with $s,t'$ nonzero modulo $p$. This set has at least three elements for odd $p$, a contradiction.

Thus all $u_i$ are units at every odd prime. If an odd prime divides $k_i$, integrality forces $x_e$ to equal $-u_i$ or $-v_i$ modulo that prime. Varying two other positions between $0$ and $u_j$ gives the same contradiction. Consequently $u_i=\pm2^z$ and $k_i$ has no odd prime in its numerator or denominator. For $|z|\ge1$ the absolute numerator of $k_i$ in lowest terms is $2^{2|z|}\mp 2^{|z|}+1$, an odd integer greater than one. This leaves $u_i=\pm1$, as claimed. In fact $u_i=-1$ is excluded by $k_i=-3$.

This rules out a nondegenerate full grid of this form at $A=1$. It does not restrict individual solutions or constructions using a proper subset of the edges.
\subsection{Exact local conditions and a private-vertex obstruction}\label{sec:private}
If we keep only some edges, we must also ask how often a vertex can be reused. A prime that forces a vertex to occur on just one edge leaves enough freedom to defeat a universal covering. The following local test identifies such vertices from their denominators.
Write $u=R/S$ in lowest terms with $R,S>0$, and let
\[
      M=RS,\qquad K=R^2-RS+S^2,\qquad k=K/M .
\]
Here $\gcd(M,K)=1$ and $M\le K$. Use two quadratic vertices $x,y=x+k$ and two linear vertices $w=x+u,z=x+1/u$. Vertices of different types are counted separately. For rational $r$ let $\operatorname{den}(r)$ be its positive reduced denominator.

\begin{lemma}\label{local}
The value $g(x)$ in \eqref{basic} is integral precisely when
\begin{enumerate}
\item the denominator of $x$ is supported on primes of $M$, and at every $p\mid M$ at least one of $x,y$ is integral at $p$,
\item $F(x)\equiv0\pmod K$, interpreting denominators by inversion.
\end{enumerate}
For every such edge,
\[
 \operatorname{den}(x)\operatorname{den}(y)
  =\operatorname{den}(w)\operatorname{den}(z)=M,
\]
with coprime factors in each pair. At a prime $p\mid M$ precisely two of the four vertices are nonintegral at $p$, one of each type. Their classes in $\Q_p/\Z_p$ coincide and are either $k$ or $-k$.
\end{lemma}
\begin{proof}
The identities $kg(x)=x(y+1)+1=wz$ give the local test. At $p\mid M$, write $a=\nu_p(M)$. If $x,y$ both have poles then the sum of their valuations is less than $-a$, since $y-x$ has valuation $-a$. This makes $g(x)$ nonintegral. If one is integral, the other has valuation $-a$ and $x(y+1)+1$ has valuation at least $-a$. Since just one of $u,1/u$ has a pole, the claim about the other two vertices follows by addition. At $p\nmid M$ both $u,1/u$ are units, so any pole of $x$ would make $g(x)$ nonintegral. For integral $x$ the remaining condition is exactly $k\mid F(x)$ locally, which is equivalent to the second requirement.
\end{proof}

\begin{proposition}\label{private}
Suppose a prime $p$ divides every direction denominator $M_i$, and the pairs of classes $\{\pm k_i\}$ in $\Q_p/\Z_p$ are disjoint across directions. In a family of integral edges in which the base of an edge of direction $i$ determines the edge, each edge has two vertices used by no other edge of the same type, provided $p$ is odd.
\end{proposition}
\begin{proof}
The two vertices with poles identify the direction by Lemma~\ref{local}. Within that direction the classes $k_i$ and $-k_i$ are different at the odd prime. The class determines whether $x$ or $y$ has the pole and thus also which linear vertex has the pole. The value and type of either vertex therefore recover the base and the edge.
\end{proof}

For example take $u_i=q\prod_j P_j/P_i^2$ with distinct primes $P_i$ and a prime $q>2\max_i P_i^2$. These are the parameters used for $F$ in the scaled construction of Section~\ref{sec:grid}, with $q$ taken large. At $q$, the class of $k_i$ is that of $P_i^2/(q\prod_j P_j)$. The hypothesis holds for $p=q$. After duplicate geometric edges are removed, every nonempty subfamily at scale one therefore has at least twice as many typed vertices as edges. For a covering test with a choice of at least two labels per vertex, one can first fix the nonprivate labels arbitrarily and then avoid each edge equation at its private vertex.

\subsection{A uniform upper bound for the number of integral edges}\label{sec:gridcount}
The previous obstruction uses a common prime separating the directions. We next prove a quantitative restriction for arbitrary positive rational directions. We count choices of words before identifying any coincident rational vertices.

\lead{Proof of Theorem~\ref{grid}}
Fix a direction $i$, put $n=m-1$, and choose the frozen letters independently and uniformly. In terms of independent fair bits $B_j,C_j$ the base is
\[
       x(B,C)=t+\sum_{j\ne i}(u_j B_j+v_j C_j-B_jC_j).
\]
The four bit pairs $00,10,01,11$ encode $0,u_j,v_j,k_j$, respectively. Write $M,K$ for the integers in Lemma~\ref{local} for direction $i$. We show that the probability of an integral input is $O(n^{-1/2})$ uniformly. We can assume $n$ sufficiently large. For small $K$ we use the first condition of the lemma to restrict $x\bmod1$. For large $K$ we use the second condition at four corners of a rectangle in the two sets of bits. The alternating sum cancels the rational linear terms, leaving a small integer.

\subsubsection{Small moduli}
Suppose $K\le20m^5$. Modulo one the mixed term vanishes. From each coordinate retain the bit with coefficient $a_j=\min(u_j,v_j)$, conditioning on the other bits. The residues of $a_j$ modulo one are distinct since $0<a_j\le1$ and the directions are distinct up to inversion. In the finite cyclic subgroup of $\Q/\Z$ generated by these residues, Fourier inversion bounds every point probability by
$\EE_\chi\prod_j |(1+\chi(a_j))/2|$, with uniform average over characters. Orthogonality gives $\EE_\chi|\sum_j\chi(a_j)|^2=n$. The proportion with $\sum_j\Re\chi(a_j)>n/2$ is at most $4/n$. On the rest, $|(1+z)/2|\le\exp(-(1-\Re z)/4)$ for $|z|=1$ gives the bound $e^{-n/8}$ for the product. Thus each residue has probability $O(1/n)$.

By Lemma~\ref{local} there are at most $2^{\omega(M)}$ possible residues for $x\bmod1$, selecting the principal part of $0$ or $-k_i$ at each prime of $M$. Since $2^{\omega(M)}\ll M^{1/10}$ by separating the primes up to $2^{10}$, the desired estimate follows from $M\le K$.

\subsubsection{Large moduli and a rectangle constraint}
Now $K>20m^5$. Call a pair $(B,C)$ good if $g_i(x(B,C))$ is integral. At any four good corners $(B,C),(B',C),(B,C'),(B',C')$ the alternating sum of their base values is the integer
\[
                 D=-(B-B')\cdot(C-C').
\]
Modulo every $p^a\parallel K$ each value is a root of $F$. For $p\ne3$ these roots are simple, with at most two lifts, and the square of their difference is $-3$ if there are two. Here $K$ is odd. For $p=3$ one has $a=1$ when $3\mid K$, by writing $K=(R+S)^2-3RS$ and using coprimality. There is only one root modulo $3$. The alternating sum is zero or, up to sign, one or two times a root difference at each prime power. Hence
\[
                         K\mid D(D^2+3)(D^2+12).
\]
Since $|D|\le n$, this forces $D=0$.

\subsubsection{Amplifying the rectangle constraint}
Let $\delta$ be the good density, $h=\lceil\log n\rceil$ and $d=h-1$. Sample $h$ independent rows and $h$ independent columns, all uniformly and with replacement. The probability that all $h^2$ corners are good is at least $\delta^{h^2}$. Indeed, condition on the rows, take the $h$-th power of the common neighbor density and use Jensen's inequality. The mean common neighbor density is at least $\delta^h$ by a second application to column degrees.

For this event it is necessary that all $(B_i-B_1)\cdot(C_j-C_1)=0$, $2\le i,j\le h$, where indices now denote sampled vectors. At one coordinate write $U=(b_2-b_1,\ldots,b_h-b_1)$ for the vector of bit differences and $V$ for an independent copy. The condition is that the sum of $n$ independent matrices $UV^\top$ vanish. Put $e(z)=\exp(2\pi\mathrm i z)$ and $\phi(\Theta)=\EE e(U^\top\Theta V)$ for $\Theta\in[-1/2,1/2]^{d\times d}$. By Fourier inversion the probability is at most $\int |\phi(\Theta)|^n\,d\Theta$. Conditioning on $U$ and the first bit of the column vector gives
\[
        |\phi(\Theta)|\le\EE_U\prod_j|\cos(\pi(\Theta^\top U)_j)|.
\]
Write $\|\cdot\|_F$ for the Frobenius norm. If $\|\Theta\|_F\le1/(2\sqrt d)$, then $\|\Theta^\top U\|_2\le1/2$. The product is bounded by $1-c\|\Theta^\top U\|_2^2$ for an absolute $c>0$, by the Gaussian upper bound on each cosine in this range. Since $\EE UU^\top=(I+\mathbf 1\mathbf 1^\top)/4$, it follows that $|\phi(\Theta)|\le\exp(-c'\|\Theta\|_F^2)$.

Outside this ball, some column $\theta$ satisfies $\|\theta\|_2>1/(2d)$. Using $1-|\cos(\pi x)|\ge(1-\cos(2\pi x))/4$ and the characteristic function of the independent bits gives
\[
  1-\EE|\cos(\pi\theta\cdot U)|
     \ge \tfrac14\big(1-\prod_j|\cos(\pi\theta_j)|\big)\gg d^{-2}.
\]
Here $|\theta_j|\le1/2$. Integrating the two bounds, with absolute constants, yields
\[
        \delta^{h^2}\le (C/\sqrt n)^{d^2}+\exp(-c n/d^2).
\]
Taking $h^2$-th roots gives $\delta\ll n^{-1/2}$, since $d^2/h^2=1-O(1/\log n)$. Summing over $i$ proves Theorem~\ref{grid}.

\subsubsection{What this rules out}
Consider the earlier covering requirement with $N=4^m$, $H=\lceil m^{3/4}\rceil$, two integer variables $l_\sigma,h_\sigma$ in a common interval of radius $H$ at each word, and permission to leave at most $N/100$ words blank. The required hit on an edge is
\[
 b_e+l_{e(u)}+l_{e(v)}=h_{e(0)}+h_{e(k)} .
\]
Here $e(w)$ denotes the word obtained by inserting letter $w$ on the edge. For sufficiently large $m$ and any edge labels there is an assignment avoiding all such hits on all integral edges. Mark as blank every word of degree exceeding $400$ times the mean degree, treating the edgeless case separately. By Theorem~\ref{grid} the remaining maximum degree is $O(\sqrt m)$. Assign the remaining words one at a time. When a word completes an edge, that edge forbids just one value of one variable. There are more available integers than completed edges, so the greedy choice always succeeds. The same argument works with any subset containing a fixed positive fraction of the original words and the corresponding allowance for blanks. This only disproves the stated universal covering requirement. It does not show that the avoiding assignments occur arithmetically.

\par\Needspace{10\baselineskip}
\subsection{A compressed construction and its remaining congruence}\label{sec:cross}
In Section~\ref{sec:gridcount} different words could carry different counts even when they represented the same rational argument. Arithmetically, identical factors have identical counts. We now dispense with the word grid and identify equal rational vertices of the same type. Every edge uses two quadratic vertices $x,y$ and two linear vertices $w,z$ as in Lemma~\ref{local}. An integer translation $t$ adds $t$ to all four. There is a large difference between passing the tests at the denominator primes of the vertices and passing the full test at one common translation.

\lead{Proof of Theorem~\ref{cross}}
We construct a family with $E/V\ge(\log T)^{0.65}$ and then bound the number of integral edges at an arbitrary common integer translation.

\subsubsection{Crossed denominators}
Take pairwise coprime squarefree integers $a,b,c,d$ in $(T,2T]$. Set
\[
 R=ab,\quad S=cd,\quad u=R/S,\quad v=S/R,\quad K=R^2-RS+S^2.
\]
Choose the unique rational $0\le x<1$ with denominator $ac$ that is congruent to $-k$ modulo $\Z_p$ at $p\mid ac$ and is integral at all other primes. Here $k=K/(RS)$. This prescription is possible by the Chinese remainder theorem since the denominators are squarefree. Then
\[
\begin{array}{c|cccc}
\text{vertex}&x&y=x+k&w=x+u&z=x+v\\ \hline
\text{denominator}&ac&bd&ad&bc .
\end{array}
\]
For instance at $p\mid a$ the pole of $x$ is cancelled by $v$, and at $p\mid c$ it is cancelled by $u$. Each edge already passes the first condition of Lemma~\ref{local}. At the remaining primes dividing $K$, the condition on $t$ is
\begin{equation}\label{lasttest}
                       F(x+t)\equiv0\pmod K.
\end{equation}
One solution is $t\equiv-x-u\bmod K$ because $F(-u)=K/S^2$. Thus a separate integer translate exists for each edge. Ordered tuples give distinct ordered edges, since the four denominators recover the four integers by taking pairwise gcds. Forgetting the order of the linear vertices costs at most a factor two. We keep only one orientation of any duplicated edge.

\subsubsection{Selecting many tuples}
The four denominators in the table each contain two entries of the tuple. Requiring unusually many prime factors in each entry costs us some tuples, but it restricts the possible denominators even more. We quantify the gain by comparing the cost for four entries with the cost for one denominator. We also keep the number of prime factors of $K$ small to bound the number of roots in \eqref{lasttest}.

Put $L=\log\log T$, $s=\lfloor(5/2)L\rfloor$, $z_0=T^{1/L^3}$ and $y_0=\exp((\log T)^{1/5})$. Write $I(r)=r\log r-r+1$. We claim that there are at least
\begin{equation}\label{countquad}
                  T^4(\log T)^{-4I(5/2)-1/5-o(1)}
\end{equation}
tuples as above satisfying
\begin{align}
 &\text{each entry has exactly $s$ prime factors at most $z_0$},\notag\\
 &\omega(abcd)\le 4s+L/10,\quad
   p\mid K\Longrightarrow p>y_0,\quad \omega(K)\le 5L/4 . \label{tupleconds}
\end{align}

Choose four disjoint sets of $s$ primes each in $(D,z_0]$, with $D$ a large fixed constant, and let their products be $A_1,\ldots,A_4$. Write the four entries as $A_j n_j$ with $T/A_j<n_j\le2T/A_j$. All $A_j\le T^{O(1/L^2)}$. Let $V_0=T^4/\prod_j A_j$. Forbid any $p\le z_0$ dividing $n_1n_2n_3n_4$, and also forbid any $p\le y_0$ dividing $K$. The joint proportion retained in the residue space modulo $p\le z_0$ is
\begin{equation}\label{localprod}
 (1-1/p)^4\begin{cases}
 1-\rho(p)/(p-1),&p\le y_0,\ p\nmid A_1A_2A_3A_4,\\
 1,&\text{otherwise},
 \end{cases}
\end{equation}
where $\rho(p)$ is the number of roots of $X^2-X+1$ among units. Indeed in the first case $R/S$ is uniform on units, and if $p$ divides some $A_j$ then exactly one of $R,S$ vanishes on the allowed classes. We have $\rho(2)=0$, $\rho(3)=1$ and for $p>3$ it is $2$ or $0$ according as $p\equiv1$ or $2\bmod 3$. By Mertens' theorem in progressions \cite{williams}, the product $V_1$ of \eqref{localprod} is
\[
                 V_1\gg(\log z_0)^{-4}(\log y_0)^{-1}.
\]

\par\Needspace{6\baselineskip}
\lead{Uniform counting in the box}
The number of survivors is $(1+o(1))V_0V_1$, uniformly in the $A_j$. We include details to justify also the first moments below. The sum of the forbidden densities is at most $10L$ for large $T$. Truncate inclusion--exclusion at consecutive even and odd orders around $1000L$. In the independent residue model the gap is at most $(10L)^h/h!$ at order $h=1000L+O(1)$, hence $o((\log T)^{-100})$. The moduli are at most $z_0^{1000L+2}=T^{o(1)}$. For any set of residues in four variables modulo $d$ with model density $\alpha$, the actual count is
\[
         V_0\alpha(1+O(d/\min_j(T/A_j)))
\]
by counting each variable in its class. Summing the errors is harmless since the sum of all model densities in the expansion is at most $\exp(10L)$, and the residue models multiply by the Chinese remainder theorem. The same argument allows one additional event modulo a prime $p\le T^{1/8}$. Remove its own sieve condition if present and impose the event together with that condition. The modulus is now at most $T^{1/8+o(1)}$, and both model main terms and errors contain the additional local density. Thus for a uniform survivor the probability of the event is its conditional local density times $1+o(1)$ uniformly, including zero densities.

For $y_0<p\le z_0$ the conditional probability of $p\mid K$ in the model is at most $\rho(p)/(p-1)$. For $z_0<p\le T^{1/8}$ it is at most $\rho(p)/(p-1)+O(p^{-2})$, since simultaneous vanishing of $R,S$ costs $O(p^{-2})$. Larger primes contribute $O(1)$ factors as $K\ll T^4$. Mertens' theorem therefore gives
\[
              \EE \omega(K)\le(4/5+o(1))L .
\]
The expected total number of distinct primes in the $n_j$ is $O(\log L)$ by summing $1/p$ for $z_0<p\le T^{1/8}$ and bounding the rest by size. Markov's inequality leaves a positive fraction satisfying both bounds in \eqref{tupleconds}, since $(4/5)/(5/4)<1$.

Finally, repeated prime factors or common prime divisors of the $n_j$ cost $O(V_0/z_0)$ in the original box. Indeed a repeated prime $p>z_0$ in one variable costs $O(V_0/p^2)$ by counting multiples up to twice the side length. The same holds for a common prime of two variables. This loss is $o(V_0V_1)$.

\lead{Summing over the sets}
The sum of $1/\prod A_j$ over the disjoint choices is at least
\[
               \frac12\frac{(\sum_{D<p\le z_0}1/p)^{4s}}{(s!)^4}.
\]
To see this, draw $4s$ primes independently with probabilities proportional to $1/p$. The collision probability is at most $\binom{4s}2\sum_{p>D}p^{-2}/(\sum_{D<p\le z_0}1/p)^2<1/2$ upon fixing $D$ sufficiently large. The denominator sum before squaring is $L-3\log L+O_D(1)$. Each surviving tuple determines the four sets uniquely. Stirling's formula and the lower bound for $V_1$ now give \eqref{countquad}.

\subsubsection{Counts before and after the remaining test}
For every integer $j\ge1$,
\[
 \sum_{h\le U}j^{\omega(h)}
  \le U\prod_{p\le U}(1+(j-1)/p)\ll_j U(\log U)^{j-1}
\]
by expanding in squarefree divisors. Each vertex lies in a bounded real interval, with denominator at most $4T^2$ and at least $2s$ distinct prime factors in that denominator. The same conditions on size and prime count hold for $R,S$. The last bound with $j=5$ shows that the number of possible denominators is $\ll T^2(\log T)^{-I(5)}$. Thus
\[
            V\ll T^4(\log T)^{-I(5)},\qquad
            E/V\ge(\log T)^{I(5)-4I(5/2)-1/5-o(1)}.
\]
The exponent before the error exceeds $0.68$.

For a lower bound on $V$, fix a base $x=h/(ac)$ in lowest terms and a decomposition of its denominator into $a,c$. The denominator identities require
\[
              hb+c^2d\equiv0\bmod a,\qquad
              hd+a^2b\equiv0\bmod c .
\]
Two candidate pairs $(b,d),(b',d')$ therefore have $ac\mid bd'-b'd$. Distinct reduced ratios $b/d$ are separated by at least $ac/(dd')\ge1/4$ and all lie in $[1/2,2]$. This gives $O(1)$ choices per decomposition. There are at most $2^{\omega(ac)}\le 2^{2s+L/10}$ decompositions. Hence
\[
               V\gg E\,2^{-2s-L/10}
                 \ge T^4(\log T)^{-4I(5/2)-1/5-5.1\log2-o(1)} .
\]

Fix an integer translation $t$ and a pair $R,S$. There are at most $2^{\omega(K)}$ roots in \eqref{lasttest}, by the local analysis above. Two distinct bases giving the same root have nonzero difference with numerator divisible by $K$ and denominator at most $16T^4$. Since $K\ge RS>T^4$, their distance is at least $1/16$. Thus at most $O(1)$ such bases lie in $[0,1)$ per root. For fixed $R,S,x$ the decomposition is unique, as $a=\gcd(R,\operatorname{den}(x))$ and $c=\gcd(S,\operatorname{den}(x))$. Counting possible $R,S$ by the same bound with $j=5$ gives
\[
 E(t)\ll T^4(\log T)^{-2I(5)+(5/4)\log2}.
\]
The exponents of the reciprocal logarithms for this upper bound and the lower bound for $V$ are respectively greater than $7.22$ and less than $6.90$ for large $T$. This proves Theorem~\ref{cross}. The loss arises even though every prime in the remaining modulus $K$ is large.

\subsection{The covering requirement on a smaller set of vertices}\label{sec:threshold}
We now derive the covering threshold used in Theorem~\ref{crit}. A general family can have vertices of widely different degrees. A few exceptional vertices could meet every edge, so the argument of Lemma~\ref{lem:cover} may lose all edges when those vertices are discarded. We test the difference of counts on each edge directly.

Consider any finite configuration of $E$ edges on $V$ typed vertices, with one integer per vertex. For an edge $e$, let $D_e$ be the sum at the two linear vertices minus the sum at the two quadratic vertices. Let $r$ be the rank over $\Q$ of the $E$ rows defining these linear combinations. We will allow arbitrary integer values at the vertices. To control the number of possible tests, it suffices to record the differences on an independent set of rows.

\begin{lemma}\label{cover}
Let $H\ge1$ be an integer. If
\[
  \exp\left(-\frac{0.9E}{2H+1}\right)
    \sum_{j=0}^r\binom Ej(2H+1)^j<1,
\]
then labels $b_e\in[-H,H]\cap\Z$ can be assigned in advance so that for every integer assignment with at least $0.9E$ of the $D_e$ in this interval, some such edge has $D_e+b_e=0$.
\end{lemma}
\begin{proof}
Choose the labels independently and uniformly. Given an assignment take a maximal independent subset of the rows whose values are in range. Record just the indices of these rows and their values. This determines the value on every row in their span and all rows outside the span are out of range. The sum in the hypothesis bounds the number of records. Each record with at least $0.9E$ eligible edges has failure probability at most the displayed exponential. Apply the union bound.
\end{proof}

To see the size required of the family, put $q=2H+1$ and $R=E/V\ge1$. As $r\le V$, substituting $x=1/(Rq)$ in the binomial expansion gives
\[
  \sum_{j=0}^r\binom Ej q^j\le x^{-V}(1+qx)^E\le(\mathrm e Rq)^V .
\]
Consequently $0.9R/q>\log(\mathrm e Rq)$ suffices. With $H=\lceil C_1\sqrt{\log(2V)}\rceil$, this holds for $R\ge C_2\sqrt{\log(2V)}\log\log(3V)$, for $C_2$ sufficiently large in terms of $C_1$. Indeed the difference of the two sides increases with $R$ for $R>q/0.9$. The family of Theorem~\ref{cross} meets this size condition before the last integrality test, since $\log V\sim 4\log T$. This observation alone does not implement the labels by prime valuations.
\lead{Arithmetic relevance of the width}
Suppose a construction leaves squarefree, pairwise coprime residual factors $G_v$ at the vertices on a sifted set, and that the fixed parts yield exactly $2^{b_e}$ for the ratio on each edge. If the counts $c_v=\omega(|G_v|)$ have a common center $\mu$ and $\EE (c_v-\mu)^2\le C\log(2V)$ uniformly, then $\EE D_e^2\le16C\log(2V)$ by Cauchy--Schwarz. Indeed the common center cancels in $D_e=c_w+c_z-c_x-c_y$. For $H$ sufficiently large as above, the expected number of out-of-range edges is at most $E/20$. At least half of the sifted set then meets the premise of Lemma~\ref{cover}. This argument uses no independence among vertex counts. Estimate~\eqref{eq:singlemoment} in Section~\ref{sec:variance} supplies the required bound for a fixed list of the appropriate polynomials.

\subsection{Using the integrality moduli to implement the labels}\label{sec:impl}
We give a sufficient condition involving only a finite list of rational edges. In particular there is no hypothesis about the distribution of prime factors of the eventual polynomial values. We have not established the existence of a list meeting these conditions.

Use the notation of Lemma~\ref{local}, and for each typed vertex $r$ of denominator $d_r$ use the corresponding primitive integer polynomial
\[
                  L_r(t)=d_r(t+r),\qquad
                  Q_r(t)=d_r^2 F(t+r).
\]
Count distinct vertices of the same type just once. Require the first, denominator condition of Lemma~\ref{local} for each edge. Its two pairs of denominators then have product $RS$ by the same local proof, independently of the test modulo $K$. In particular with $n_e(t)=g_e(t+x)$,
\begin{equation}\label{primitive}
            n_e(t)=L_w(t)L_z(t)/K_e,\qquad
            F(n_e(t))=Q_x(t)Q_y(t)/K_e^2 .
\end{equation}

\lead{Proof of Theorem~\ref{crit}}
Fix the family and $W$ in the statement. Once the remaining vertex factors are squarefree and pairwise coprime, we want the ratio on a retained edge to be $2^{b_e+D_e}$, with $b_e$ chosen by Lemma~\ref{cover}. The primes of $K_e$ have two roles. They make \eqref{primitive} integral and they allow us to adjust the exponent on edge $e$. Each such prime contributes a factor of $2$ by default. Since we have to use every prime of $K_e$ for integrality, it is economical to aim first for $2^{B_0+b_e}$ with the same even offset $B_0$ on every retained edge. We will absorb $2^{B_0}$ by increasing the fixed divisor count at each of the two quadratic vertices by a factor of $2^{B_0/2}$.

To see why the adjustments can be made independently, recall that $x<y$ and $w,z$ can be interchanged without changing an edge. The quadratic pair determines the entire edge, since $y-x=k$ determines $\{u,1/u\}$.

\subsubsection{The correction at one prime}
For a fixed prime $p$ use $\tau_p(m)=1+\nu_p(m)$ on nonzero integers. Compare $\tau_p(n_e)/\tau_p(F(n_e))$ with the vertex expression
\[
             \frac{\tau_p(L_w)\tau_p(L_z)}
                  {\tau_p(Q_x)\tau_p(Q_y)}.
\]
Call their quotient the correction. At a prime $p\mid K_e$ use the ordering in the theorem. The three roots in the second hypothesis are simple, since $p\nmid 6RS$. At $t=-w$ the two quadratic values have valuation exactly one, by $F(-u)=K_e/S^2$ and $F(1/u-1)=K_e/R^2$, interchanging $R,S$ when needed. The two quadratic roots in the chosen class are distinct modulo $p^2$, since $y-x$ has valuation one and the common root of $F$ modulo $p$ in the translated argument is simple. Thus the three lifts are pairwise distinct.

For any integer $j\ge1$ we may prescribe either of the following patterns by a congruence on $t$.
\[
\begin{array}{c|cc|c}
(\nu_p(L_w),\nu_p(Q_x),\nu_p(Q_y)) & \nu_p(n_e)&\nu_p(F(n_e))&
 \text{correction}\\ \hline
 (j,1,1)&j-1&0&4j/(j+1)\\
 (1,j,1)&0&j-1&(j+1)/j
\end{array}
\]
For $j=1$ avoid the three lifts, possible as $p\ge5$. For $j>1$ lift the selected simple root to exact valuation $j$. Equation~\eqref{primitive} gives the table. On any other edge the correction is one, since no other edge contains both quadratic vertices, at most one linear vertex vanishes, and its modulus is prime to $p$.

Put $\delta_j=2j/(j+1)$. Relative to the baseline $2$, one prime provides $\delta_j$ or $\delta_j^{-1}$, with $\delta_1=1$. Two primes suffice for either $2$ or $1/2$ because $\delta_2\delta_3=2$. This flexibility also removes the correction from any ordinary prime dividing two factors on the same side. For valuations $a\ge b\ge0$ the required multiplier or its inverse follows from
\[
          \frac{(a+1)(b+1)}{a+b+1}
           =\prod_{i=1}^b \frac{\delta_{a+i}}{\delta_i}.
\]
Its cost is at most $2b$ primes. This observation avoids any assumption that all vertices can simultaneously avoid small prime divisors.

\subsubsection{The budget for a typical edge}
At each $p\le4V$ outside the $K_e$ choose $t$ independently with uniform $p$-adic distribution. For each vertex polynomial $P$, $\EE\nu_p(P(t))\ll 1/p$ with an absolute constant. Indeed at denominator primes the polynomial is a unit, and otherwise the roots are simple except possibly for $F$ at $3$, where no root lifts to modulus $9$. For an edge let $S_e$ be the sum over these primes of the minima of the valuations in each of its two pairs, adding the two sides. Then $\EE S_e\ll\log\log(3V)$. Fix a choice with the average over all edges at most this bound and all valuations finite. They can be fixed by finite congruences. Retain at least $0.95E$ edges with $S_e\ll\log\log(3V)$ by Markov's inequality. We keep the vertex list and the integrality conditions for all edges.

Write $H=\lceil C_1\sqrt{\log(2V)}\rceil$, with $C_1$ a sufficiently large absolute constant as justified below. Lemma~\ref{cover} supplies labels $|b_e|\le H$ on the retained edges for sufficiently large $C$. Set $B_0$ equal to a nearest even integer to $4W/3$. On a retained edge put $w_e=\omega(K_e)$. From the $w_e$ baseline factors of two, change the product to $2^{B_0+b_e}$ and cancel the ordinary corrections. The number of required primes is at most
\[
                2|B_0-w_e|+2H+2S_e\le w_e.
\]
Indeed $w_e-2|B_0-w_e|\ge W/3-2$ throughout the stipulated interval. Use the baseline on unused primes and on discarded edges. All the prescribed congruences are compatible by the Chinese remainder theorem. In particular they give a single translation making every input integral.

\subsubsection{Normalizing the vertex factors}
Include all remaining primes dividing any vertex denominator, leading coefficient, quadratic discriminant or pairwise resultant of the polynomials. These resultants are nonzero because different shifts of $F$ are distinct irreducible quadratics. At each newly included prime, which exceeds $4V$, choose $t$ so that no polynomial vanishes modulo that prime. This is possible by the bound of $2V$ on the total number of roots. For each vertex $r$ let $A_r$ be the fixed part of its polynomial value supported on the primes already treated.

Choose an integer $J$ divisible by every $\tau(A_r)$. At one fresh prime per vertex arrange that the new fixed parts have divisor counts
\[
                  J\ \text{on linear vertices},\qquad
                  J2^{B_0/2}\ \text{on quadratic vertices}.
\]
Each target is divisible by the previous divisor count. Impose valuation equal to this quotient minus one at a new sufficiently large prime, using a simple root and avoiding the other vertices. For a quadratic vertex take a prime $1\bmod 3$, at which $F$ has a root by the existence of a nontrivial cube root of unity. For a zero desired valuation avoid every root. These steps are possible by Dirichlet's theorem and the exclusion of resultant primes. The new primes have correction one.

Write the resulting progression as $t=t_0+Ms$ with sufficiently high prime powers in $M$. For each vertex divide its polynomial by its final fixed part to obtain an integer polynomial $G_r(s)$. The coefficients are integral because the fixed part divides the constant term and $M$. All values are units at primes dividing $M$. Different residual polynomials are coprime in value, since all resultant primes were included. For large positive $s$ at which every $G_r(s)$ is squarefree, let $c_r=\omega(G_r(s))$. The preceding computation proves on every retained edge that
\[
 \frac{\tau(n_e(t))}{\tau(F(n_e(t)))}
             =2^{b_e+c_w+c_z-c_x-c_y}.
\]

\subsubsection{Counting parameters}
Use Lemma~\ref{sieve} and the moment argument of Section~\ref{sec:variance} with $L=2V$, $z=Y^{1/L^4}$ and $\mu=4\log L-\log 10$. There are $V$ residual polynomials and at most $2V$ forbidden roots at a prime. The hypotheses hold since the values are units at every prime up to $4V$ and the roots at other primes outside the progression modulus are simple and disjoint. The sifted set in $Y<s\le2Y$ has size $\gg_{\rm family}Y/(\log Y)^V$. On this set we use $c_r=\omega(G_r(s))$ even before excluding squares. The individual estimate~\eqref{eq:singlemoment} gives
\[
                  \EE(c_r-\mu)^2\ll 1+\log L
\]
uniformly in $r$, with absolute implied constant for all sufficiently large $Y$ in terms of the family. By \eqref{squaretail}, the number of parameters to discard for prime squares is $O_{\rm family}(Y/z+Y^{2/3})$. This is negligible for fixed $V$. We apply the second moment estimate to edges, since a small fraction of exceptional vertices might otherwise meet every edge.
The variance argument following Lemma~\ref{cover} now applies to the retained edges. At least a fixed positive fraction of sifted parameters yield a hit with squarefree values. Each residual value has at most $3L^4$ prime factors by size, so the common divisor count is bounded in terms of the family. Finally each edge gives an eventually increasing quadratic input of size $O_{\rm family}(Y^2)$ and there are finitely many edges. Taking $Y=c\sqrt X$ for sufficiently small $c>0$ proves Theorem~\ref{crit} with $\kappa=L$.\hfill$\square$

\lead{A check on the two edges of Section~\ref{sec:sign}}
The seven vertex polynomials for these two edges, in order, are
\[
           t+6,\quad 6t+1,\quad 2t+11,\quad 3t+14,\quad F(t),\quad F(t+4),\quad Q(t).
\]
At $t=-6$ modulo $31$ and $t=5$ modulo $7$ the respective residue lists are
\[
               (0,27,30,27,0,3,0),\qquad (4,3,0,1,3,0,0).
\]
Thus each modulus has the required local separation. The family has $E=2$, $V=7$ and only one prime per modulus. It illustrates the local calculation alone.

\lead{Scope of the criterion}
The modulus primes simultaneously enforce integrality and supply the local corrections in Theorem~\ref{crit}. The entire family of Theorem~\ref{cross} cannot meet its hypotheses. Indeed there $\log V\sim4\log T$ and $\omega(K)\le(5/4)\log\log T$. To use this same criterion on a subfamily of those edges, the number $V'$ of participating vertices would have to satisfy $\log V'\ll(\log\log T)^2$, in addition to the density and local requirements. This is only a necessary restriction for that particular application of the criterion.

\par\Needspace{12\baselineskip}
\subsection{The full assertion under Schinzel's Hypothesis H}\label{sec:H}
We now use Hypothesis H to prove the two results of Section~\ref{sec:conditionalresults}. We seek factorizations $n=AL(t)$ and $f(n)=BR(t)$ in which $\tau(A)=\tau(B)$. Simultaneous primality of $L(t),R(t)$ will then double the two fixed counts. The first argument constructs $A,B$ for an arbitrary irreducible quadratic. The second prescribes an even common value in the two basic examples.

\begin{proof}[Proof of Proposition~\ref{prop:conditional}]
Let $f(X)=aX^2+bX+c$ be as in the irreducible case of the proposition, so $c\Delta_f\ne0$.
Put $A=|c|^2\operatorname{rad}(6|c|)$ and $k=2^{\omega(6|c|)}$. Then
$\tau(A)=k\tau(|c|)$, because at each $p\mid 6c$ we have $\nu_p(A)=2\nu_p(|c|)+1$. Choose a prime $q\nmid 6ac\Delta_f$ congruent to $1$ modulo $8|ac\Delta_f|$. The polynomial $f(Au)$ has a simple nonzero root modulo $q$ by quadratic reciprocity. Choose $u$ with $\nu_q(f(Au))=k-1$ by lifting. Define
\[
   L(t)=q^k t+u,\qquad B=|c|q^{k-1},\qquad R(t)=f(AL(t))/B .
\]
These are integral polynomials, since $|c|\mid A$ and the numerator has the prescribed valuation at $q$ with all nonconstant coefficients divisible by $q^k$. Both $L,R$ are irreducible over $\Q$ and have positive leading coefficients.

No prime divides $L(t)R(t)$ for all $t$. At $q$ both are units. At $p\mid 6c$ the strict inequality $\nu_p(A)>\nu_p(c)$ makes $R$ a unit, and we can choose $L$ a unit as well. At other primes $p\ge5$, the map $t\mapsto L(t)$ is bijective modulo $p$, and the polynomial $v f(Av)$ is nonzero modulo $p$ by its linear coefficient $c$. It has at most three roots.

Hypothesis H therefore gives infinitely many $t$ with $L(t),R(t)$ simultaneously prime. For large such $t$ the primes exceed $A,B$, so $n=AL(t)$ and $f(n)=BR(t)$ have divisor counts $2\tau(A)=2\tau(B)$, as claimed.
Together with Theorem~\ref{main} this proves Conjecture~\ref{conj} under Hypothesis H.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:smallH}]
Both polynomials take values strictly between $n^2$ and $(n+1)^2$ for $n\ge1$, so their divisor counts are even. Section~\ref{sec:least} excludes a recurring count of $2$ for $X^2+1$. For $X^2+X+1$, apply Hypothesis H to $t$ and $t^2+t+1$. Their product takes coprime values $3$ and $14$ at $1$ and $2$.

To obtain any prescribed $2(e+1)$ with $e\ge1$, use $(f,q)=(X^2+1,5)$ or $(X^2+X+1,7)$. In each case $2$ is a simple root of $f$ modulo $q$. Choose $u$ with $2^eu\equiv2\bmod q$ and $\nu_q(f(2^eu))=e$, by lifting. Put
\[
 L(t)=u+q^{e+1}t,\qquad R(t)=f(2^e L(t))/q^e .
\]
Both are integral and irreducible over $\Q$, with positive leading coefficients. At $q$ both are units. At $2$ the quadratic is odd and we may choose $L$ odd. At $3$ choose $2^e L(t)\equiv-1\bmod3$, since $f(-1)$ is $2$ or $1$. At every other prime the product is a nonzero polynomial of degree three and has fewer roots than residue classes. Hence Hypothesis H supplies infinitely many simultaneous prime values. With $n=2^e L(t)$ we have $f(n)=q^e R(t)$ and both counts are $2(e+1)$ for all sufficiently large such $t$.
\end{proof}
\clearpage
\endgroup
\running{Conclusions}
\section{What remains for the proposed criterion}\label{sec:end}
We collect the conclusions by hypothesis and identify three fixed polynomials for which a proof of unconditional infinitude would require a further step.

\begin{center}
\tabletitle{summary}{The scope of the results}
\small\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.32\linewidth}Y l@{}}
\toprule
Input or question & Conclusion & Reference\\
\midrule
Distinct-root linear forms & Simultaneous equalities and ratios & \cite{zheng}\\
$f(0)=0$ in degree two & At most one solution & \S\ref{sec:zero}\\
Two distinct rational roots, $c\ne0$ & Every positive rational ratio recurs & \S\ref{sec:split}\\
Repeated nonzero root & Equality and a classification of recurring ratios & Thm.~\ref{rr:more}\\
$an^2+c$, $c\ne0$ & Every positive rational ratio recurs & Thm.~\ref{quantitative}\\
Irreducible mixed dilations & Every ratio for specified infinite families of coefficients & Thm.~\ref{thm:scaled}\\
Four small coefficients & At least one fixed pair $(A,d)$ works & Prop.~\ref{prop:four}\\
Fixed irreducible quadratic & Four possible ratios on a sifted set & Prop.~\ref{prop:near}\\
$n^2+n+1$ & Both parities on squarefree inputs and outputs & Thm.~\ref{parity}\\
Substitutions of degrees $1$--$3$ & Finitely many classes for a fixed list in case V & Prop.~\ref{prop:obstruction}\\
Integral subfamilies & Density restrictions and a finite sufficient condition & Thms.~\ref{grid}, \ref{cross}, \ref{crit}\\
$X^2+1$, $X^2+X+1$ & All recurring counts under Hypothesis H & Cor.~\ref{cor:smallH}\\
All $c\ne0$ & Infinitude under Hypothesis H & Prop.~\ref{prop:conditional}, Thm.~\ref{main}\\
\bottomrule
\end{tabularx}
\end{center}

Three examples distinguish possible next steps.
\begin{enumerate}
\item \emph{The cyclotomic case $X^2+X+1$.}
The immediate question is whether the overlapping edges can be organized into a finite family meeting Theorem~\ref{crit}. After imposing a common translation one should count vertices actually used by the surviving edges. Theorem~\ref{cross} uses the original vertex set. Even on fewer vertices we must check both the density and the supply of primes described in Section~\ref{sec:gridstatements}.
\item \emph{The translate $X^2+2X+2$.}
Putting $m=n+1$ gives $\tau(m-1)=\tau(m^2+1)$. The cubic construction controls $\tau(m)$, so this example isolates the effect of translating just one of the two arguments.
\item \emph{The real quadratic case $X^2+X-1$.}
Here $4f(n)=(2n+1)^2-5$. The norm in $\Q(\sqrt5)$ gives a natural setting in which to ask whether multiplication by units can supply overlapping inputs while preserving the required coefficients. No such construction is assumed in any of our results.
\end{enumerate}

Even the first example calls for an additional argument. The current parity theorem leaves the size of the even difference uncontrolled, and the current criterion leaves the existence of the finite family unproved. The outstanding assertion is that \emph{each} integral quadratic of positive leading coefficient with $f(0)\ne0$ admits infinitely many exact equalities.

\clearpage
\appendix
\running{Coverings and sieve estimates}
\section{Finite coverings and sieve estimates}\label{sec:appendix}
This appendix proves the estimates used in Sections~\ref{sec:proofs}, \ref{sec:scales} and \ref{sec:partial}. Lemma~\ref{commoncover} chooses the labels. Lemmas~\ref{sieve} and \ref{concen} provide squarefree, coprime values with concentrated prime counts. Lemma~\ref{lem:prime} treats the extra prime parameter in the construction of the scales.

\subsection{Why a finite covering is useful}\label{sec:tools}
After forcing valuations at a finite set of primes, we are left with squarefree values of polynomials of degree at most two. A squarefree factor with $j$ distinct prime divisors contributes $2^j$ to its divisor count, or $3^j$ after squaring. A typical equality of ratios therefore reduces to a linear equation in the remaining counts. Many different inputs will use the same list of factors. We assign the fixed parts of the ratios so that every sufficiently concentrated list of counts solves at least one of the equations.

Fix $d\in\{3,4\}$ and let the $N=d^m$ vertices be words of length $m$ on an alphabet of size $d$. Each of the $mN/d$ edges is obtained by varying one letter and fixing the others. Every vertex is on $m$ edges. Set
\[
 L=10N,\qquad \mu=4\log L-\log 10,\qquad H=\lceil m^{3/4}\rceil .
\]
We take $m$ to be a sufficiently large even integer. A vertex is assigned an integer in an interval of length $O(H)$, or else is left blank. One extra common integer in an interval of length $O(H)$ may also be used.

\begin{lemma}[Finite covering]\label{commoncover}
For each edge let there be a nonempty list of at most $CH$ allowed integer labels. Suppose that for each assignment under consideration, at least $\eta mN$ edges have a specified successful label on their list, with $C,\eta>0$ absolute. Then there is a simultaneous choice of one label per edge that succeeds on some edge for every such assignment.
\end{lemma}
\begin{proof}
Choose the labels independently and uniformly on their lists. For each assignment the probability of failure is at most $\exp(-\eta mN/(CH))$. There are at most $(C'H)^{N+1}$ assignments, counting a blank as one choice. The union bound applies since $m/H$ grows faster than $\log H$. This argument never treats prime counts at different vertices as independent.
\end{proof}
\subsection{A block sieve with an auxiliary congruence}\label{sec:block}

We give the estimate used both to choose the auxiliary data and to count the final parameters. For primes $p\le z$ forbid $\rho(p)\le L$ residue classes, with $\rho(p)=0$ for $p\le 2L$. For fixed sufficiently large $L$ set
\[
 z=Y^{1/L^4},\quad g(p)=\rho(p)/p,\quad V(z)=\prod_{p\le z}(1-g(p)).
\]
\begin{lemma}\label{sieve}
For $Y<y\le2Y$ the number avoiding all forbidden classes and lying in one given class modulo $q$, where $q=1$ or a product of one or two distinct primes above $z$, is
\begin{equation}\label{estimate}
 \frac{Y}{q}V(z)(1+O(e^{-L}))+O(Y^{1/5}).
\end{equation}
The constants are absolute for $L$ sufficiently large, and $Y$ may be taken sufficiently large in terms of $L$.
\end{lemma}
\begin{proof}
Split the primes into blocks $z^{2^{-i-1}}<p\le z^{2^{-i}}$ for $i\ge0$, discarding empty blocks. Mertens' theorem gives $\sum_{p\text{ in block }i} g(p)\le c L$ on each block. Thus its product $V_i$ is at least $e^{-2cL}$ since $g(p)\le1/2$.

Write $I_i$ for the indicator of avoiding the block. Truncate inclusion--exclusion through order $k_i=2(L^2+i)$ for an upper bound $U_i$, and through order $k_i-1$ for a lower bound $D_i$. The Bonferroni inequalities and telescoping give
\[
 \prod_i U_i-\sum_i (U_i-D_i)\prod_{j\ne i}U_j
 \ \le\ \prod_i I_i\ \le\ \prod_i U_i.
\]
In a model with independent events at distinct primes, give the forbidden event at $p$ probability $g(p)$. Then $\EE I_i=V_i$ and
\[
 0\le\EE(U_i-D_i)\le (cL)^{k_i}/k_i!
       \le V_i e^{-L-i}
\]
for sufficiently large $L$, by $k!\ge(k/\mathrm e)^k$. In particular $1\le \EE U_i/V_i\le1+e^{-L-i}$. Independence gives $\EE\prod_i U_i=V(z)(1+O(e^{-L}))$. The subtracted sum has expectation at most $\EE(\prod_i U_i)\sum_i e^{-L-i}$, giving the matching lower bound.

Each term with squarefree modulus $d$ in either expansion has an actual count $Y\rho(d)/(qd)+O(\rho(d))$ by the Chinese remainder theorem, where $\rho(d)=\prod_{p\mid d}\rho(p)$. Its main term is precisely the model term times $Y/q$. Moreover,
\[
 d\le z^{\sum_{i\ge0}2^{-i}k_i}=z^{4L^2+4}\le Y^{1/20}.
\]
The coefficients are at most one in absolute value for each product, and there are $O(1+\llog Y)$ products. Since $\rho(d)\le d$, the total error is $O(Y^{1/5})$ uniformly in $q$. This proves \eqref{estimate}.
\end{proof}
\noindent In particular $V(z)\gg_L(\log Y)^{-L}$ by Mertens' theorem, using $\sum_{p>2L}g(p)^2=O_L(1)$.

\subsection{Concentration and square divisors}\label{sec:variance}
We need two forms of concentration. On a full grid we can discard a small fraction of the $N$ vertices. On two layers, or in a family where one vertex may meet many edges, such a discard could destroy every useful edge. We record the individual second moment in \eqref{eq:singlemoment} so that it can be applied directly to the vertices or edges being counted.

Let $F_1,\ldots,F_k\in\Z[y]$ be irreducible over $\Q$, of degrees one or two, with $k\le 2N+1$. At a finite set $S$ containing the primes up to $2L$, suppose each $F_i$ is a unit at all integer arguments. Outside $S$ assume that roots modulo $p$ are simple and disjoint between the factors. We require no bound on the coefficients.

\begin{lemma}[Concentration]\label{concen}
With the preceding data fixed, for $\gg Y/(\log Y)^k$ arguments $Y<y\le2Y$ the absolute values $|F_i(y)|$ are squarefree and pairwise coprime. Except for at most $N/1000$ indices they satisfy
\[
          |\omega(|F_i(y)|)-\mu|\le H.
\]
One specified index can also be required to satisfy this bound. If two different linear factors are grouped at one vertex, their product therefore has count in $[2\mu-2H,2\mu+2H]$ at each vertex with both indices good.
\end{lemma}
\begin{proof}
Forbid all roots at $p\le z=Y^{1/L^4}$. There are at most $2k\le L$ of them. For a single factor write $\rho_i(p)$ for its number of roots. For $F_i$ quadratic of discriminant $D$, outside finitely many primes we have $\rho_i(p)=1+(\frac Dp)$ with a nonprincipal quadratic character. For a linear form the count is one outside finitely many primes. Mertens' theorem in arithmetic progressions \cite[Theorem 1]{williams} gives
\[
 \sum_{p\le x}\frac{\rho_i(p)}p=\log\log x+c_i+o(1).
\]
Let $\Sset$ be the set of $y\in(Y,2Y]$ avoiding all forbidden classes. Then $V(z)\asymp(\log Y)^{-k}$, so by Lemma~\ref{sieve} the set $\Sset$ has size $\gg Y/(\log Y)^k$. All constants here may depend on the fixed data.

For uniform $y$ on $\Sset$ and a single $F_i$, write $Z=Y^{1/10}$ and put
\[
 W=\sum_{z<p\le Z}\one_{p\mid F_i(y)},\qquad
 \mu_i=\sum_{z<p\le Z}\frac{\rho_i(p)}p
       =\llog Z-\llog z+o(1)=\mu+o(1).
\]
Apply \eqref{estimate} to one root class and to pairs of root classes at distinct primes. Sum, then divide by the estimate with $q=1$. This gives
\begin{align*}
 \EE W&=\mu_i+O(e^{-L}\mu_i)+o(1),\\
 \EE[W(W-1)]&\le\mu_i^2+O(e^{-L}\mu_i^2)+o(1).
\end{align*}
The total additive error before division is $O(Z^2Y^{1/5})=o(|\Sset|)$. Expanding the square gives $\EE[(W-\mu)^2]\ll 1+\mu$ with an absolute constant for all sufficiently large $Y$ depending on the fixed data. There are at most $21$ prime factors above $Z$ for such $Y$ since $|F_i(y)|\ll_{F_i}Y^2$. Hence for each individual factor, before discarding any vertices,
\begin{equation}\tag{A.1a}\label{eq:singlemoment}
 \EE[(\omega(|F_i(y)|)-\mu)^2]\ll 1+\log L\ll m,\qquad
 \PP(|\omega(|F_i(y)|)-\mu|>H)\ll m^{-1/2}.
\end{equation}
In particular, the second moment bound $\ll1+\log L$ holds for arbitrary sufficiently large $L$ with $2k\le L$, using $\mu=4\log L-\log 10$ and the same local hypotheses. It does not require a word grid.

\emph{From one factor to all vertices.}
Since $k\le2N+1$, summing the probabilities in \eqref{eq:singlemoment} gives $O(Nm^{-1/2})$ for the expected number of exceptions. By Markov's inequality and the bound for the specified index, at least half the survivors meet the requirements on the counts when $m$ is sufficiently large.

\emph{Removing square divisors.}
For $z<p\le Y^{2/3}$ the condition $p^2\mid F_i(y)$ removes in total $O(Y/z+Y^{2/3})$ arguments per factor by lifting simple roots. Larger prime squares exceed the absolute value of any of the fixed linear forms for large $Y$. For a quadratic, change its sign if necessary and write $F_i(y)=Ay^2+By+C=h p^2$ with $A>0$ and $p>Y^{2/3}$. Then $1\le h\ll_{F_i}Y^{2/3}$ and
\[
       (2Ay+B)^2-4Ahp^2=B^2-4AC\ne0 .
\]
For fixed $h$, the positive fractions $(2Ay+B)/p$ lie within $O_{F_i}(\sqrt h/Y^2)$ of $\sqrt{4Ah}$, since $p\asymp_{F_i}Y/\sqrt h$. Distinct solutions give distinct fractions by the nonzero discriminant. Their spacing is $\gg_{F_i}h/Y^2$ by the bound on their denominators. This gives $O_{F_i}(1)$ solutions per $h$. In particular, for any threshold $2\le Z_0\le Y^{2/3}$ above the bad primes, the number with a prime square divisor of base $p>Z_0$ is at most
\begin{equation}\label{squaretail}
        C_0 Y/Z_0+O_{F_i}(Y^{2/3}),
\end{equation}
where $C_0$ is absolute. Thus the excluded set is $o(|\Sset|)$ for fixed data. Coprimality is immediate from the root assumptions.
\end{proof}

\lead{Removing fixed prime powers}
We will often fix valuations of integer polynomials $P(t)$ at every prime in a finite set by choosing $t=t_0+Jy$. To remove a valuation $e$ at $p$, take $\nu_p(J)>e$ as well as any higher precision needed for the congruences. Then $P(t_0+Jy)/p^e$ has integral coefficients and is a unit at $p$ for all $y$. A finite number of primes and polynomials can be treated at once. For a quadratic reducible over $\Q$ we first take its primitive linear factors and include the content among the fixed factors. Outside the chosen primes an invertible affine substitution preserves the root conditions.
\subsection{Quadratics evaluated at primes}\label{sec:atprimes}
We will also need a simple squarefree sieve for a finite family of quadratics evaluated at a common prime.
\begin{lemma}\label{lem:prime}
Let $G_1,\ldots,G_m$ be fixed integral quadratic polynomials of positive leading coefficients and nonzero discriminants. Fix a reduced class modulo $J$. At every $p\nmid J$ suppose that the union of the zero sets of the $G_i$ modulo $p$ among units has size at most $2m<p-1$, and that every such root is simple for its polynomial. Then there are arbitrarily large primes $q$ in the class for which no $p\nmid J$ has $p^2\mid G_i(q)$ for any $i$.
\end{lemma}
\begin{proof}
For fixed $Z$, rule out the offending classes modulo $p^2$ for $p\le Z$, $p\nmid J$. Among primes $q\in(Y,2Y]$ in the prescribed class the proportion left tends to a product bounded below independently of $Z$ by
\[
 \prod_{p\nmid J}\left(1-\frac{2m}{p(p-1)}\right)>0
\]
by the prime number theorem in fixed progressions. For $Z<p\le Y^{1/5}$, the Brun--Titchmarsh inequality \cite{BT} applied modulo $Jp^2$ gives a total loss
\[
 \ll \frac{mY}{\varphi(J)\log Y}\sum_{p>Z}\frac1{p(p-1)} .
\]
Here $q>p$, so only unit classes are relevant. Choose $Z$ sufficiently large with all data fixed. All roots at $p>Y^{1/5}$ are simple once $Y$ is sufficiently large, because all leading coefficients and discriminants are fixed and nonzero. The bound \eqref{squaretail} with $Z_0=Y^{1/5}$ in Lemma~\ref{concen}, applied to all integer arguments, costs $O_{G_1,\ldots,G_m}(Y^{4/5}+Y^{2/3})$, which is negligible. This proves the assertion.
\end{proof}

\lead{Acknowledgement}
The author used OpenAI's ChatGPT and Codex in developing the arguments, checking computations and preparing the manuscript.

\clearpage
\running{References}
\phantomsection
\addcontentsline{toc}{section}{References}
\begingroup\small
\begin{thebibliography}{99}
\setlength{\itemsep}{5pt}
\bibitem{em} P. Erd\H{o}s and L. Mirsky,
\href{https://doi.org/10.1112/plms/s3-2.1.257}{The distribution of values
of the divisor function $d(n)$},
\emph{Proc. London Math. Soc.} (3) \textbf{2} (1952), 257--271.

\bibitem{pair} D.~R. Heath-Brown,
\href{https://doi.org/10.1112/S0025579300010743}{The divisor function at
consecutive integers}, \emph{Mathematika} \textbf{31} (1984), 141--149.

\bibitem{ggpy} D.~A. Goldston, S.~W. Graham, J. Pintz and
C.~Y. Y{\i}ld{\i}r{\i}m,
\href{https://doi.org/10.1093/imrn/rnq124}{Small gaps between almost
primes, the parity problem, and some conjectures of Erd\H{o}s on
consecutive integers}, \emph{Int. Math. Res. Not.} \textbf{2011}
(2011), no.~7, 1439--1450.

\bibitem{eb} S. Eberhard,
\href{https://doi.org/10.1016/j.jnt.2025.10.002}{Ratios of consecutive
values of the divisor function}, \emph{J. Number Theory} \textbf{281}
(2026), 426--428.

\bibitem{zheng} Q.-Y. Zheng,
Divisor counts and distinct prime factors on consecutive integers and linear forms,
\href{https://hexagonmath.org/2612.03710v1}{Hexagon:2612.03710v1} (2026).

\bibitem{schinzel} A. Schinzel and W. Sierpi\'nski, Sur certaines hypoth\`eses concernant les nombres premiers, \emph{Acta Arith.} \textbf{4} (1958), 185--208.

\bibitem{FH} N. Frantzikinakis and B. Host, Higher order Fourier analysis of multiplicative functions and applications, \emph{J. Amer. Math. Soc.} \textbf{30} (2017), 67--157. Theorem numbering as in \href{https://arxiv.org/abs/1403.0945}{arXiv:1403.0945}.

\bibitem{Ter} J. Ter\"av\"ainen,
\href{https://doi.org/10.1353/ajm.2024.a932436}{On the Liouville function at polynomial arguments},
\emph{Amer. J. Math.} \textbf{146} (2024), no.~4, 1115--1167.
Numbering follows \href{https://arxiv.org/abs/2010.07924}{arXiv:2010.07924}.

\bibitem{kao} P.-H. Kao,
\href{https://doi.org/10.1016/j.jnt.2017.08.011}{Almost-prime polynomials at prime arguments},
\emph{J. Number Theory} \textbf{184} (2018), 85--106.
See \href{https://arxiv.org/abs/1606.03505}{arXiv:1606.03505}, Theorem~1, Table~1 and Section~3.

\bibitem{WX} J. Wu and P. Xi,
\href{https://doi.org/10.1007/s00209-016-1737-3}{Quadratic polynomials at prime arguments},
\emph{Math. Z.} \textbf{285} (2017), 631--646.
See \href{https://arxiv.org/abs/1603.07067}{arXiv:1603.07067}, Theorem~1.1.

\bibitem{faltings} G. Faltings, Endlichkeitss\"atze f\"ur abelsche Variet\"aten \"uber Zahlk\"orpern, \emph{Invent. Math.} \textbf{73} (1983), 349--366. Corrigendum, ibid. \textbf{75} (1984), 381.

\bibitem{GT} B. Green and T. Tao, The primes contain arbitrarily long arithmetic progressions, \emph{Ann. of Math.} \textbf{167} (2008), 481--547. See \href{https://arxiv.org/abs/math/0404188}{arXiv:math/0404188}, Theorem~1.2.

\bibitem{Tao} T. Tao,
\href{https://doi.org/10.1017/fmp.2016.6}{The logarithmically averaged Chowla and Elliott conjectures for two-point correlations},
\emph{Forum Math. Pi} \textbf{4} (2016), e8.
See \href{https://arxiv.org/abs/1509.05422}{arXiv:1509.05422}, Theorem~1.2.

\bibitem{williams} K. S. Williams, \href{https://doi.org/10.1016/0022-314X(74)90032-8}{Mertens' theorem for arithmetic progressions}, \emph{J. Number Theory} \textbf{6} (1974), 353--359.

\bibitem{BT} H. L. Montgomery and R. C. Vaughan, The large sieve, \emph{Mathematika} \textbf{20} (1973), 119--134.
\end{thebibliography}
\endgroup
\end{document}